\documentclass[11pt,letterpaper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}

\usepackage{amsmath,amssymb,amsthm,mathtools}
\allowdisplaybreaks

\usepackage{enumitem}
\setlist[itemize]{leftmargin=2em}
\setlist[enumerate]{leftmargin=2em}
\usepackage{booktabs}
\usepackage{array}
\usepackage{graphicx}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage{subcaption}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,shapes.geometric,fit,backgrounds}

\usepackage[dvipsnames]{xcolor}
\definecolor{DarkRed}{rgb}{0.55,0.10,0.10}
\definecolor{DarkBlue}{rgb}{0.10,0.10,0.55}
\definecolor{ForestGreen}{rgb}{0.13,0.45,0.13}

\usepackage[
  colorlinks=true,
  linkcolor=DarkRed,
  citecolor=ForestGreen,
  urlcolor=DarkBlue,
  linktocpage=true,
  pagebackref=true,
  bookmarksopen=true,
  bookmarksnumbered=true
]{hyperref}

\usepackage[capitalize,nameinlink,noabbrev]{cleveref}
\crefname{claim}{Claim}{Claims}
\crefname{observation}{Observation}{Observations}
\crefname{openproblem}{Open Problem}{Open Problems}

\usepackage{thmtools}
\usepackage{thm-restate}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{claim}[theorem]{Claim}

\theoremstyle{definition}

\newtheorem{openproblem}[theorem]{Open Problem}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\F}{\mathbb{F}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cP}{\mathcal{P}}

\newcommand{\Ot}{\widetilde{O}}
\newcommand{\eps}{\varepsilon}

\DeclareMathOperator{\poly}{poly}
\DeclareMathOperator{\dist}{dist}
\newcommand{\ind}[1]{\mathbf{1}\!\left[#1\right]}

\newcommand{\kAP}{\textsc{$k$-AP}}
\newcommand{\fourAP}{\textsc{$4$-AP}}
\newcommand{\threeAP}{\textsc{$3$-AP}}
\newcommand{\kColl}{\textsc{$k$-Coll}}
\newcommand{\threeSUM}{\textsc{3SUM}}

\title{Deterministic Truly Subquadratic Algorithms for Sparse $k$-Term Arithmetic Progressions and Affine Patterns}

\author{
  Kun He\thanks{Renmin University of China. Email: \texttt{hekun2023@ruc.edu.cn}.}
  \and
  Wenjie Jian\thanks{Beijing Institute of Technology. Email: \texttt{1120233310@bit.edu.cn}.}
}
\date{}

\begin{document}

\pagenumbering{roman}
\maketitle
\thispagestyle{empty}

\begin{abstract}
We study the fine-grained complexity of detecting, counting, and listing fixed-length arithmetic progressions and general affine patterns in sparse sets of integers.
For every fixed integer $k \ge 4$ and real constant $c \ge 1$, given a set $A \subseteq \{0,\ldots,\lfloor n^c \rfloor\}$ of $n \ge 2$ distinct integers, recently discovered hyperclique algorithms achieve truly subquadratic time $O(U^{2-\eta_k})$ in the universe bound $U = \lfloor n^c \rfloor$, yet parameterized by the input size $n$, only the classical $O_k(n^2)$ algorithm was known for every $k \ge 4$.
In this paper, we break the quadratic barrier deterministically on an $O(\log n)$-bit word RAM, proving that for every fixed $k \ge 3$ and $c \ge 1$, there exists a computable rational constant $\delta_k > 0$ depending only on $k$ such that the exact number of $k$-term arithmetic progressions in $A$ can be computed in deterministic time $\widetilde{O}_{k,c}(n^{2-\delta_k})$.
More generally, for any fixed $C > 0$ and dimension $D \ge 1$, we give deterministic truly subquadratic exact-counting algorithms for multichromatic rational affine patterns $x_i = a + t_i d$ with arbitrary instance-dependent integer positions $t_0,\ldots,t_{k-1} \in [-n^C, n^C]$ in both $\mathbb{Z}$ and $\mathbb{Z}^D$ (together with witness extraction), attaining $\delta_4 = 1/9215$ via the rectangular $3$-wise matrix multiplication algorithm of Bringmann and Gorbachev (2026).
We also construct a completely self-contained, matrix-multiplication-free rectangular $r$-wise product algorithm via coordinate exchange and ranked subset convolution with inverse-polynomial exponent $\gamma_r = (4 \cdot 264^{\lceil \log_2 r \rceil})^{-1}$, yielding both unconditional self-contained exact counting for all $k \ge 3$ and deterministic additive output-sensitive listing of all $z$ solutions in time $\widetilde{O}_{k,C}(n^{2-\delta_k^{\mathrm{list}}} + z)$ for an explicit constant $\delta_k^{\mathrm{list}} = 2\gamma_k/(3k+\gamma_k) > 0$ depending only on $k$.
\end{abstract}

\clearpage
\setcounter{tocdepth}{2}
\tableofcontents
\clearpage
\pagenumbering{arabic}
\setcounter{page}{1}

\section{Introduction}\label{sec:intro}

Detecting fixed-length arithmetic progressions in finite sets of integers is a classic meeting point of additive combinatorics and fine-grained algorithm design.
Given an integer $k \ge 3$ and a finite set $A \subseteq \Z$ of $n$ distinct integers, a (nontrivial) \emph{$k$-term arithmetic progression} ($k$-AP) in $A$ is a sequence $a, a+d, \ldots, a+(k-1)d \in A$ with $d \in \Z_{>0}$.
Any two candidate terms $a_0 < a_1$ in $A$ uniquely determine $d = a_1 - a_0$ and all remaining terms $a_i = a_0 + i d$; sorting $A$ and sweeping $a_1 > a_0$ while advancing $k - 2$ monotone pointers for $a_0 + i(a_1 - a_0)$ ($2 \le i < k$) across the sorted array for each fixed $a_0 \in A$ yields a classical deterministic $O_k(n^2)$-time algorithm.
For $k = 3$, the problem is equivalent under subquadratic ($n^{o(1)}$-overhead) reductions to \threeSUM~\cite{DGS20} (see~\cite{GO95}), and after decades of polylogarithmic improvements~\cite{BDP08,GP18,Cha20}, Alman and Vassilevska Williams~\cite{AVW26} recently broke the quadratic barrier by giving a deterministic $O(n^{1.9992})$-time algorithm for \threeSUM\ on polynomially bounded integers.

For $k \ge 4$, however, the algorithmic landscape splits sharply between two parameterizations emphasized by Dutta, Polak, and Schmidt~\cite{DPS26}:
\begin{itemize}
  \item \textbf{Dense \kAP} (parameterized by the universe bound $U$, with $A \subseteq \{0,\ldots,U\}$): Dudek, Fischer, Gokaj, Jin, K\"unnemann, Mao, and Red\v{z}i\'c~\cite{DFGJKMR26} introduced the $k$-AP Hypothesis, conjecturing that $O(U^{2-\eps})$ time is impossible for fixed $k \ge 4$, and reduced dense \kAP\ to $(k, k-1)$-hyperclique detection on $O(U^{2/k})$ vertices per part. Subsequent refutations of the Hyperclique Hypothesis~\cite{Fis26,ALPPW26} (and~\cite{CIMY26} for $3$-uniform hypercliques, giving $k = 4$) together with the rectangular $k$-wise matrix multiplication framework of Bringmann and Gorbachev~\cite{BG26} yielded truly subquadratic algorithms running in time $O(U^{2-\eta_k})$ for every fixed $k \ge 4$ (in particular, $O(U^{1.9202})$ for $k = 4$~\cite{BG26}).
  \item \textbf{Sparse \kAP} (parameterized by the input cardinality $n = |A|$, with $A \subseteq \{0,\ldots,\lfloor n^c \rfloor\}$ for an arbitrary fixed constant $c \ge 1$): as highlighted by Dutta, Polak, and Schmidt~\cite[Section~1 and Problem~3.1]{DPS26}, dense $O(U^{2-\eta_k}) = O(n^{c(2-\eta_k)})$ bounds fail to be truly subquadratic as soon as $c \ge 2/(2-\eta_k)$ (and become superquadratic for $c > 2/(2-\eta_k)$). Thus, for every fixed $k \ge 4$ and general polynomial universes $\{0,\ldots,\lfloor n^c \rfloor\}$, no algorithm faster than the classical $O_k(n^2)$ baseline was known.
\end{itemize}

The sparse setting also confronts a fundamental obstacle that does not arise in \threeSUM\ or dense \kAP.
A natural first idea is to compress $A \subseteq \{0,\ldots,\lfloor n^c \rfloor\}$ modulo a carefully chosen modulus $M = \Theta(n^{1+\delta})$ so that the dense regime applies.
In \threeSUM\ detection~\cite{FKP24}, if a modulus $M$ produces unexpectedly many solutions to $a + b \equiv c \pmod M$, one can safely declare a yes-instance because every true triple is a solution.
By contrast, a sparse \fourAP\ instance with \emph{zero} $4$-APs can easily contain $\Theta(n^2)$ genuine integer $3$-APs (whose fourth term is missing from $A$), and in \emph{exact counting} or \emph{detection} of $k$-APs, listing all modular solutions modulo $M$ would spend $\Theta(n^2)$ time whenever the input contains quadratically many true progressions (or quadratically many true $3$-term subprogressions).
Furthermore, Dutta, Polak, and Schmidt~\cite[Section~2.2]{DPS26} observed that extending their small-universe collinearity algorithm from $k = 3$ to $k \ge 4$ runs directly into an even more general sparse arithmetic primitive: detecting $k$-term progressions with \emph{instance-dependent prescribed step-widths} in $\Z^2$, noting that ``to the best of our knowledge, this variant is not known and does not easily reduce to ordinary $k$-AP.''

In this paper, we resolve the sparse \kAP\ problem affirmatively and deterministically for every fixed $k \ge 4$ and $c \ge 1$—not merely for detection, but for exact counting, variable-position multichromatic vector patterns with witness extraction, and additive output-sensitive listing.

\subsection{Our Results}\label{subsec:results}

All algorithms in this paper are deterministic and operate on the standard word RAM with $O(\log n)$-bit words (all allocated memory addresses fit in $(3 + o(1))\log_2 n = O(\log n)$ bits with an absolute constant, while integer operands of $O_{k,C,D}(\log n)$ bits occupy $O_{k,C,D}(1)$ standard words for fixed parameters; see \Cref{subsec:model}).
We write $\Ot_{k,C}(T)$ to suppress factors polylogarithmic in $n$ whose degree and hidden constants may depend on the subscripted parameters.

\subsubsection*{Sparse $k$-AP Detection and Exact Counting}

Our first main theorem settles the sparse \kAP\ question of~\cite{DPS26} across all fixed $k \ge 4$ and $c \ge 1$, with a polynomial savings exponent depending only on $k$ (independent of the universe exponent $c$).

\begin{restatable}[Deterministic Truly Subquadratic Sparse \kAP\ Detection and Counting]{theorem}{thmsparsekap}\label{thm:sparse-kap}
For every fixed integer $k \ge 3$, there exists a computable rational constant $\delta_k \in (0, 1/5]$ depending only on $k$ such that for every fixed real constant $c \ge 1$, there is a deterministic algorithm on an $O(\log n)$-bit word RAM that, given a set $A \subseteq \{0,\ldots,\lfloor n^c \rfloor\}$ of $n \ge 2$ distinct integers, computes the exact number of pairs $(a, d) \in \Z \times \Z_{>0}$ satisfying $a + i d \in A$ for all $0 \le i < k$ (and in particular decides whether a nontrivial $k$-AP exists in $A$) in time $\Ot_{k,c}(n^{2-\delta_k})$, hence in time $O_{k,c}(n^{2-\eps_k})$ with $\eps_k = \delta_k/2 > 0$.
Specifically:
\begin{enumerate}[label=(\roman*)]
  \item Using the rectangular $r$-wise matrix multiplication algorithm of Bringmann and Gorbachev~\cite[Theorems~1.1, 2.1, and~A.1]{BG26}, one obtains an explicit $\delta_k > 0$ for every $k \ge 3$; in particular, $\delta_4 = 1/9215$ (running time $\Ot_c(n^{2 - 1/9215})$ for $4$-AP counting and detection) and $\delta_3 = 2/13825$.
  \item Completely self-contained (relying on no fast matrix multiplication and no external preprints), one may take $\delta_k = \delta_k^{\mathrm{sc}} := \eta_k^{\mathrm{sc}} / (3 - \eta_k^{\mathrm{sc}})$ with $\eta_k^{\mathrm{sc}} := \min\{2\gamma_{k-1}/k,\, 2\gamma_3/(3+\gamma_3)\}$ and $\gamma_r := (4 \cdot 264^{\lceil \log_2 r \rceil})^{-1}$; in particular, $\delta_4^{\mathrm{sc}} = 1/1{,}672{,}703$, $\delta_5^{\mathrm{sc}} = 1/2{,}090{,}879$, and $\delta_k^{\mathrm{sc}} = \Omega(k^{-1 - \log_2 264})$ for all $k \ge 3$.
\end{enumerate}
\end{restatable}

Notice an intriguing synergy between parts~(i) and~(ii): for $k = 3$ and $k = 4$, exact counting only invokes $r$-wise rectangular multiplication for $r \le 3$ (specifically $r = 2$ and $r = 3$ for $k = 3$, and $r = 3$ alone for $k = 4$), where~\cite[Theorems~1.1 and~2.1]{BG26} supply the sharper exponents $\alpha_2 = 1/6$ and $\alpha_3 = 1/1536$ (giving $\delta_4 = 1/9215$).
For every $k \ge 5$, however, the unoptimized inductive exponent in~\cite[Theorem~A.1]{BG26} decays doubly exponentially in $k$, whereas our self-contained engine (\Cref{thm:self-contained-rwise}) gives an \emph{inverse-polynomial} exponent $\gamma_r = \Omega(r^{-\log_2 264})$ in $r$, thereby providing both a completely self-contained proof for all $k \ge 3$ and a strictly larger explicit savings exponent for all $k \ge 5$.

\subsubsection*{General Multichromatic Affine Patterns and Vector Witnesses}

\Cref{thm:sparse-kap} follows from a much more general sparse-to-dense exact-counting theorem supporting overlapping color classes and \emph{arbitrary instance-dependent} integer position parameters $t_0,\ldots,t_{k-1}$ (allowing rational slopes $d \in \Q$).
To present both instantiations uniformly, we phrase the theorem parametrically over any deterministic short-inner-dimension $r$-wise $0$-$1$ multiplication primitive (defined formally in \Cref{subsec:rwise}).

\begin{restatable}[Exact Counting of Sparse Multichromatic Affine Patterns]{theorem}{thmsparsecount}\label{thm:sparse-count}
Fix an integer $k \ge 3$. Suppose there exist computable rational constants $\alpha_3, \alpha_{k-1} \in (0, 1]$ such that for $r \in \{3, k-1\}$, every exact integer $r$-wise product of $0$-$1$ tables of shape $(b,\ldots,b,m)$ with $b \ge 2$ a power of two and $1 \le m \le b^{\alpha_r}$ can be computed deterministically in $\Ot_r(b^r)$ time on an $O_r(\log b)$-bit word RAM. Set
\[
  \eta_k := \min\!\left\{\frac{2\alpha_{k-1}}{k},\; \frac{2\alpha_3}{3 + \alpha_3},\; \frac{1}{2}\right\}
  \qquad\text{and}\qquad
  \delta_k := \frac{\eta_k}{3 - \eta_k} \in \bigl(0, \tfrac{1}{5}\bigr].
\]
Then for every fixed real constant $C > 0$, there is a deterministic algorithm on an $O_{k,C}(\log n)$-bit word RAM that, given $n \ge 2$, pairwise distinct integers $t_0,\ldots,t_{k-1}$, and (possibly overlapping) integer sets $A_0,\ldots,A_{k-1}$ each of size at most $n$, with $|t_i| \le n^C$ and $|x| \le n^C$ for all $i$ and all $x \in A_i$, computes in time $\Ot_{k,C}(n^{2-\delta_k})$ the exact count
\[
  N \;=\; \#\Bigl\{(x_0,\ldots,x_{k-1}) \in \prod_{i=0}^{k-1} A_i \;:\; \exists\, a, d \in \Q,\; \forall i \in \{0,\ldots,k-1\},\; x_i = a + t_i d\Bigr\}.
\]
The positions $t_0,\ldots,t_{k-1}$ may vary arbitrarily with the input instance, and the count is ordered by position and includes constant tuples ($d = 0$).
Here the hidden constants, polylogarithmic exponents, and word-length constants may also depend on the fixed rationals $\alpha_3, \alpha_{k-1}$ and the assumed $r$-wise product algorithms (and hence depend only on $k$ and $C$ once an engine such as \Cref{thm:bg-rwise} or \Cref{thm:self-contained-rwise} is fixed).
\end{restatable}

Using a linear radix encoding of $\Z^D$ into $\Z$ followed by binary search on the color classes, \Cref{thm:sparse-count} lifts immediately to fixed-dimension integer vectors, simultaneously supplying the variable-step-width vector primitive flagged as an open bottleneck in~\cite[Section~2.2]{DPS26}.

\begin{restatable}[Fixed-Dimension Vector Affine Counting and Witness Extraction]{theorem}{thmvector}\label{thm:vector}
Fix integers $k \ge 3$ and $D \ge 1$ and a real constant $C > 0$. Under the hypotheses of \Cref{thm:sparse-count} (with the same dependence of hidden constants and word lengths on $\alpha_3, \alpha_{k-1}$ and the assumed $r$-wise product algorithms), there is a deterministic algorithm on an $O_{k,D,C}(\log n)$-bit word RAM running in time $\Ot_{k,D,C}(n^{2-\delta_k})$ (hence $O_{k,D,C}(n^{2-\delta_k/2})$) that, given $n \ge 2$, pairwise distinct integers $t_0,\ldots,t_{k-1}$ (varying with the instance and in arbitrary order), and (possibly overlapping) sets $V_0,\ldots,V_{k-1} \subseteq \Z^D$ each of size at most $n$, with $|t_i| \le n^C$ and $\|x\|_\infty \le n^C$ for all $i$ and all $x \in V_i$, computes both of the following exact ordered-tuple counts and, whenever either count is positive, outputs a corresponding tuple $(x_0,\ldots,x_{k-1}) \in \prod_{i=0}^{k-1} V_i$ together with an exact rational parameter witness $(a, d) \in \Q^D \times \Q^D$:
\begin{enumerate}[label=(\roman*)]
  \item all $(x_0,\ldots,x_{k-1}) \in \prod_{i=0}^{k-1} V_i$ for which there exist $a, d \in \Q^D$ with $x_i = a + t_i d$ for all $0 \le i < k$;
  \item all such tuples satisfying $d \neq 0$ (whose $k$ points $x_0,\ldots,x_{k-1}$ are automatically pairwise distinct).
\end{enumerate}
\end{restatable}

\subsubsection*{Self-Contained $r$-Wise Product and Additive Output-Sensitive Listing}

Our next two theorems remove all dependence on fast matrix multiplication and external preprints, while also upgrading detection and counting to \emph{additive output-sensitive full listing}.

\begin{restatable}[Self-Contained Short-Inner-Dimension $r$-Wise Product]{theorem}{thmselfrwise}\label{thm:self-contained-rwise}
Fix an integer $r \ge 2$, let $t := \lceil \log_2 r \rceil$, and define $\gamma_r := (4 \cdot 264^t)^{-1}$.
There is a completely self-contained deterministic algorithm on an $O_r(\log N)$-bit word RAM that, given any power of two $N \ge 2$, any integer $1 \le m \le N^{\gamma_r}$, and any $r$ tables $X_i : \{0,\ldots,N-1\}^{r-1} \times \{0,\ldots,m-1\} \to \{0,1\}$ ($1 \le i \le r$), computes in time $\Ot_r(N^r)$ the exact integer values
\[
  T(x) \;=\; \sum_{u=0}^{m-1} \prod_{i=1}^r X_i(x_{-i}, u) \qquad \text{for all } x \in \{0,\ldots,N-1\}^r,
\]
where $x_{-i}$ omits the $i$-th coordinate of $x$.
The algorithm uses only arithmetic in $\Z/(m+1)\Z$, greedy codebooks, coordinate swapping, and fast subset convolution, with no fast matrix multiplication.
\end{restatable}

\begin{restatable}[Self-Contained Additive Output-Sensitive Listing and Detection]{theorem}{thmlisting}\label{thm:listing}
Fix an integer $k \ge 3$ and a real constant $C > 0$, and define
\[
  \gamma_j := \frac{1}{4 \cdot 264^{\lceil \log_2 j \rceil}},
  \qquad
  \eta_k^{\mathrm{list}} := \frac{2\gamma_k}{k + \gamma_k},
  \qquad
  \delta_k^{\mathrm{list}} := \frac{\eta_k^{\mathrm{list}}}{3 - \eta_k^{\mathrm{list}}} = \frac{2\gamma_k}{3k + \gamma_k}.
\]
There are completely self-contained deterministic algorithms on an $O_{k,C}(\log n)$-bit word RAM that, given $n \ge 2$, pairwise distinct integers $t_0,\ldots,t_{k-1}$, and (possibly overlapping) sets $A_0,\ldots,A_{k-1} \subseteq \Z$ of size at most $n$ each, with $|t_i| \le n^C$ and $|x| \le n^C$ for all $i$ and all $x \in A_i$, consider ordered tuples $x \in \prod_{i=0}^{k-1} A_i$ admitting $a, d \in \Q$ with $x_i = a + t_i d$ for all $i$ (with or without the optional constraint $d \neq 0$), and:
\begin{enumerate}[label=(\roman*)]
  \item decide whether at least one solution exists in time $\Ot_{k,C}(n^{2 - \delta_k^{\mathrm{list}}})$; and
  \item list all $z$ solutions without repetition (without prior knowledge of $z$) in time $\Ot_{k,C}(n^{2 - \delta_k^{\mathrm{list}}} + z)$.
\end{enumerate}
For $k = 4$, one has $\delta_4^{\mathrm{list}} = 2/3{,}345{,}409$.
In particular, for every fixed real constant $c \ge 1$ and every set $A \subseteq \{0,\ldots,\lfloor n^c \rfloor\}$ of $n \ge 2$ distinct integers (outputting nothing if $n < k$, and otherwise taking $t_i = i$, $A_i = A$, the constraint $d \neq 0$, and retaining only tuples with $x_1 > x_0$), all $z$ positive-difference $k$-APs of $A$ can be listed without repetition in deterministic time $\Ot_{k,c}(n^{2 - \delta_k^{\mathrm{list}}} + z)$.
\end{restatable}

\subsubsection*{Necessity of the Three Counting Calibrations}

Finally, to clarify why our sparse-to-dense exact counting algorithm (\Cref{thm:sparse-count}) preserves multiplicities during modulus selection, enforces a minimum-removed-position rule on colliding buckets, and deduplicates plus filters false triples by extendable first-pair keys, we construct a single explicit $4$-position instance exhibiting all three failure modes simultaneously.

\begin{restatable}[Joint Counterexample to Three Naive Counting Rules]{proposition}{propcounterexample}\label{prop:counterexample}
Consider the $4$-position multichromatic affine counting problem with $\delta = 1/9215$, $B = \lceil n^{(1+\delta)/12} \rceil$, modulus $M$ equal to the product of $12$ distinct primes in $[B, 2B]$ avoiding all pairwise position differences $t_j - t_i$, and linear residuals
\[
  R_i(x, y, z) \;:=\; (t_1 - t_0)(z - x) - (t_i - t_0)(y - x)
  \;=\; (t_1 - t_0) z - (t_1 - t_i) x - (t_i - t_0) y
  \qquad (i \in \{2, 3\}).
\]
There exists a valid instance with $n = 58^{12}$, $t = (0, 59, 120, -1)$, sets $A_0, A_1, A_2, A_3 \subseteq \{0,\ldots,n^2\}$ of size at most $7$, and a uniquely forced modulus $M$ (independent of prime selection order) exhibiting all three of the following phenomena simultaneously:
\begin{enumerate}[label=(\roman*)]
  \item After deduplicating residues modulo $M$, the numbers of modular triples satisfying $R_i(x,y,z) \equiv 0 \pmod M$ are $4$ (for $i=2$) and $3$ (for $i=3$), both strictly smaller than the true integer triple count $5$ for each $i$, showing that deduplicated modular counts cannot preserve the constant offset needed for modulus scoring.
  \item Removing every modular bucket of size at least $2$ from each color produces $4$ true integer solutions in which all $4$ positions are removed; counting solutions independently per removed position overcounts these $4$ solutions as $16$.
  \item On the retained sets, there are $3$ false modular triples with $M \mid R_i$ and $R_i \neq 0$ (indexed by $i \in \{2,3\}$) yielding $2$ distinct first-pair keys $(x, y)$, yet only $1$ of those keys extends to a full spurious modular $4$-tuple. Thus subtracting either the raw false-triple count or the deduplicated key count without extendability checking produces an incorrect total.
\end{enumerate}
\end{restatable}

\Cref{tab:comparison} summarizes how our algorithms compare with prior work across dense and sparse settings.

\begin{table}[htbp]
  \centering
  \footnotesize
  \setlength{\tabcolsep}{5pt}
  \caption{Comparison of deterministic running times for fixed-length arithmetic progressions and affine patterns. Here $n$ is the set size, $U$ is the universe bound, $c \ge 1$, $C > 0$, $k \ge 3$, and $D \ge 1$ are fixed constants, and $z$ is the output size. ``Self-contained'' indicates zero reliance on fast matrix multiplication or external preprints.}
  \label{tab:comparison}
  \renewcommand{\arraystretch}{1.2}
  \begin{tabular}{@{} >{\raggedright\arraybackslash}p{4.0cm} l >{\raggedright\arraybackslash}p{3.0cm} >{\raggedright\arraybackslash}p{4.7cm} @{}}
    \toprule
    \textbf{Problem} & \textbf{Reference} & \textbf{Time bound} & \textbf{Notes} \\
    \midrule
    Dense \kAP\ ($k \ge 4$) & \cite{Fis26,ALPPW26,BG26} & $O(U^{2-\eta_k})$ & Universe-parameterized (\cite{CIMY26} for $k = 4$) \\
    Dense \fourAP & \cite{BG26} & $O(U^{1.9202})$ & Balanced $3$-wise MM \\
    Sparse \threeAP\ / \threeSUM & \cite{AVW26} & $O(n^{1.9992})$ & $k = 3$ only \\
    Sparse \kAP\ ($k \ge 4$, $U \le n^c$) & Folklore / \cite{DPS26} & $O_k(n^2)$ & Prior best for general $c$ \\
    \midrule
    Sparse \fourAP\ exact count & \Cref{thm:sparse-kap}(i) & $\Ot_c(n^{2 - 1/9215})$ & Uses \cite{BG26} ($r = 3$) \\
    Sparse \kAP\ exact count ($k \ge 3$) & \Cref{thm:sparse-kap}(ii) & $\Ot_{k,c}(n^{2 - \delta_k^{\mathrm{sc}}})$ & Self-contained, $\delta_k^{\mathrm{sc}} = \Omega(k^{-1-\log_2 264})$ \\
    Variable-pos.\ $\Z^D$ count \& witness & \Cref{thm:vector} & $\Ot_{k,D,C}(n^{2-\delta_k})$ & Overlapping sets, $d \neq 0$ option \\
    Sparse affine full listing ($k \ge 3$) & \Cref{thm:listing} & $\Ot_{k,C}(n^{2 - \delta_k^{\mathrm{list}}} + z)$ & Self-contained, $\delta_4^{\mathrm{list}} = 2/3{,}345{,}409$ \\
    \bottomrule
  \end{tabular}
\end{table}

\subsection{Related Work}\label{subsec:related}

\paragraph{Arithmetic progressions in combinatorics and algorithms.}
Extremal questions on $k$-AP-free sets—starting with Behrend~\cite{Beh46}, Roth~\cite{Rot53}, and Szemer\'edi~\cite{Sze75}, and recently sharpened for $k = 3$ by Kelley and Meka~\cite{KM23}—have long inspired algorithmic analogues.
In the sparse setting, Erickson~\cite{Eri99} gave deterministic $\Ot(n^2/k)$ algorithms when $k$ grows with $n$, while for fixed $k = 3$, polylogarithmic improvements over $O(n^2)$~\cite{BDP08,GP18,Cha20} culminated in the deterministic $O(n^{1.9992})$ algorithm for \threeSUM\ by Alman and Vassilevska Williams~\cite{AVW26}.
For fixed $k \ge 4$, Dudek et al.~\cite{DFGJKMR26} formalized the dense $k$-AP Hypothesis ($A \subseteq \{0,\ldots,U\}$) and reduced it to $(k, k-1)$-hyperclique detection on $O(U^{2/k})$ vertices per part, connecting it to algebraic identity testing and to geometric problems via Fischer~\cite{Fis26b}.
The subsequent refutations of the Hyperclique Hypothesis~\cite{Fis26,ALPPW26} (and~\cite{CIMY26} for the $3$-uniform / $4$-AP case) together with the unified rectangular $k$-wise matrix multiplication framework of Bringmann and Gorbachev~\cite{BG26} resolved dense \kAP\ in time $O(U^{2-\eta_k})$, leaving sparse \kAP\ for $k \ge 4$ over $\{0,\ldots,\lfloor n^c \rfloor\}$ open~\cite{DPS26}.
Dutta, Polak, and Schmidt~\cite{DPS26} further gave a deterministic $n^{o(1)}$-overhead reduction from sparse \kAP\ to \kColl\ and a truly subquadratic algorithm for $3$-collinearity in $\{0,\ldots,\lfloor n^c \rfloor\}^2$ ($c < 3/2$), identifying variable-step-width \kAP\ in $\Z^2$ as a key missing ingredient for $k \ge 4$.

\paragraph{Deterministic additive hashing and prime-product selection.}
Randomized additive hashing modulo a random prime was introduced into fine-grained complexity by Baran, Demaine, and P\u{a}tra\c{s}cu~\cite{BDP08} and P\u{a}tra\c{s}cu~\cite{Pat10}.
To derandomize such reductions, Chan and Lewenstein~\cite{CL15} and Chan and He~\cite{CH20} selected a modulus $M = \prod_j p_j$ as a product of smaller primes chosen greedily one by one to control pairwise collisions.
Fischer, Kaliciak, and Polak~\cite{FKP24} extended this framework to control false \threeSUM\ triples using FFT-based scoring and obtained a deterministic universe reduction for \threeSUM.
Our modulus selection (\Cref{thm:modulus}) adapts this greedy prime-product paradigm to simultaneously bound a weighted combination of same-color collisions and $(k-2)$ distinct three-variable linear residuals, while preserving exact multiplicities, avoiding all position differences so that every $t_j - t_i$ is a unit modulo $M$, and relying solely on elementary integer Toom-$8$ convolution~\cite{Too63}.

\paragraph{Rectangular $k$-wise products, listing, and subset convolution.}
The $k$-wise matrix product (also studied algebraically in~\cite{MB90} and algorithmically in~\cite{LVW18,BS21,ALPPW26}) was endowed with a rectangular short-inner-dimension regime by Bringmann and Gorbachev~\cite{BG26}, who combined Coppersmith's rectangular matrix multiplication~\cite{Cop82,Wil18} with shy hash functions to compute shape $(N,\ldots,N,N^{\alpha_r})$ in $\Ot_r(N^r)$ time, and introduced a hierarchical box-refinement and XOR-shift isolation reduction to achieve additive output-sensitive triangle and hyperclique listing~\cite{BG26} (building on the subgraph listing literature~\cite{VWX20,BG25}).
Our self-contained engine (\Cref{thm:self-contained-rwise}) builds on the coordinate-exchange and disjoint-subset-convolution exact-summation framework of Kintali~\cite[Section~5, Lemma~5.1]{Kin26} together with fast ranked subset convolution~\cite{BHKK07}, streamlining the correction index to a single unconstrained subset to achieve an explicit inverse-polynomial exponent $\gamma_r = (4 \cdot 264^{\lceil \log_2 r \rceil})^{-1}$ for every fixed order $r \ge 2$.

\subsection{Organization}\label{subsec:org}

In \Cref{sec:overview}, we present a self-contained technical overview detailing why naive modular reductions fail, introducing our four core mechanisms, and showing how the exponents combine.
In \Cref{sec:prelim}, we specify the word RAM model, recall the rectangular $r$-wise product theorem of~\cite{BG26}, and prove two elementary self-contained tools (Chebyshev's prime lower bound and exact Toom-$8$ polynomial multiplication).
\Cref{sec:modulus} proves our deterministic prime-product modulus selection theorem.
\Cref{sec:dense} develops the cyclic balanced CRT bijection and the deterministic XOR-shift listing reduction, establishing the dense modular interface.
\Cref{sec:sparse} combines these ingredients to prove \Cref{thm:sparse-count,thm:sparse-kap,thm:vector} and \Cref{prop:counterexample}.
\Cref{sec:self-contained} proves our self-contained rectangular $r$-wise product engine (\Cref{thm:self-contained-rwise}) and derives the self-contained additive output-sensitive listing and detection algorithms (\Cref{thm:listing}).
We conclude with limitations and open problems in \Cref{sec:concluding}.

\section{Technical Overview}\label{sec:overview}

We now walk through the main ideas behind our algorithms, focusing first on why standard modular compression stalls on sparse \kAP\ and then introducing the four mechanisms that overcome these obstacles.

\subsection{Why Existing Approaches Stall on Sparse \texorpdfstring{\kAP}{k-AP}}\label{subsec:barriers}

Fix $k \ge 4$ and consider the general multichromatic setting: we are given distinct integer positions $t_0,\ldots,t_{k-1} \in [-n^C, n^C]$ and sets $A_0,\ldots,A_{k-1} \subseteq [-n^C, n^C] \cap \Z$ of size at most $n$ each.
Writing $b := t_1 - t_0 \neq 0$, a tuple $(x_0,\ldots,x_{k-1}) \in \prod_{i=0}^{k-1} A_i$ satisfies $x_i = a + t_i d$ for some $a, d \in \Q$ if and only if all $k-2$ linear residuals vanish over $\Z$:
\begin{equation}\label{eq:overview-residuals}
  R_i(x_0, x_1, x_i) \;:=\; b x_i - (t_1 - t_i) x_0 - (t_i - t_0) x_1 \;=\; 0 \qquad (2 \le i < k).
\end{equation}

\paragraph{Barrier 1: Universe compression versus quadratic true subpatterns.}
Dense \kAP\ algorithms~\cite{Fis26,ALPPW26,BG26} (and~\cite{CIMY26} for $k = 4$) run in time $O(U^{2-\eta_k})$ in the universe bound $U$, which reaches or exceeds $n^2$ as soon as $U \ge n^{2/(2-\eta_k)}$.
To compress the universe from $n^C$ down to a slightly superlinear modulus $M = \Theta(n^{1+\delta})$ (for a small rational $\delta > 0$), one naturally reduces each $A_i$ modulo $M$.
In \threeSUM\ detection~\cite{FKP24}, if the reduced instance modulo $M$ has too many solutions, one immediately answers ``yes,'' because every true solution of $a + b = c$ already certifies a yes-instance.
In sparse \kAP\ ($k \ge 4$) and in exact counting, this shortcut completely fails:
\begin{itemize}
  \item A \emph{no-instance} of \fourAP\ can still contain $\Theta(n^2)$ genuine integer $3$-APs satisfying $R_2(x_0, x_1, x_2) = 0$ (whose fourth term $x_3$ is missing from $A_3$), so enumerating all modular solutions of $R_2 \equiv 0 \pmod M$ costs $\Omega(n^2)$ time even when there are zero $4$-APs.
  \item Equally, in exact counting or detection of $k$-APs, a yes-instance can contain $\Theta(n^2)$ genuine $k$-APs, so listing all modular $k$-tuples modulo $M$ would again blow up to $\Theta(n^2)$ time.
\end{itemize}
Therefore, we must \emph{count} all retained modular $k$-tuples in truly subquadratic time \emph{without listing them}, and separately list \emph{only} false modular triples $(x_0, x_1, x_i)$ that violate $R_i = 0$—never allowing genuine integer triples with $R_i = 0$ to enter the output of our listing subroutine—before filtering their first-pair keys $(x_0, x_1)$ for extendability to full modular $k$-tuples.

\paragraph{Barrier 2: Three subtle accounting pitfalls.}
Even after choosing $M = \Theta(n^{1+\delta})$, three tempting simplifications break exactness (as formalized by our joint counterexample in \Cref{prop:counterexample}):
\begin{enumerate}[label=(\alph*)]
  \item \emph{Deduplicating residues before scoring candidate moduli:} The greedy choice of prime factors relies on the identity $\Phi(r) - E(r) = \sum_{i=2}^{k-1} T_i^*$, where $T_i^*$ is the number of true integer triples with $R_i = 0$ (independent of $r$). Deduplicating each $A_i \bmod r$ destroys this constant offset—indeed, \Cref{prop:counterexample}(i) exhibits an instance where deduplicated modular counts are strictly \emph{smaller} than $T_i^*$.
  \item \emph{Double-counting colliding tuples:} After moving every same-color modular bucket of size $\ge 2$ into a removed set $P_i$, a single solution may have multiple coordinates in removed buckets; enumerating from each removed coordinate independently overcounts (\Cref{prop:counterexample}(ii)).
  \item \emph{Subtracting false triples instead of extendable first-pair keys:} A single spurious modular $k$-tuple can trigger $M \mid R_i \neq 0$ at multiple positions $i$, while a false modular triple $(x_0, x_1, x_i)$ need not extend to all remaining colors $j \neq i$ (\Cref{prop:counterexample}(iii)).
\end{enumerate}

\paragraph{Barrier 3: Exact bijections for variable positions.}
In the dense regime modulo $M$, Dudek et al.'s base-$q$ reduction~\cite[Lemma~5.7]{DFGJKMR26} from dense \kAP\ to $(k,k-1)$-hyperclique is tailored to fixed uniform positions $0, 1, \ldots, k-1$ and is only surjective (not bijective), which forbids exact counting and breaks when $t_0,\ldots,t_{k-1}$ vary with the input.

\subsection{Four Core Mechanisms}\label{subsec:mechanisms}

We resolve these barriers by combining four clean, modular primitives (see \Cref{fig:architecture}).

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[
    >=Latex,
    box/.style={draw, rounded corners=3pt, align=center, inner sep=4.5pt, font=\footnotesize},
    core/.style={box, fill=blue!7, draw=DarkBlue!70},
    engine/.style={box, fill=green!7, draw=ForestGreen!75},
    result/.style={box, fill=red!6, draw=DarkRed!75}
  ]
    \node[core]   (mod)  at (-5.1,  2.6) {Prime-Product Modulus\\(\Cref{thm:modulus}, \Cref{sec:modulus})};
    \node[engine] (bg)   at (-0.2,  2.6) {Rectangular $r$-Wise MM\\\cite[Thms.~1.1, A.1]{BG26} (\Cref{thm:bg-rwise})};
    \node[engine] (sc)   at ( 5.0,  2.6) {Coordinate Exchange \&\\Subset Conv.\ (\Cref{thm:self-contained-rwise})};

    \node[core]   (dif)  at (-2.3,  0.5) {Dense Modular Interface\\(\Cref{thm:dense-interface}, \Cref{sec:dense})};
    \node[core]   (crt)  at ( 3.1,  0.5) {CRT Bijection (\Cref{lem:crt})\\+ XOR-Shift Listing (\Cref{lem:box-listing})};

    \node[result] (spr)  at (-3.2, -1.5) {Sparse Multichromatic\\Exact Counting (\Cref{thm:sparse-count})};
    \node[result] (list) at ( 4.4, -1.5) {Self-Contained Additive\\Listing \& Detection (\Cref{thm:listing})};

    \node[result] (kap)  at (-5.3, -3.3) {Sparse \kAP\ Detection \&\\Exact Counting (\Cref{thm:sparse-kap})};
    \node[result] (vec)  at (-0.9, -3.3) {Vector $\Z^D$ Counting \&\\Witnesses (\Cref{thm:vector})};

    \draw[->, thick, ForestGreen!80] (bg.south) -- (dif.north);
    \draw[->, thick, ForestGreen!80, rounded corners=5pt]
      (sc.south west) -- ++(-0.35, -0.45) -| ([xshift=0.9cm]dif.north);
    \draw[->, thick, ForestGreen!80]
      ([xshift=0.7cm]sc.south) -- ([xshift=1.3cm]list.north);
    \draw[->, thick, DarkBlue!80]    (crt.west) -- (dif.east);
    \draw[->, thick, DarkBlue!80]    (crt.south) -- (list.north west);
    \draw[->, thick, DarkBlue!80]    (mod.south) -- (spr.north west);
    \draw[->, thick, DarkBlue!80]    (dif.south) -- (spr.north);
    \draw[->, thick, DarkBlue!80, rounded corners=6pt]
      (mod.north) -- ++(0, 0.55) -- ++(12.6, 0) |- ([yshift=-0.2cm]list.east);
    \draw[->, thick, DarkRed!80]     (spr.south west) -- (kap.north);
    \draw[->, thick, DarkRed!80]     (spr.south east) -- (vec.north);
  \end{tikzpicture}
  \caption{High-level dependency structure of the paper. Green boxes are the two rectangular $r$-wise $0$-$1$ product engines (the external engine of~\cite{BG26}, giving $\delta_4 = 1/9215$ for counting, and our self-contained engine of \Cref{thm:self-contained-rwise}). Blue boxes form the shared sparse-to-dense and dense modular infrastructure. Red boxes are the main sparse counting, detection, vector-witness, and additive listing theorems.}
  \label{fig:architecture}
\end{figure}

\paragraph{1. Multiplicity-weighted prime-product modulus selection (\Cref{sec:modulus}).}
Set $h := 3k$ and $B := \lceil n^{(1+\delta)/h} \rceil$, where $\delta \in (0, 1/5]$ is a fixed rational.
Let $D(r)$ count ordered pairs of distinct elements within the same color $A_i$ congruent modulo $r$, let $T_i(r)$ count all triples in $A_0 \times A_1 \times A_i$ with $r \mid R_i(x,y,z)$ (preserving multiplicity), and let $F_i(r) = T_i(r) - T_i^*$ count the \emph{false} triples ($r \mid R_i$ and $R_i \neq 0$).
Starting from $m = 1$, we greedily multiply $m$ by $h$ distinct primes $p_1,\ldots,p_h \in [B, 2B]$ avoiding all $\binom{k}{2}$ nonzero position differences $t_j - t_i$, at each step choosing $p$ to minimize $\Phi(mp) := n D(mp) + \sum_{i=2}^{k-1} T_i(mp)$.
Because $T_i^*$ is independent of $r$, minimizing $\Phi(mp)$ minimizes the combined error $E(mp) := n D(mp) + \sum_{i=2}^{k-1} F_i(mp)$.
Each nonzero integer difference or residual has magnitude at most $W \le 6 n^{2C}$ and hence at most $\log_B W = O_{k,C}(1)$ prime divisors in $[B, 2B]$, while Chebyshev's elementary bound supplies $\Omega(B / \log B)$ candidates.
Averaging over candidates cuts $E(m)$ by a factor $O((\log n)/B)$ per round, giving
\[
  M = \prod_{j=1}^{3k} p_j = \Theta_k(n^{1+\delta})
  \qquad\text{and}\qquad
  n D(M) + \sum_{i=2}^{k-1} F_i(M) = \Ot_{k,C}(n^{2-\delta}).
\]
To evaluate $T_i(r)$ deterministically and bit-exactly without floating-point FFTs or NTT prime searches, we use elementary integer Toom-$8$ convolution~\cite{Too63} in $\Ot(r^{\log_8 15}) \subseteq \Ot(r^{4/3})$ time, keeping total selection time within $\Ot(n^{26/15}) \ll n^{9/5} \le n^{2-\delta}$.
Simultaneously, we collect a list $Q$ of $L = \lceil \log_2(W+2) \rceil = O_C(\log n)$ small primes whose product strictly exceeds $W$, each of size $O_C(\log^2 n)$.

\paragraph{2. Residue-excluded false-triple filtering and first-pair key calibration (\Cref{sec:sparse}).}
Once $M$ is chosen, every position difference $t_j - t_i$ is a unit in $\cR := \Z/M\Z$.
We move every same-color modular bucket of size $c \ge 2$ into $P_i$ (so $\sum_i |P_i| \le D(M)$ because $c \le c(c-1)$), keeping singleton buckets in $A_i^\circ$ (where $x \mapsto x \bmod M$ is a bijection onto $S_i \subseteq \cR$ with inverse $\iota_i$).
Every solution touching at least one removed element is counted exactly once in $N_{\mathrm{out}}$ by scanning $(u, v) \in P_i \times A_{(i+1)\bmod k}$ and accepting only when $i$ is the \emph{minimum} removed position in the reconstructed tuple, in time $\Ot(n D(M)) = \Ot(n^{2-\delta})$.

On the retained sets $A_i^\circ$, we first call our dense modular counting oracle to compute the exact number $N_{\mathrm{mod}}$ of modular solutions in $\prod_{i=0}^{k-1} S_i$.
Because $b = t_1 - t_0$ is a unit modulo $M$, every modular solution is uniquely determined by its first pair $(x, y) \in A_0^\circ \times A_1^\circ$ via $s_j(x, y) := b^{-1}((t_1 - t_j)x + (t_j - t_0)y) \bmod M \in S_j$ ($2 \le j < k$).
How do we count the spurious modular solutions without ever touching genuine integer triples with $R_i = 0$?
For every $i \in \{2,\ldots,k-1\}$ and every small prime $q \in Q$, we bucket $A_0^\circ, A_1^\circ, A_i^\circ$ by their \emph{original integer values} modulo $q$.
For each of the at most $q^3$ bucket triples $(u, v, w)$ satisfying $R_i(u, v, w) \not\equiv 0 \pmod q$, we pass the mod-$M$ residues of those three buckets to a three-color modular linear congruence lister.
Crucially:
\begin{itemize}
  \item Every genuine integer triple has $R_i(x, y, z) = 0 \equiv 0 \pmod q$ and is \emph{completely excluded} from every call.
  \item Conversely, every false retained triple has $0 < |R_i(x, y, z)| \le W < \prod_{q \in Q} q$, so at least one $q \in Q$ fails to divide $R_i$ and detects it.
  \item Across all at most $(k-2)\sum_{q \in Q} q^3 = \poly_{k,C}(\log n)$ calls, the total output volume is bounded by $|Q| \sum_{i=2}^{k-1} F_i(M) = \Ot_{k,C}(n^{2-\delta})$.
\end{itemize}
Finally, we project each reported triple to its first-pair key $(x, y)$, sort and deduplicate all keys, and count the number $N_{\mathrm{bad}}$ of distinct keys satisfying $s_j(x, y) \in S_j$ for all $2 \le j < k$.
By single-valuedness of $\iota_i$ and invertibility of $b$, an extendable key reported at index $i$ must agree with the third entry of the report and hence corresponds to a unique spurious modular solution, giving the exact identity $N = N_{\mathrm{out}} + N_{\mathrm{mod}} - N_{\mathrm{bad}}$.

\paragraph{3. Cyclic balanced CRT bijection (\Cref{sec:dense}).}
To solve both modular $k$-pattern counting and three-color congruence listing over $\cR = \Z/M\Z$ (where $M = \prod_{j=1}^h p_j$ with $\ell \mid h$, taking $\ell = k$ for counting and $\ell = 3$ for listing), we arrange the $\ell$ positions on a cycle and partition the $h$ primes equally into blocks $P_{j, j+1}$ of $h/\ell$ primes on each edge $(j, j+1)$ (see \Cref{fig:crt-cycle}).
For each prime $p \in P_{j, j+1}$, position $j$ holds a coordinate $u_p \in \F_p$ and position $j+1$ holds a coordinate $v_p \in \F_p$.
Setting $(a_p, d_p) := (-s_j u_p - s_{j+1} v_p,\; u_p + v_p) \pmod p$ defines an invertible linear map (with determinant $s_{j+1} - s_j \in \F_p^\times$), so CRT gives an exact bijection between full tuples of valid labels $y_i \in \{0,\ldots,D_i-1\}$ (where $D_i = \Theta_h(M^{2/\ell})$) and parameter pairs $(a, d) \in \cR^2$.
Crucially, the $i$-th progression term satisfies
\[
  z_i \;\equiv\; a_p + s_i d_p \;\equiv\; (s_i - s_j) u_p + (s_i - s_{j+1}) v_p \pmod p.
\]
Whenever $i \in \{j, j+1\}$, the coefficient multiplying the coordinate owned by $i$ vanishes identically.
Thus $z_i \in \cR$ depends \emph{only} on $y_{-i}$, yielding $\ell$ coordinate-omitting indicator tables $Y_i(y_{-i}) \in \{0,1\}$ on a power-of-two side length $N = \Theta_h(M^{2/\ell})$ whose product $\prod_{i=0}^{\ell-1} Y_i(y_{-i}) = 1$ stands in exact bijection with modular affine patterns—for arbitrary instance-dependent unit-difference positions $s_0,\ldots,s_{\ell-1}$.

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[
    >=Latex,
    vertex/.style={circle, draw=DarkBlue!80, fill=blue!8, minimum size=0.85cm, font=\small\bfseries},
    edgelbl/.style={font=\scriptsize, fill=white, inner sep=1.5pt, align=center}
  ]
    \node[vertex] (v0) at (90:1.85cm) {$0$};
    \node[vertex] (v1) at (0:1.85cm) {$1$};
    \node[vertex] (v2) at (-90:1.85cm) {$2$};
    \node[vertex] (v3) at (180:1.85cm) {$3$};

    \draw[->, thick, DarkBlue!70] (v0) to[bend left=18] node[edgelbl, above right=1pt] {$P_{0,1}$\\$(u_p\text{ at }0,\, v_p\text{ at }1)$} (v1);
    \draw[->, thick, DarkBlue!70] (v1) to[bend left=18] node[edgelbl, below right=1pt] {$P_{1,2}$\\$(u_p\text{ at }1,\, v_p\text{ at }2)$} (v2);
    \draw[->, thick, DarkBlue!70] (v2) to[bend left=18] node[edgelbl, below left=1pt] {$P_{2,3}$\\$(u_p\text{ at }2,\, v_p\text{ at }3)$} (v3);
    \draw[->, thick, DarkBlue!70] (v3) to[bend left=18] node[edgelbl, above left=1pt] {$P_{3,0}$\\$(u_p\text{ at }3,\, v_p\text{ at }0)$} (v0);

    \node[draw, rounded corners=3pt, fill=gray!6, align=left, font=\footnotesize, inner sep=5.5pt, right=2.1cm of v1] (formula) {
      \textbf{At each prime $p \in P_{j, j+1}$:}\\[2pt]
      $a_p \equiv -s_j u_p - s_{j+1} v_p \pmod p$,\\
      $d_p \equiv u_p + v_p \pmod p$,\\[2pt]
      $z_i \equiv (s_i - s_j) u_p + (s_i - s_{j+1}) v_p \pmod p$.\\[3pt]
      $\bullet$ If $i = j$: coeff.\ of $u_p$ is $0$.\\
      $\bullet$ If $i = j+1$: coeff.\ of $v_p$ is $0$.\\
      $\bullet$ Otherwise: both $u_p, v_p$ lie in $y_{-i}$.\\[2pt]
      $\Longrightarrow\; z_i$ depends \emph{only} on $y_{-i}$,\\
      and $D_i = \prod_{p \in P_{i-1,i} \cup P_{i,i+1}} p = \Theta_h(M^{2/\ell})$.
    };
  \end{tikzpicture}
  \caption{The cyclic balanced CRT bijection (\Cref{lem:crt}) illustrated for $\ell = 4$. Partitioning the $h$ prime factors of $M$ equally across the $\ell$ directed cycle edges assigns each position $i$ exactly $2h/\ell$ prime coordinates, while ensuring that $z_i = a + s_i d$ modulo $M$ is completely determined by the remaining $\ell - 1$ labels $y_{-i}$.}
  \label{fig:crt-cycle}
\end{figure}

\paragraph{4. Two rectangular $r$-wise product engines and XOR-shift isolation (\Cref{sec:dense,sec:self-contained}).}
With the CRT tables $Y_0,\ldots,Y_{k-1}$ of side $N = \Theta_k(M^{2/k})$ in hand, counting all modular $k$-tuples amounts to evaluating
\[
  \sum_{x \in \{0,\ldots,N-1\}^{k-1}} Y_{k-1}(x) \sum_{\lambda=0}^{N-1} \prod_{i=0}^{k-2} Y_i(x_{-i}, \lambda).
\]
Splitting the last coordinate $\lambda$ into blocks of length at most $m = \lfloor N^{\alpha_{k-1}} \rfloor$ reduces this sum to $O(N^{1-\alpha_{k-1}})$ calls to a $(k-1)$-wise rectangular $0$-$1$ product of shape $(N,\ldots,N,m)$, costing $\Ot_k(N^{k - \alpha_{k-1}}) = \Ot_k(M^{2 - 2\alpha_{k-1}/k})$.
For three-color linear congruence listing ($a_0 u + a_1 v + a_2 w = 0$ in $\cR$), because $M$ is odd, scaling $(x_0, x_1, x_2) = (a_0 u,\, -2^{-1} a_1 v,\, a_2 w)$ converts the equation bijectively to $x_0 - 2x_1 + x_2 = 0$, which the $\ell = 3$ CRT bijection turns into triangle listing in a $3$-partite graph with $P = \Theta_k(M^{2/3})$ vertices per part.
Adapting Bringmann and Gorbachev's hierarchical box refinement and deterministic bit-by-bit XOR-shift isolation (\Cref{lem:box-listing}) converts any Boolean $r$-wise product of shape $(b,\ldots,b, b^\alpha)$ in time $\Ot(b^r)$ into an additive-output lister running in time $\Ot(P^{r^2/(r+\alpha)} + z)$, which for $r = 3$ costs $\Ot_k(M^{2 - 2\alpha_3/(3+\alpha_3)} + z)$.

To instantiate the rectangular $r$-wise product engine, we have two options:
\begin{itemize}
  \item \textbf{External sharper engine (\Cref{thm:bg-rwise}):} Bringmann and Gorbachev~\cite{BG26} give $\alpha_3 = 1/1536$ (and $\alpha_2 = 1/6$), yielding $\eta_4 = 1/3072$ and $\delta_4 = 1/9215$ for exact $4$-AP counting.
  \item \textbf{Self-contained coordinate-exchange engine (\Cref{thm:self-contained-rwise}):} Building on Kintali's pairing-and-subset-convolution exact summation~\cite[Lemma~5.1]{Kin26} and fast ranked subset convolution~\cite{BHKK07}, we pad the $r$ outer coordinates to $K = 2^{\lceil \log_2 r \rceil}$ binary words of length $\ell$ and halve $K$ at each recursion level.
  At each level, greedy codebooks build index-separating subsets $W_u \subseteq [p]$, admissible selector sets $C \in \cC$ meeting every directed difference $W_u \setminus W_v$, and swap strings $B_C$ having pairwise Hamming distance $> |E_u|/4$ on every omitted-bit set $E_u$.
  Pairing words $(x_i, y_i)$ into $z_i$ via the selector-controlled coordinate swap $x_i(e) = z_i(e, B_C(e))$, $y_i(e) = z_i(e, 1 - B_C(e))$, a disjoint subset convolution $H(C) = \sum_{U \sqcup V = C} A(U) D(V)$ forces the left and right summation indices to agree ($u = v$).
  Streamlining the off-diagonal selector pairs $(C_1, C_2)$ via a \emph{single} unconstrained $p$-bit subset $R = (C_1 \setminus W_u) \cup (C_2 \cap W_u)$ yields a single correction call per $C \in \cC$ whose factors share more than $s/8$ omitted positions, preserving the recursion invariant $s \ge 2 \cdot 264^j a$ down to $K = 1$ (where M\"obius and zeta transforms finish in $\Ot(2^\ell)$ time).
  This yields $\gamma_r = (4 \cdot 264^{\lceil \log_2 r \rceil})^{-1}$ in a completely self-contained manner—and combining it with $r = k$ XOR-shift box listing gives our self-contained additive output-sensitive full lister (\Cref{thm:listing}).
\end{itemize}

\subsection{Putting the Exponents Together}\label{subsec:exponent-assembly}

Let $\eta_k \in (0, 1/2]$ be the dense modular exponent savings in \Cref{thm:dense-interface}, so that both modular $k$-pattern counting and three-color congruence listing run in dense startup time $\Ot_k(M^{2 - \eta_k})$.
Balancing the modulus-selection error bound $\Ot_{k,C}(n^{2-\delta})$ against the dense startup cost $\Ot_k(M^{2 - \eta_k}) = \Ot_k(n^{(1+\delta)(2-\eta_k)})$ leads directly to the equation
\[
  (1 + \delta)(2 - \eta_k) \;=\; 2 - \delta
  \quad\Longleftrightarrow\quad
  \delta \;=\; \frac{\eta_k}{3 - \eta_k}.
\]
Because $\eta_k \le 1/2$, we automatically have $\delta \le 1/5$, so the $\Ot(n^{26/15})$ preprocessing cost of modulus selection (\Cref{thm:modulus}) is strictly dominated by $n^{9/5} \le n^{2-\delta}$.
Every remaining step—collision removal ($\Ot(n D(M))$), mod-$q$ bucketing ($\poly(\log n)$ calls with additive total output $\le |Q|\sum F_i(M)$), and key sorting/extendability checks—stays within $\Ot_{k,C}(n^{2-\delta})$.
For $k = 4$ with $\alpha_3 = 1/1536$, this immediately gives $\eta_4 = 1/3072$ and $\delta_4 = 1/9215$.

\section{Preliminaries}\label{sec:prelim}

This section fixes notation and computational conventions, recalls the rectangular $r$-wise matrix multiplication bound of~\cite{BG26}, and proves two elementary self-contained tools used in modulus selection: Chebyshev's lower bound on primes in dyadic intervals and deterministic exact Toom-$8$ integer polynomial multiplication.

\subsection{Computational Model and Notation}\label{subsec:model}

For a positive integer $a$, we write $[a] := \{1,\ldots,a\}$ when indexing $1$-based sets (such as bit positions or prime indices) and $\{0,\ldots,a-1\}$ explicitly whenever $0$-based indexing is used (such as residues or table coordinates).
For a tuple $x = (x_0,\ldots,x_{r-1})$ (or $(x_1,\ldots,x_r)$), we write $x_{-i}$ for the $(r-1)$-tuple obtained by deleting the $i$-th coordinate while preserving the order of all remaining coordinates.
We write $\ind{\varphi} \in \{0,1\}$ for the indicator of a predicate $\varphi$, and $U \sqcup V = C$ to denote a disjoint union ($U \cup V = C$ and $U \cap V = \varnothing$).

\paragraph{Word RAM model and multi-word simulation.}
We work on the deterministic word RAM with standard arithmetic, bitwise, comparison, and memory-access instructions on $w$-bit words.
In our main theorems, the ambient parameters $k, c, C, D, r$ are fixed constants independent of the instance size $n$.
Notice that every table or array allocated by our algorithms has size bounded by its $\Ot_{k,C,D}(n^2)$ running time (specifically, $M \le 4^{3k} n^{6/5}$ and all dense CRT and product tables have size at most $O_k(M^2) = O_k(n^{12/5})$), so all memory addresses fit in $(3 + o(1)) \log_2 n = O(\log n)$ bits with an absolute constant independent of $k, C, D$.
Only \emph{integer operands} (such as input elements $|x| \le n^C$, residuals $|R_i| \le 6 n^{2C}$, radix-encoded vectors, and powers tested during binary search) require $O_{k,C,D,\delta}(\log n)$ bits; for fixed parameters, each such operand occupies $O_{k,C,D,\delta}(1)$ standard $\Theta(\log n)$-bit machine words, and every elementary arithmetic operation (addition, subtraction, multiplication, integer division with remainder, and extended Euclidean modular inversion) executes deterministically in $\poly_{k,C,D,\delta}(\log n)$ bit-exact word operations.
Thus any algorithm in this paper whose running time is $\Ot_{k,C,D}(T)$ and whose allocated memory is $\Ot_{k,C,D}(T)$ on an $O_{k,C,D}(\log n)$-bit word RAM automatically runs in time $\Ot_{k,C,D}(T)$ on a standard $O(\log n)$-bit word RAM.

\paragraph{Asymptotic conventions and rational power thresholds.}
Throughout, $\Ot(\cdot)$ hides factors polynomial in $\log(2n)$ (or $\log M$ / $\log N$ in dense subroutines whose parameter is $M$ or $N$); subscripts such as $O_{k,C}(\cdot)$ and $\Ot_{k,C}(\cdot)$ indicate that the hidden constant and polylogarithmic exponent may depend only on the subscripted fixed parameters (and, in parametric statements, on the assumed $r$-wise product algorithms and their exponents), never on the input instance.
Whenever an algorithm requires an integer threshold of the form $\lceil N^{u/v} \rceil$ or $\lfloor N^{u/v} \rfloor$ for a \emph{fixed} rational $u/v \in (0, 1]$, it is computed deterministically and without floating-point arithmetic via binary search over integers $x \in \{1,\ldots,N\}$ comparing $x^v$ against $N^u$ by repeated squaring in $\poly_{u,v}(\log(2N))$ time and $O_{u,v}(\log(2N))$ bits; likewise, the smallest power of two at least $N^{u/v}$ is found by binary search over exponents $e$ with $1 \le 2^e \le 2N$ (or $2^e \le N$ whenever $N$ is itself a power of two).

\subsection{Rectangular \texorpdfstring{$r$}{r}-Wise Matrix Multiplication}\label{subsec:rwise}

Let $r \ge 2$ be an integer, and let $N \ge 2$ and $m \ge 1$ be integers.
Given $r$ tables $X_1,\ldots,X_r : \{0,\ldots,N-1\}^{r-1} \times \{0,\ldots,m-1\} \to \{0,1\}$, their \emph{exact integer $r$-wise product} of shape $(N,\ldots,N,m)$ is the table $T : \{0,\ldots,N-1\}^r \to \{0,\ldots,m\}$ defined by
\begin{equation}\label{eq:rwise-int}
  T(x) \;:=\; \sum_{\lambda=0}^{m-1} \prod_{i=1}^{r} X_i(x_{-i}, \lambda) \qquad \text{for all } x \in \{0,\ldots,N-1\}^r.
\end{equation}
Their \emph{Boolean $r$-wise product} is the table $T^{\mathrm{bool}} : \{0,\ldots,N-1\}^r \to \{0,1\}$ given by
\begin{equation}\label{eq:rwise-bool}
  T^{\mathrm{bool}}(x) \;:=\; \bigvee_{\lambda=0}^{m-1} \bigwedge_{i=1}^{r} X_i(x_{-i}, \lambda) \;=\; \ind{T(x) > 0}.
\end{equation}
Thus any deterministic algorithm computing the exact integer $r$-wise product~\eqref{eq:rwise-int} on $0$-$1$ tables immediately computes the Boolean $r$-wise product~\eqref{eq:rwise-bool} in the same time by testing positivity of each entry.

In addition to our completely self-contained engine (\Cref{thm:self-contained-rwise}, proved in \Cref{subsec:self-rwise}), we obtain our sharpest explicit constant for $k = 4$ (and $k = 3$) by invoking the deterministic polylogarithmic-overhead integer branch of Bringmann and Gorbachev's rectangular $r$-wise matrix multiplication theorem.

\begin{theorem}[{\cite[Theorem~1.1, Section~2, Section~3, and Theorem~A.1]{BG26}}]\label{thm:bg-rwise}
Fix an integer $r \ge 2$. Define the sequence $(c_j)_{j \ge 2}$ by $c_2 := 6$ and $c_j := (32 c_{j-1})^2$ for $j \ge 3$, and set $\alpha_3^{\mathrm{BG}} := 1/1536$ and $\alpha_r^{\mathrm{BG}} := 1/c_r$ for $r \neq 3$.
Given integers $N \ge 2$ and $1 \le m \le N^{\alpha_r^{\mathrm{BG}}}$, and $r$ tables $X_1,\ldots,X_r : \{0,\ldots,N-1\}^{r-1} \times \{0,\ldots,m-1\} \to \{0,1\}$, the exact integer $r$-wise product~\eqref{eq:rwise-int} can be computed deterministically in time $\Ot_r(N^r)$ on a word RAM with $O_r(\log N)$-bit words.
\end{theorem}

\begin{remark}[Verification of model and determinism in \Cref{thm:bg-rwise}]\label{rem:bg-model}
We note for precision that~\cite[Section~2, p.~7]{BG26} explicitly specifies the integer word RAM model with $\Theta(\log \mathcal{N})$-bit words (where $\mathcal{N}$ is the input size, so $\Theta(\log \mathcal{N}) = \Theta_r(\log N)$ for $0$-$1$ inputs of shape $(N,\ldots,N,m)$ and outputs in $\{0,\ldots,m\}$).
Both the $r = 3$ polylogarithmic-overhead bound $\alpha_3^{\mathrm{BG}} = 1/1536$~\cite[pp.~2, 11]{BG26} and the general-$r$ recursion $c_2 = 6$, $c_j = (32 c_{j-1})^2$~\cite[Theorem~A.1, pp.~24--27]{BG26} (which uses $c_3 = (32\cdot 6)^2$ rather than substituting the $r=3$ special case into the recursion) rely solely on deterministic greedy constructions of shy hash functions~\cite[Lemmas~4.2--4.3]{BG26} and deterministic classical rectangular matrix multiplication~\cite[Theorem~2.1]{BG26} (Coppersmith~\cite{Cop82}; see Williams~\cite[Lemma~C.1]{Wil18}), without invoking the $n^{o(1)}$-overhead branch~\cite[Theorem~2.2]{BG26} or assuming arbitrary-ring word arithmetic.
\end{remark}

\subsection{Elementary Prime Supply and Exact Toom-\texorpdfstring{$8$}{8} Convolution}\label{subsec:elementary-tools}

To keep our prime-product modulus selection in \Cref{sec:modulus} entirely self-contained and free of analytic number theory black boxes or floating-point FFTs, we record two short classical lemmas with complete proofs.

\begin{lemma}[Chebyshev's Dyadic Prime Supply]\label{lem:chebyshev}
For all sufficiently large integers $u \ge 1$, the half-open interval $(u, 2u]$ contains $\Omega(u / \ln u)$ primes.
\end{lemma}

\begin{proof}
Let $\vartheta(v) := \sum_{p \le v} \ln p$ (summed over primes $p \le v$).
For every integer $v \ge 2$, every prime $p \in (\lceil v/2 \rceil, v]$ divides $v!$ and divides neither $\lfloor v/2 \rfloor!$ nor $\lceil v/2 \rceil!$, so $p$ divides $\binom{v}{\lfloor v/2 \rfloor}$.
Consequently, $\vartheta(v) - \vartheta(\lceil v/2 \rceil) \le \ln \binom{v}{\lfloor v/2 \rfloor} \le v \ln 2$.
Iterating $v_0 := v$, $v_{j+1} := \lceil v_j / 2 \rceil$ until $v_r = 1$ (which takes $r \le \lceil \log_2 v \rceil + 1$ steps, with $v_j \le v/2^j + 1$ by induction) gives
\begin{equation}\label{eq:theta-upper}
  \vartheta(v) \;\le\; \sum_{j=0}^{r-1} v_j \ln 2 \;\le\; \bigl(2v + O(\log v)\bigr) \ln 2.
\end{equation}
On the other hand, since $\binom{2u}{u}$ is the largest of the $2u+1$ terms in $(1+1)^{2u} = 4^u$, we have $\binom{2u}{u} \ge 4^u / (2u + 1)$.
By Legendre's formula, the exponent of a prime $p$ in $\binom{2u}{u}$ is
\[
  e_p \;=\; \sum_{j \ge 1} \Bigl(\bigl\lfloor \tfrac{2u}{p^j} \bigr\rfloor - 2\bigl\lfloor \tfrac{u}{p^j} \bigr\rfloor\Bigr).
\]
Each summand lies in $\{0, 1\}$ and vanishes for $p^j > 2u$, so $e_p \ln p \le \ln(2u)$ for every $p \le \sqrt{2u}$.
For $p > \sqrt{2u}$, only $j = 1$ can be nonzero, giving $e_p \in \{0,1\}$; moreover, if $2u/3 < p \le u$, then $\lfloor 2u/p \rfloor = 2$ and $\lfloor u/p \rfloor = 1$, so $e_p = 0$.
Taking logarithms of $\binom{2u}{u} \ge 4^u/(2u+1)$ therefore yields
\[
  2u \ln 2 - \ln(2u + 1) \;\le\; \sqrt{2u}\ln(2u) + \vartheta\bigl(\lfloor 2u/3 \rfloor\bigr) + \bigl(\vartheta(2u) - \vartheta(u)\bigr).
\]
By~\eqref{eq:theta-upper}, $\vartheta(\lfloor 2u/3 \rfloor) \le \frac{4}{3} u \ln 2 + O(\log u)$.
Subtracting gives $\vartheta(2u) - \vartheta(u) \ge \frac{2}{3} u \ln 2 - O(\sqrt{u}\ln u) = \Omega(u)$ for all sufficiently large $u$.
Since each prime $p \in (u, 2u]$ contributes at most $\ln(2u)$ to $\vartheta(2u) - \vartheta(u)$, there are at least $\Omega(u / \ln u)$ primes in $(u, 2u]$.
\end{proof}

\begin{lemma}[Deterministic Exact Toom-$8$ Integer Convolution]\label{lem:toom8}
Let $r \ge 1$ and $B_{\mathrm{val}} \ge 2$ be integers. Given two polynomials $U(X) = \sum_{a=0}^{r-1} U_a X^a$ and $V(X) = \sum_{a=0}^{r-1} V_a X^a$ with integer coefficients satisfying $|U_a|, |V_a| \le B_{\mathrm{val}}$, their exact integer product $W(X) = U(X)V(X) = \sum_{a=0}^{2r-2} W_a X^a$ can be computed deterministically in time $\Ot(r^{\log_8 15}) \subseteq \Ot(r^{4/3})$ on a word RAM with $O(\log(r B_{\mathrm{val}}))$-bit words, where $\Ot$ hides factors polynomial in $\log(2 r B_{\mathrm{val}})$.
\end{lemma}

\begin{proof}
Pad both polynomials with zeros to length $s = 8^d$, the smallest power of $8$ with $s \ge r$ (so $s < 8r$ and $d = O(\log(2r))$).
We describe a recursive procedure $\textsc{Mul}(P, Q, s)$ that multiplies two polynomials $P, Q \in \Z[X]$ of degree less than $s = 8^d$.
If $s = 1$, return $P_0 Q_0$ directly.
Otherwise, write $s' := s/8$ and decompose
\[
  P(X) = \sum_{j=0}^{7} P_j(X) Y^j, \qquad Q(X) = \sum_{j=0}^{7} Q_j(X) Y^j, \qquad \text{where } Y := X^{s'},
\]
and each block $P_j, Q_j$ has degree less than $s'$.
For each evaluation point $y \in \{0, 1, \ldots, 14\}$, evaluate the two degree-$< s'$ polynomials
\[
  \widetilde{P}_y(X) := \sum_{j=0}^{7} y^j P_j(X), \qquad \widetilde{Q}_y(X) := \sum_{j=0}^{7} y^j Q_j(X),
\]
and recursively compute the $15$ products $\widetilde{R}_y(X) := \textsc{Mul}(\widetilde{P}_y, \widetilde{Q}_y, s')$ of degree at most $2s' - 2$.

Viewed as a polynomial in $Y$, the bivariate product
\[
  R(X, Y) \;:=\; \biggl(\sum_{j=0}^7 P_j(X) Y^j\biggr)\biggl(\sum_{j=0}^7 Q_j(X) Y^j\biggr) \;=\; \sum_{m=0}^{14} R_m(X) Y^m
\]
has degree at most $14$ in $Y$ and exact integer-coefficient blocks $R_m(X) \in \Z[X]$ of degree at most $2s' - 2$, satisfying $R(X, y) = \widetilde{R}_y(X)$ for $y = 0, 1, \ldots, 14$.
The $15 \times 15$ integer Vandermonde matrix $V = (y^m)_{0 \le y, m \le 14}$ is invertible (a nonzero polynomial of degree at most $14$ has at most $14$ roots) with fixed positive integer determinant $D := \det(V) = \prod_{m=1}^{14} m!$.
Precompute the fixed $15 \times 15$ integer matrix $M_V := D \cdot V^{-1}$.
For each $X$-degree $t \in \{0, \ldots, 2s' - 2\}$, multiplying the vector $(\widetilde{R}_0[t], \ldots, \widetilde{R}_{14}[t])^\top$ by $M_V$ and dividing each entry by $D$ is guaranteed to be exact and recovers the exact integer vector $(R_0[t], \ldots, R_{14}[t])^\top$.
Finally, substitute $Y = X^{s'}$ by shifting each $R_m(X)$ by $m s'$ and summing (at most two blocks overlap at any degree).

\paragraph{Bit-length analysis.}
Let $\Lambda := \sum_{j=0}^{7} 14^j$ (a fixed absolute constant).
At recursion depth $\tau \in \{0, \ldots, d\}$, every input coefficient of $\textsc{Mul}$ has absolute value at most $B_{\mathrm{val}} \Lambda^\tau \le B_{\mathrm{val}} \Lambda^d = B_{\mathrm{val}} s^{\log_8 \Lambda}$.
Crucially, the recovered output at any node at depth $\tau$ is the \emph{exact} product of that node's two inputs of degree $< s/8^\tau$; hence every coefficient of $\widetilde{R}_y(X)$ at depth $\tau$ has absolute value at most $(s/8^\tau)(B_{\mathrm{val}} \Lambda^{\tau+1})^2 \le s B_{\mathrm{val}}^2 \Lambda^{2d}$.
Multiplying by the fixed constant matrix $M_V$ before dividing by $D$ multiplies magnitudes only by a fixed absolute constant (never compounding across levels on the upward pass).
Thus every intermediate integer throughout the recursion has magnitude at most $(r B_{\mathrm{val}})^{O(1)}$ and fits in $O(\log(r B_{\mathrm{val}}))$ bits, so each arithmetic operation takes $\poly(\log(2 r B_{\mathrm{val}}))$ time.

\paragraph{Time bound.}
Each call of size $s > 1$ makes $15$ recursive calls of size $s/8$ and performs $O(s)$ integer operations for evaluation, interpolation, and shift-addition.
By the Master Theorem, the total number of integer operations is $O(s^{\log_8 15}) = O(r^{\log_8 15})$.
Since $15 < 16 = 8^{4/3}$, we have $\log_8 15 < 4/3$, yielding total bit-exact time $\Ot(r^{\log_8 15}) \subseteq \Ot(r^{4/3})$.
\end{proof}

\section{Deterministic Prime-Product Modulus Selection with Multiplicity}\label{sec:modulus}

In this section we prove our deterministic modulus-selection theorem, which constructs a product $M$ of $3k$ distinct primes in $[B, 2B]$ that simultaneously makes all pairwise position differences invertible modulo $M$ and drives down a weighted combination of same-color collisions and false modular triples, while also outputting a small auxiliary prime list $Q$ for integer-residual verification.

\begin{theorem}[Multiplicity-Preserving Modulus Selection]\label{thm:modulus}
Fix an integer $k \ge 3$, a real constant $C > 0$, and a rational constant $\delta \in (0, 1/5]$.
There is a deterministic algorithm on an $O_{k,C,\delta}(\log n)$-bit word RAM running in time $\Ot_{k,C,\delta}(n^{26/15})$ that, given $n \ge 2$, pairwise distinct integers $t_0,\ldots,t_{k-1}$, and (possibly overlapping) sets $A_0,\ldots,A_{k-1} \subseteq \Z$ each of size at most $n$ with $|t_i| \le n^C$ and $|x| \le n^C$ for all $0 \le i < k$ and all $x \in A_i$, defines
\[
  h := 3k, \qquad
  B := \bigl\lceil n^{(1+\delta)/h} \bigr\rceil, \qquad
  b := t_1 - t_0,
\]
and for each $i \in \{2,\ldots,k-1\}$ the linear residual
\[
  R_i(x, y, z) \;:=\; b z - (t_1 - t_i) x - (t_i - t_0) y,
\]
together with the same-color collision count and false-triple counts (for any positive integer $m$, preserving original element multiplicities)
\begin{align*}
  D(m) &\;:=\; \sum_{i=0}^{k-1} \#\bigl\{(x, x') \in A_i^2 : x \neq x' \text{ and } m \mid (x - x')\bigr\}, \\
  F_i(m) &\;:=\; \#\bigl\{(x, y, z) \in A_0 \times A_1 \times A_i : m \mid R_i(x, y, z) \text{ and } R_i(x, y, z) \neq 0\bigr\},
\end{align*}
and produces both of the following outputs:
\begin{enumerate}[label=(\arabic*)]
  \item If $B < 3$ or the interval $[B, 2B]$ contains fewer than $h$ primes that do not divide any nonzero difference $t_j - t_i$ ($0 \le i < j < k$), the algorithm reports this exceptional event. This branch occurs only for $n$ bounded by a constant $n_0(k, C, \delta)$ depending solely on the fixed parameters. Otherwise, the algorithm outputs $h$ distinct primes $p_1,\ldots,p_h \in [B, 2B]$ avoiding all $t_j - t_i$ ($i \neq j$), together with their product $M = \prod_{j=1}^h p_j$, satisfying
  \begin{equation}\label{eq:modulus-bounds}
    n^{1+\delta} \;\le\; M \;\le\; 4^h n^{1+\delta}
    \qquad\text{and}\qquad
    n D(M) + \sum_{i=2}^{k-1} F_i(M) \;=\; \Ot_{k,C,\delta}(n^{2-\delta}).
  \end{equation}
  \item A list $Q$ of $O_C(\log(2n))$ distinct primes, each of magnitude $O_C(\log^2(2n))$, whose product satisfies $\prod_{q \in Q} q > |R_i(x, y, z)|$ for every $i \in \{2,\ldots,k-1\}$ and every $(x, y, z) \in A_0 \times A_1 \times A_i$.
\end{enumerate}
\end{theorem}

We decompose the proof of \Cref{thm:modulus} into two supporting lemmas—supply of primes and evaluation of the multiplicity-preserving score—and then carry out the greedy selection.

\begin{lemma}[Candidate Primes and Auxiliary Prime List $Q$]\label{lem:prime-supply}
Under the setup of \Cref{thm:modulus}, let $H := \max(\{1\} \cup \{|t_i| : 0 \le i < k\} \cup \bigcup_{i=0}^{k-1} \{|x| : x \in A_i\})$ and $W := 6 H^2$.
\begin{enumerate}[label=(\roman*)]
  \item Every triple $(x,y,z) \in A_0 \times A_1 \times A_i$ ($2 \le i < k$) satisfies $|R_i(x,y,z)| \le W$, and every element difference $|x - x'|$ ($x, x' \in A_i$) and position difference $|t_j - t_i|$ is at most $2H \le W$.
  \item The list $Q$ of the first $L := \lceil \log_2(W + 2) \rceil = O_C(\log(2n))$ primes satisfies $\prod_{q \in Q} q > W$, has maximum prime $O((1+L)^2) = O_C(\log^2(2n))$, and can be computed deterministically in $\poly_C(\log(2n))$ time.
  \item The threshold $B = \lceil n^{(1+\delta)/h} \rceil$ and the list $\cP_0$ of all primes in $[B, 2B]$ not dividing any $t_j - t_i$ ($i \neq j$) can be computed deterministically in time $\Ot_{k,C,\delta}(B^2)$. Moreover, for all sufficiently large $n \ge n_0(k, C, \delta)$, we have $B \ge 3$ and $|\cP_0| = \Omega(B / \log B) \ge 2h$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (i), since $|t_j - t_\ell| \le 2H$ and $|x|, |y|, |z| \le H$, the triangle inequality gives
\[
  |R_i(x, y, z)| \;\le\; |b|\,|z| + |t_1 - t_i|\,|x| + |t_i - t_0|\,|y| \;\le\; 2H^2 + 2H^2 + 2H^2 \;=\; 6H^2 \;=\; W,
\]
and $|x - x'| \le 2H \le 6H^2 = W$.

For (ii), since every prime is at least $2$, the product of the first $L$ primes is at least $2^L \ge W + 2 > W$.
Applying \Cref{lem:chebyshev} with $u = L^2$ shows that for all sufficiently large $L$, the interval $(L^2, 2L^2]$ alone already contains $\Omega(L^2 / \log L) \ge L$ primes; hence the $L$-th prime is $O((1+L)^2) = O_C(\log^2(2n))$.
Testing consecutive integers by trial division up to their square root finds all $L$ primes in $O((1+L)^3) = \poly_C(\log(2n))$ time, without ever computing their product.

For (iii), write the fixed positive rational $(1+\delta)/h$ as $u/v$ in lowest terms; binary search comparing $x^v$ against $n^u$ computes $B$ in $\poly_{k,\delta}(\log(2n))$ time.
Testing every integer $p \in [B, 2B]$ for primality by trial division up to $\sqrt{2B}$ and checking $p \nmid (t_j - t_i)$ for all $\binom{k}{2}$ pairs takes time $\Ot_{k,C}(B^{3/2}) \subseteq \Ot_{k,C}(B^2)$.
Every nonzero integer $\Delta$ with $|\Delta| \le W \le 6 n^{2C}$ has at most
\begin{equation}\label{eq:prime-divisor-bound}
  \frac{\ln W}{\ln B} \;\le\; \frac{\ln(6 n^{2C})}{\frac{1+\delta}{h} \ln n} \;=\; O_{k,C}(1)
\end{equation}
distinct prime divisors at least $B$ (for $B \ge 2$).
Hence at most $\binom{k}{2} \cdot O_{k,C}(1) = O_{k,C}(1)$ primes in $[B, 2B]$ are forbidden by position differences.
Since $B \ge n^{1/h} \to \infty$ as $n \to \infty$, \Cref{lem:chebyshev} guarantees $|\cP_0| = \Omega(B / \log B) - O_{k,C}(1) = \Omega(B / \log B) \ge 2h$ and $B \ge 3$ for all $n \ge n_0(k, C, \delta)$.
\end{proof}

Next, for any modulus $r \ge 1$ and $i \in \{2,\ldots,k-1\}$, let
\begin{align*}
  T_i(r) &\;:=\; \#\bigl\{(x, y, z) \in A_0 \times A_1 \times A_i : r \mid R_i(x, y, z)\bigr\}, \\
  T_i^* &\;:=\; \#\bigl\{(x, y, z) \in A_0 \times A_1 \times A_i : R_i(x, y, z) = 0\bigr\}.
\end{align*}
Define the computable score $\Phi(r)$ and the true error potential $E(r)$ by
\begin{equation}\label{eq:score-potential}
  \Phi(r) \;:=\; n D(r) + \sum_{i=2}^{k-1} T_i(r),
  \qquad
  E(r) \;:=\; n D(r) + \sum_{i=2}^{k-1} F_i(r) \;=\; \Phi(r) - \sum_{i=2}^{k-1} T_i^*.
\end{equation}
Because $T_i^*$ counts original triples with $R_i = 0$ (which satisfy $r \mid R_i$ for every $r$), the difference $\Phi(r) - E(r) = \sum_{i=2}^{k-1} T_i^*$ is independent of $r$.

\begin{lemma}[Exact Multiplicity-Preserving Scoring]\label{lem:single-score}
Under the setup of \Cref{thm:modulus}, given any integer modulus $r \in \{1, \ldots, (2B)^h\}$, the exact integer $\Phi(r)$ can be computed deterministically in time $\Ot_{k,C}(n + r^{4/3})$ on an $O_{k,C}(\log n)$-bit word RAM.
\end{lemma}

\begin{proof}
To compute $D(r)$, for each color $i \in \{0,\ldots,k-1\}$ we allocate a bucket-count array of length $r$ initialized to zero, scan all $x \in A_i$, and increment the counter at $x \bmod r \in \{0,\ldots,r-1\}$.
If bucket $s$ receives $c_s$ elements of $A_i$, it contributes $c_s(c_s - 1)$ ordered pairs of distinct original elements of $A_i$ congruent modulo $r$; summing over $s$ and $i$ yields $D(r)$ in $\Ot_{k,C}(n + r)$ time.

To compute $T_i(r)$ for each fixed $i \in \{2,\ldots,k-1\}$, note that $R_i(x, y, z) \equiv 0 \pmod r$ if and only if
\[
  (t_1 - t_i) x + (t_i - t_0) y \;\equiv\; b z \pmod r.
\]
Construct three length-$r$ multiplicity histograms $U, V, Z$ indexed by $\{0,\ldots,r-1\}$:
\begin{align*}
  U_a &\;:=\; \#\bigl\{x \in A_0 : (t_1 - t_i) x \equiv a \pmod r\bigr\}, \\
  V_{a'} &\;:=\; \#\bigl\{y \in A_1 : (t_i - t_0) y \equiv a' \pmod r\bigr\}, \\
  Z_s &\;:=\; \#\bigl\{z \in A_i : b z \equiv s \pmod r\bigr\}.
\end{align*}
Each histogram entry lies in $\{0,\ldots,n\}$ and retains full multiplicity of collisions within each color as well as overlapping elements across colors.
By \Cref{lem:toom8} (with $B_{\mathrm{val}} = n$), we compute the exact integer polynomial product $W(X) = \bigl(\sum_{a=0}^{r-1} U_a X^a\bigr)\bigl(\sum_{a'=0}^{r-1} V_{a'} X^{a'}\bigr) = \sum_{t=0}^{2r-2} W_t X^t$ in time $\Ot(r^{\log_8 15}) \subseteq \Ot(r^{4/3})$.
Folding modulo $X^r - 1$ (setting $W_t := 0$ for $t > 2r - 2$) and taking the inner product with $Z$ yields
\[
  T_i(r) \;=\; \sum_{s=0}^{r-1} Z_s \bigl(W_s + W_{s+r}\bigr) \;=\; \sum_{s=0}^{r-1} Z_s \sum_{\substack{0 \le a, a' < r \\ a + a' \equiv s \pmod r}} U_a V_{a'}.
\]
Since $n^{(1+\delta)/h} \ge 1$ implies $B = \lceil n^{(1+\delta)/h} \rceil \le 2 n^{(1+\delta)/h}$, we have $r \le (2B)^h \le 4^h n^{1+\delta}$ and $\Phi(r) \le (2k - 2) n^3$, so all integers and array addresses fit in $O_{k,C}(\log n)$ bits, and the total time across all $k - 2$ indices $i$ is $\Ot_{k,C}(n + r^{4/3})$.
\end{proof}

\begin{proof}[Proof of \Cref{thm:modulus}]
Compute $Q$, $B$, and the forbidden-free prime list $\cP_0 \subseteq [B, 2B]$ using \Cref{lem:prime-supply}.
If $B < 3$ or $|\cP_0| < h$, report this branch and return $Q$; by \Cref{lem:prime-supply}(iii), this occurs only when $n < n_0(k, C, \delta)$.

Otherwise, initialize $m_0 := 1$ and $\cP^{(0)} := \cP_0$.
For rounds $s = 1, 2, \ldots, h$:
\begin{enumerate}[label=\arabic*.]
  \item For every available prime $p \in \cP^{(s-1)}$, evaluate $\Phi(m_{s-1} p)$ using \Cref{lem:single-score}.
  \item Select $p_s \in \cP^{(s-1)}$ minimizing $\Phi(m_{s-1} p)$ (breaking ties in favor of the smallest prime).
  \item Set $m_s := m_{s-1} p_s$ and $\cP^{(s)} := \cP^{(s-1)} \setminus \{p_s\}$.
\end{enumerate}
Output $p_1,\ldots,p_h$, $M := m_h = \prod_{s=1}^h p_s$, and $Q$.

\paragraph{Correctness and error bound.}
Since each $p_s \in [B, 2B]$ and $B = \lceil n^{(1+\delta)/h} \rceil$ satisfies $n^{(1+\delta)/h} \le B \le 2 n^{(1+\delta)/h}$ (as $n^{(1+\delta)/h} \ge 1$), we have
\[
  n^{1+\delta} \;\le\; B^h \;\le\; M \;\le\; (2B)^h \;\le\; 4^h n^{1+\delta}.
\]
By~\eqref{eq:score-potential}, in every round $s \in [h]$, choosing $p_s \in \cP^{(s-1)}$ to minimize $\Phi(m_{s-1} p)$ equally minimizes $E(m_{s-1} p)$.
Consider any error item contributing to $E(m_{s-1})$: it is either an ordered same-color pair $(x, x') \in A_i^2$ ($x \neq x'$) with $m_{s-1} \mid (x - x')$ (weighted by $n$), or a triple $(x, y, z) \in A_0 \times A_1 \times A_i$ with $R_i(x,y,z) \neq 0$ and $m_{s-1} \mid R_i(x,y,z)$ (weighted by $1$).
Because $p \in \cP^{(s-1)}$ is distinct from the prime factors of $m_{s-1}$, we have $m_{s-1} p \mid \Delta$ if and only if $m_{s-1} \mid \Delta$ and $p \mid \Delta$; in particular, moving from $m_{s-1}$ to $m_{s-1} p$ introduces no new errors, and every error item in $E(m_{s-1})$ survives for at most $\lfloor \ln W / \ln B \rfloor \le \kappa$ primes $p \in \cP^{(s-1)}$, where $\kappa = O_{k,C}(1)$ by~\eqref{eq:prime-divisor-bound}.
Summing over all $p \in \cP^{(s-1)}$ and taking the minimum gives
\[
  E(m_s) \;=\; \min_{p \in \cP^{(s-1)}} E(m_{s-1} p)
  \;\le\; \frac{1}{|\cP^{(s-1)}|} \sum_{p \in \cP^{(s-1)}} E(m_{s-1} p)
  \;\le\; \frac{\kappa}{|\cP^{(s-1)}|} \, E(m_{s-1}).
\]
For $n \ge n_0(k, C, \delta)$, \Cref{lem:prime-supply}(iii) gives $|\cP^{(s-1)}| \ge |\cP_0| - (h-1) \ge |\cP_0|/2 = \Omega(B / \log B)$, so $E(m_s) \le O_{k,C,\delta}\bigl((\log n)/B\bigr)\, E(m_{s-1})$.
(For the finitely many smaller $n$ that still satisfy $|\cP_0| \ge h$ and $B \ge 3$, the same bound holds after enlarging the hidden constant depending only on $k, C, \delta$.)
Since $E(1) = n D(1) + \sum_{i=2}^{k-1} F_i(1) \le k n^3 + (k-2) n^3 = (2k-2) n^3$, iterating over $s = 1, \ldots, h$ yields
\[
  n D(M) + \sum_{i=2}^{k-1} F_i(M) \;=\; E(M)
  \;\le\; O_{k,C,\delta}\!\left(\frac{(\log n)^h}{B^h}\right) n^3
  \;=\; O_{k,C,\delta}\!\bigl(n^{2-\delta} (\log n)^h\bigr)
  \;=\; \Ot_{k,C,\delta}(n^{2-\delta}),
\]
using $B^h \ge n^{1+\delta}$.

\paragraph{Running time and word length.}
There are $h = 3k$ rounds, at most $|\cP_0| \le 2B$ candidate primes per round, and every candidate modulus satisfies $r = m_{s-1} p \le (2B)^h$.
Combining \Cref{lem:prime-supply} and \Cref{lem:single-score}, the total running time is
\[
  \Ot_{k,C,\delta}\!\Bigl(B^2 + B\bigl(n + ((2B)^h)^{4/3}\bigr)\Bigr).
\]
Since $B = O(n^{(1+\delta)/h})$, $h = 3k \ge 9$, and $1 + \delta \le 6/5$, we have:
\begin{itemize}
  \item $B^2 = O(n^{2(1+\delta)/h}) \le O(n^{4/15})$,
  \item $B n = O(n^{1 + (1+\delta)/h}) \le O(n^{17/15})$, and
  \item $B \cdot ((2B)^h)^{4/3} = O_k\bigl(n^{(1+\delta)(4/3 + 1/h)}\bigr) \le O_k\bigl(n^{(6/5)(13/9)}\bigr) = O_k(n^{26/15})$.
\end{itemize}
All terms are bounded by $\Ot_{k,C,\delta}(n^{26/15})$.
Every table size, address, and intermediate integer is polynomially bounded in $n$ (with exponent depending only on $k, C, \delta$), so $O_{k,C,\delta}(\log n)$-bit words suffice.
\end{proof}

\section{Cyclic CRT Bijection and the Dense Modular Interface}\label{sec:dense}

This section builds the dense modular interface consumed by our sparse-to-dense reduction.
We first state the main interface theorem (\Cref{thm:dense-interface}) parametrically over any deterministic short-inner-dimension $r$-wise $0$-$1$ product primitive, along with the two core building blocks that power it: the cyclic balanced CRT bijection (\Cref{lem:crt}) and the deterministic XOR-shift box-isolation listing reduction (\Cref{lem:box-listing}).
We immediately derive \Cref{thm:dense-interface} from these two lemmas, and then prove \Cref{lem:crt,lem:box-listing} in \Cref{subsec:crt-proof,subsec:box-listing-proof}.

\subsection{Dense Modular Interface and Top-Down Proof}\label{subsec:dense-interface}

\begin{theorem}[Dense Modular Counting and Three-Color Congruence Listing]\label{thm:dense-interface}
Fix an integer $k \ge 3$, and suppose there exist computable rational constants $\alpha_3, \alpha_{k-1} \in (0, 1]$ such that for $r \in \{3, k-1\}$, the exact integer $r$-wise product~\eqref{eq:rwise-int} of $0$-$1$ tables of shape $(N,\ldots,N,m)$ with $N \ge 2$ a power of two and $1 \le m \le N^{\alpha_r}$ can be computed deterministically in time $\Ot_r(N^r)$ on an $O_r(\log N)$-bit word RAM.
Define
\begin{equation}\label{eq:eta-def}
  \eta_{\mathrm{c}} := \frac{2\alpha_{k-1}}{k},
  \qquad
  \eta_{\mathrm{l}} := \frac{2\alpha_3}{3 + \alpha_3},
  \qquad
  \eta_k := \min\!\left\{\eta_{\mathrm{c}},\; \eta_{\mathrm{l}},\; \frac{1}{2}\right\} \in \bigl(0, \tfrac{1}{2}\bigr].
\end{equation}
Given an integer $B \ge 3$ and a modulus $M = \prod_{j=1}^{3k} p_j$ together with its factorization into $3k$ distinct primes $p_j \in [B, 2B]$, set $\cR := \Z / M\Z$. All elements, positions, and coefficients are represented by their standard representatives in $\{0,\ldots,M-1\}$, and input subsets are given as duplicate-free lists or indicator tables (distinct subsets may overlap).
Then on an $O_k(\log M)$-bit word RAM, there exist deterministic algorithms (supporting instance-dependent positions and coefficients) for both of the following tasks, where $\Ot_k$ suppresses polylogarithmic factors in $M$ and hidden constants, polylogarithmic exponents, and word-length constants may also depend on the fixed rationals $\alpha_3, \alpha_{k-1}$ and the assumed $r$-wise product algorithms:
\begin{enumerate}[label=(\arabic*)]
  \item \textbf{Exact modular pattern counting:} Given $S_0,\ldots,S_{k-1} \subseteq \cR$ and $t_0,\ldots,t_{k-1} \in \cR$ such that every pairwise difference $t_i - t_j$ ($i \neq j$) is a unit in $\cR$, compute in time $\Ot_k(M^{2 - \eta_k})$ the exact integer count of ordered tuples $(x_0,\ldots,x_{k-1}) \in \prod_{i=0}^{k-1} S_i$ admitting $a, d \in \cR$ with $x_i = a + t_i d$ for all $0 \le i < k$ (including $d = 0$).
  \item \textbf{Three-color linear congruence listing:} Given $U, V, W \subseteq \cR$ and three units $a_0, a_1, a_2 \in \cR^\times$, list without repetition every triple $(u, v, w) \in U \times V \times W$ satisfying $a_0 u + a_1 v + a_2 w = 0$ in $\cR$, in time $\Ot_k(M^{2 - \eta_k} + z)$, where $z$ is the number of output triples (not known in advance).
\end{enumerate}
\end{theorem}

\begin{lemma}[Cyclic Balanced CRT Bijection]\label{lem:crt}
Fix integers $\ell \ge 3$ and $h \ge 1$ with $\ell \mid h$.
Suppose we are given $B \ge 3$, a modulus $M = \prod_{j=1}^h p_j$ together with its factorization into $h$ distinct primes $p_j \in [B, 2B]$, elements $s_0,\ldots,s_{\ell-1} \in \cR := \Z / M\Z$ whose pairwise differences $s_i - s_j$ ($i \neq j$) are units in $\cR$, and subsets $S_0,\ldots,S_{\ell-1} \subseteq \cR$ (given as duplicate-free lists or indicator tables; positions and subsets may vary with the instance).
Then there is a power of two $N = \Theta_h(M^{2/\ell})$ with $N \ge 16$ and $\ell$ indicator tables $Y_i : \{0,\ldots,N-1\}^{\ell-1} \to \{0,1\}$ ($0 \le i < \ell$) such that there is an explicit bijection between
\[
  \Bigl\{y \in \{0,\ldots,N-1\}^\ell : \prod_{i=0}^{\ell-1} Y_i(y_{-i}) = 1\Bigr\}
  \qquad\text{and}\qquad
  \Bigl\{z \in \prod_{i=0}^{\ell-1} S_i : \exists\, (a, d) \in \cR^2,\; \forall i,\; z_i = a + s_i d\Bigr\},
\]
including $d = 0$.
On an $O_h(\log M)$-bit word RAM, the tables $Y_0,\ldots,Y_{\ell-1}$ can be constructed deterministically in time $\Ot_h(N^{\ell-1})$, and both directions of the bijection can be evaluated in $\poly_h(\log M)$ time per tuple.
In particular, when $\ell = 3$, the tables define a simple $3$-partite graph with $N$ vertices per part whose triangles stand in bijection with the modular affine triples.
\end{lemma}

\begin{lemma}[Short-Inner-Dimension Boolean Product to Additive Listing]\label{lem:box-listing}
Fix an integer $r \ge 3$ and a rational constant $\alpha \in (0, 1]$.
Suppose that for every power of two $b \ge 2$ and every integer $1 \le m \le b^\alpha$, given $r$ tables $X_1,\ldots,X_r : \{0,\ldots,b-1\}^{r-1} \times \{0,\ldots,m-1\} \to \{0,1\}$, the Boolean $r$-wise product~\eqref{eq:rwise-bool} can be computed deterministically in time $\Ot(b^r)$ on an $O(\log b)$-bit word RAM.
Then, given any power of two $N \ge 2$ and $r$ tables $Y_1,\ldots,Y_r : \{0,\ldots,N-1\}^{r-1} \to \{0,1\}$, one can deterministically list every tuple $x \in \{0,\ldots,N-1\}^r$ satisfying $\prod_{i=1}^r Y_i(x_{-i}) = 1$, each exactly once, on an $O(\log N)$-bit word RAM in time
\[
  \Ot\!\left(N^{r^2/(r+\alpha)} + z\right),
\]
where $z$ is the number of listed tuples (not known in advance), and the hidden constant and polylogarithmic degree may depend on $r$, $\alpha$, and the assumed Boolean product algorithm.
\end{lemma}

\begin{proof}[Proof of \Cref{thm:dense-interface} assuming \Cref{lem:crt,lem:box-listing}]
Throughout, we fix the coordinate order of all tables so that deleting one coordinate preserves the order of the remaining coordinates.

\paragraph{Part (1): Exact modular pattern counting.}
Invoke \Cref{lem:crt} with $h = 3k$, $\ell = k$, and $s_i = t_i$ ($0 \le i < k$) to construct in time $\Ot_k(N^{k-1})$ a power of two $N = \Theta_k(M^{2/k})$ (with $N \ge 16$) and $k$ tables $Y_0,\ldots,Y_{k-1} : \{0,\ldots,N-1\}^{k-1} \to \{0,1\}$.
Writing $x = (y_0,\ldots,y_{k-2}) \in \{0,\ldots,N-1\}^{k-1}$ and $\lambda = y_{k-1} \in \{0,\ldots,N-1\}$, the bijection of \Cref{lem:crt} shows that the desired count equals
\[
  \sum_{x \in \{0,\ldots,N-1\}^{k-1}} Y_{k-1}(x) \sum_{\lambda=0}^{N-1} \prod_{i=0}^{k-2} Y_i(x_{-i}, \lambda).
\]
Compute $m := \lfloor N^{\alpha_{k-1}} \rfloor \ge 1$ deterministically via binary search with integer powering (as $\alpha_{k-1} \in (0, 1]$ is a fixed rational and $N \ge 16$).
Partition $\{0,\ldots,N-1\}$ into $\lceil N/m \rceil = O(N^{1-\alpha_{k-1}})$ contiguous blocks of length at most $m$ (note that $m \ge N^{\alpha_{k-1}}/2$ even if $m = 1$, since $m \le N^{\alpha_{k-1}} < m + 1 \le 2m$).
For each block of length $m' \in \{1,\ldots,m\}$, copy the corresponding slice of each table $Y_0,\ldots,Y_{k-2}$ in time $O_k(m' N^{k-2}) \subseteq O_k(N^{k-1})$ and invoke the exact integer $(k-1)$-wise $0$-$1$ product primitive on shape $(N,\ldots,N,m')$ to obtain, in time $\Ot_k(N^{k-1})$, the exact nonnegative integer block sum for every $x \in \{0,\ldots,N-1\}^{k-1}$.

Accumulate these block sums over the integers (rather than modulo $M$, which could wrap around): each block sum lies in $\{0,\ldots,m'\}$, the merged sum at each $x$ lies in $\{0,\ldots,N\}$, and the final inner product with $Y_{k-1}(x)$ over all $x$ lies in $\{0,\ldots,N^k\}$.
Since $N^k = \Theta_k(M^2)$, every accumulator fits comfortably in $O_k(\log M)$ bits.
Including the $\Ot_k(N^{k-1})$ table construction of \Cref{lem:crt}, the total running time is
\[
  \Ot_k\!\bigl(N^{k-1} + N^{1-\alpha_{k-1}} \cdot N^{k-1}\bigr)
  \;=\; \Ot_k\!\bigl(N^{k - \alpha_{k-1}}\bigr)
  \;=\; \Ot_k\!\bigl(M^{2 - 2\alpha_{k-1}/k}\bigr)
  \;=\; \Ot_k\!\bigl(M^{2 - \eta_{\mathrm{c}}}\bigr)
  \;\subseteq\; \Ot_k\!\bigl(M^{2 - \eta_k}\bigr).
\]

\paragraph{Part (2): Three-color linear congruence listing.}
Because $B \ge 3$, every prime factor $p_j \in [B, 2B]$ of $M$ is odd, so $2$ is a unit in $\cR = \Z / M\Z$.
Compute $2^{-1} \bmod M$ (and the inverses of $a_0, a_1, a_2$) via the extended Euclidean algorithm in $\poly(\log M)$ time.
Apply the color-wise linear bijection
\[
  (u, v, w) \;\longmapsto\; (x_0, x_1, x_2) \;:=\; \bigl(a_0 u,\; -2^{-1} a_1 v,\; a_2 w\bigr) \in \cR^3.
\]
Because $a_0$, $-2^{-1} a_1$, and $a_2$ are units in $\cR$, each coordinate map is bijective.
In $\Ot(M)$ time, form the three transformed sets $S_0 := a_0 U$, $S_1 := -2^{-1} a_1 V$, $S_2 := a_2 W \subseteq \cR$ together with three color-indexed inverse lookup tables mapping $x_0 \mapsto u$, $x_1 \mapsto v$, and $x_2 \mapsto w$.
Observe that
\[
  a_0 u + a_1 v + a_2 w = 0
  \;\Longleftrightarrow\;
  x_0 - 2 x_1 + x_2 = 0
  \;\Longleftrightarrow\;
  \exists\, a, d \in \cR,\; x_j = a + j d \;\; (j \in \{0, 1, 2\}),
\]
taking $a = x_0$ and $d = x_1 - x_0$.
For positions $(s_0, s_1, s_2) = (0, 1, 2)$, all pairwise differences lie in $\{\pm 1, \pm 2\} \subseteq \cR^\times$.
Since $3 \mid 3k$, invoke \Cref{lem:crt} with $h = 3k$, $\ell = 3$, and $S_0, S_1, S_2$ to obtain in time $\Ot_k(P^2)$ a power of two $P = \Theta_k(M^{2/3})$ ($P \ge 16$) and three tables $Y_0, Y_1, Y_2 : \{0,\ldots,P-1\}^2 \to \{0,1\}$.

Testing positivity of each output entry of our exact integer $3$-wise product primitive satisfies the hypothesis of \Cref{lem:box-listing} with $r = 3$ and $\alpha = \alpha_3$.
Applying \Cref{lem:box-listing} lists all $z$ tuples $y \in \{0,\ldots,P-1\}^3$ with $Y_0(y_1, y_2) Y_1(y_0, y_2) Y_2(y_0, y_1) = 1$, each exactly once, in time $\Ot_k(P^{9/(3+\alpha_3)} + z)$.
For each listed tuple $y$, invert the bijection of \Cref{lem:crt} to obtain $(x_0, x_1, x_2)$ and look up $(u, v, w)$ in the three per-color inverse tables in $\poly_k(\log M)$ time.
Even if $U, V, W$ overlap or if $x_0 = x_1 = x_2$, both bijections preserve color distinctions and produce each valid $(u, v, w)$ exactly once.
Since $\alpha_3 \le 1$ gives $9/(3+\alpha_3) > 2$ (absorbing both $\Ot(M)$ and the $\Ot_k(P^2)$ table construction), the total running time is
\begin{align*}
  \Ot_k\!\bigl(P^{9/(3+\alpha_3)} + z\bigr)
  &\;=\; \Ot_k\!\bigl(M^{6/(3+\alpha_3)} + z\bigr) \\
  &\;=\; \Ot_k\!\bigl(M^{2 - 2\alpha_3/(3+\alpha_3)} + z\bigr)
  \;=\; \Ot_k\!\bigl(M^{2 - \eta_{\mathrm{l}}} + z\bigr)
  \;\subseteq\; \Ot_k\!\bigl(M^{2 - \eta_k} + z\bigr).
\end{align*}
Every table size and word address is polynomial in $M$ (with degree depending only on $k$), so $O_k(\log M)$-bit words suffice throughout.
\end{proof}

\begin{remark}[Concrete dense exponents under our two engines]\label{rem:dense-constants}
\mbox{}
\begin{enumerate}[label=(\roman*)]
  \item Instantiating \Cref{thm:dense-interface} with \Cref{thm:bg-rwise} ($\alpha_2^{\mathrm{BG}} = 1/6$, $\alpha_3^{\mathrm{BG}} = 1/1536$): for $k = 4$, $\eta_{\mathrm{c}} = 2(1/1536)/4 = 1/3072$ and $\eta_{\mathrm{l}} = 2(1/1536)/(3 + 1/1536) = 2/4609 > 1/3072$, so $\eta_4 = 1/3072$; for $k = 3$, $\eta_{\mathrm{c}} = 1/9$ and $\eta_{\mathrm{l}} = 2/4609$, so $\eta_3 = 2/4609$.
  \item Instantiating \Cref{thm:dense-interface} with our self-contained engine \Cref{thm:self-contained-rwise} ($\gamma_r = (4 \cdot 264^{\lceil \log_2 r \rceil})^{-1}$): for $k = 4$, $\gamma_3 = 1/278{,}784$, giving $\eta_{\mathrm{c}}^{\mathrm{sc}} = 1/557{,}568 < 2/836{,}353 = \eta_{\mathrm{l}}^{\mathrm{sc}}$ and $\eta_4^{\mathrm{sc}} = 1/557{,}568$; for $k = 5$, $\gamma_4 = 1/278{,}784$, giving $\eta_5^{\mathrm{sc}} = 2\gamma_4/5 = 1/696{,}960$; and for every $k \ge 4$, $\gamma_{k-1} \le \gamma_3$ and $k \ge 4 > 3 + \gamma_3$ imply $\eta_k^{\mathrm{sc}} = 2\gamma_{k-1}/k = \Omega(k^{-1 - \log_2 264})$.
\end{enumerate}
\end{remark}

\subsection{Proof of \texorpdfstring{\Cref{lem:crt}}{Lemma 5.2}: Cyclic Balanced CRT Bijection}\label{subsec:crt-proof}

\begin{proof}[Proof of \Cref{lem:crt}]
Arrange the $\ell$ positions $0, 1, \ldots, \ell - 1$ cyclically (reading position indices modulo $\ell$).
Since $\ell \mid h$, partition the $h$ distinct prime factors $\{p_1,\ldots,p_h\}$ arbitrarily into $\ell$ disjoint blocks $P_{j, j+1}$ ($0 \le j < \ell$), each containing $h/\ell \ge 1$ primes and associated with the directed cycle edge $(j, j+1)$.
Because $\ell \ge 3$, every edge $(j, j+1)$ connects two distinct positions, and the two edges $(i-1, i)$ and $(i, i+1)$ incident to any position $i$ are distinct, so $P_{i-1, i} \cap P_{i, i+1} = \varnothing$.

For each edge $(j, j+1)$ and each prime $p \in P_{j, j+1}$, assign one residue coordinate $u_p \in \F_p = \{0,\ldots,p-1\}$ to position $j$ and one residue coordinate $v_p \in \F_p$ to position $j+1$.
Thus position $i$ holds the $2h/\ell$ coordinates
\[
  (v_p)_{p \in P_{i-1, i}} \quad\text{and}\quad (u_p)_{p \in P_{i, i+1}},
\]
which we encode in a fixed order by mixed-radix encoding into an integer $y_i \in \{0, \ldots, D_i - 1\}$, where
\[
  D_i \;:=\; \prod_{p \in P_{i-1, i} \cup P_{i, i+1}} p.
\]
Since every prime lies in $[B, 2B]$ and $B^h \le M \le (2B)^h$, we have
\[
  B^{2h/\ell} \;\le\; D_i \;\le\; (2B)^{2h/\ell},
  \qquad
  \prod_{i=0}^{\ell-1} D_i \;=\; M^2,
\]
and therefore $2^{-2h/\ell} M^{2/\ell} \le D_i \le 2^{2h/\ell} M^{2/\ell}$.
Let $N$ be the smallest power of two satisfying $N \ge \max_{0 \le i < \ell} D_i$.
Then $N = \Theta_h(M^{2/\ell})$, and since $B \ge 3$ and $2h/\ell \ge 2$, we have $D_i \ge 3^2 = 9$ and hence $N \ge 16$.
Call a label $y_i \in \{0,\ldots,N-1\}$ \emph{valid} if $y_i < D_i$, and call a tuple $y = (y_0,\ldots,y_{\ell-1}) \in \{0,\ldots,N-1\}^\ell$ \emph{fully valid} if every $y_i$ is valid.

\paragraph{Explicit bijection on fully valid tuples.}
Given a fully valid tuple $y$, decode every label $y_i$ to recover $(u_p, v_p) \in \F_p^2$ for every edge $(j, j+1)$ and every $p \in P_{j, j+1}$ (each coordinate $u_p, v_p$ appears in exactly one label $y_i$).
For each $p \in P_{j, j+1}$, define $(a_p, d_p) \in \F_p^2$ by
\begin{equation}\label{eq:crt-ad}
  a_p \;\equiv\; -s_j u_p - s_{j+1} v_p \pmod p,
  \qquad
  d_p \;\equiv\; u_p + v_p \pmod p.
\end{equation}
Because $s_{j+1} - s_j$ is a unit in $\cR = \Z / M\Z$, it is invertible in $\F_p$; indeed, the $2 \times 2$ linear system~\eqref{eq:crt-ad} has determinant $s_{j+1} - s_j \in \F_p^\times$ and explicit inverse
\begin{equation}\label{eq:crt-uv-inv}
  u_p \;\equiv\; (a_p + s_{j+1} d_p)(s_{j+1} - s_j)^{-1} \pmod p,
  \qquad
  v_p \;\equiv\; -(a_p + s_j d_p)(s_{j+1} - s_j)^{-1} \pmod p.
\end{equation}
Precompute the CRT idempotents $e_p := (M/p) \cdot \bigl((M/p)^{-1} \bmod p\bigr) \in \cR$ for each $p \in \{p_1,\ldots,p_h\}$, so that $e_p \equiv 1 \pmod p$ and $e_p \equiv 0 \pmod{p'}$ for all $p' \neq p$.
Then
\[
  a \;:=\; \sum_{p \mid M} a_p e_p \in \cR,
  \qquad
  d \;:=\; \sum_{p \mid M} d_p e_p \in \cR
\]
uniquely recombine the local pairs $(a_p, d_p)$ into $(a, d) \in \cR^2$ by the Chinese Remainder Theorem.
Conversely, given $(a, d) \in \cR^2$, reducing modulo each $p \mid M$, applying~\eqref{eq:crt-uv-inv}, and mixed-radix encoding at each position $i$ recovers the unique fully valid tuple $y$.
Furthermore, the map $(a, d) \mapsto (z_0,\ldots,z_{\ell-1})$ defined by $z_i := a + s_i d \in \cR$ is injective because $s_1 - s_0 \in \cR^\times$ determines $d = (z_1 - z_0)(s_1 - s_0)^{-1}$ and $a = z_0 - s_0 d$ uniquely.
Hence fully valid tuples $y$ stand in explicit bijection with all modular affine tuples $(z_0,\ldots,z_{\ell-1}) \in \cR^\ell$ of the form $z_i = a + s_i d$ (including $d = 0$).

\paragraph{Coordinate-omitting tables.}
Fix a position $i \in \{0,\ldots,\ell-1\}$.
For any edge $(j, j+1)$ and any prime $p \in P_{j, j+1}$, substituting~\eqref{eq:crt-ad} into $z_i = a + s_i d$ yields
\begin{equation}\label{eq:crt-zi}
  z_i \;\equiv\; a_p + s_i d_p \;\equiv\; (s_i - s_j) u_p + (s_i - s_{j+1}) v_p \pmod p.
\end{equation}
Examine which coordinates are needed to evaluate~\eqref{eq:crt-zi}:
\begin{itemize}
  \item If $i = j$, then $s_i - s_j = 0$, so $u_p$ (held by position $i$) drops out and $z_i \equiv (s_i - s_{j+1}) v_p \pmod p$ uses only $v_p$, held by $j + 1 = i + 1 \neq i$.
  \item If $i = j + 1$, then $s_i - s_{j+1} = 0$, so $v_p$ (held by position $i$) drops out and $z_i \equiv (s_i - s_j) u_p \pmod p$ uses only $u_p$, held by $j = i - 1 \neq i$.
  \item If $i \notin \{j, j+1\}$, then both $u_p$ (held by $j$) and $v_p$ (held by $j+1$) are contained in $y_{-i}$.
\end{itemize}
Therefore, whenever all $\ell - 1$ labels in $y_{-i}$ are valid,~\eqref{eq:crt-zi} and CRT recombination $z_i = \sum_{p \mid M} (z_i \bmod p) e_p \in \cR$ determine $z_i$ purely as a function of $y_{-i}$, without reading $y_i$.

Define $Y_i(y_{-i})$ for $y_{-i} \in \{0,\ldots,N-1\}^{\ell-1}$ as follows: if any coordinate $y_j$ ($j \neq i$) satisfies $y_j \ge D_j$, set $Y_i(y_{-i}) := 0$; otherwise compute $z_i = z_i(y_{-i}) \in \cR$ via~\eqref{eq:crt-zi} and set $Y_i(y_{-i}) := \ind{z_i \in S_i}$.
If a full tuple $y \in \{0,\ldots,N-1\}^\ell$ contains any invalid label $y_j \ge D_j$, choose any $i \neq j$; then $y_j$ is visible in $y_{-i}$, forcing $Y_i(y_{-i}) = 0$ and thus $\prod_{r=0}^{\ell-1} Y_r(y_{-r}) = 0$.
If $y$ is fully valid, then $\prod_{i=0}^{\ell-1} Y_i(y_{-i}) = 1$ if and only if $z_i \in S_i$ for every $0 \le i < \ell$.
This establishes the desired bijection.

\paragraph{Complexity.}
Building membership indicator arrays for $S_0,\ldots,S_{\ell-1}$ over $\{0,\ldots,M-1\}$ takes $O_h(M)$ time; since $\ell \ge 3$ implies $N^{\ell-1} = \Theta_h(M^{2(\ell-1)/\ell})$ with $2(\ell-1)/\ell \ge 4/3 > 1$, this $O_h(M)$ cost is absorbed by $O_h(N^{\ell-1})$.
Precomputing modular inverses and CRT idempotents takes $\poly_h(\log M)$ time via the extended Euclidean algorithm.
Evaluating each of the $\ell N^{\ell-1}$ table entries (as well as evaluating either direction of the bijection on a single tuple) performs $O_h(1)$ mixed-radix, modular arithmetic, and array-lookup operations on $O_h(\log M)$-bit integers, taking $\poly_h(\log M)$ time per entry and $\Ot_h(N^{\ell-1})$ time in total.
When $\ell = 3$, viewing the three copies of $\{0,\ldots,N-1\}$ as disjoint vertex parts with adjacency matrices $Y_0, Y_1, Y_2$ gives a simple $3$-partite graph whose triangles correspond bijectively to the modular affine triples, with no conflation even when elements coincide across parts.
\end{proof}

\subsection{Proof of \texorpdfstring{\Cref{lem:box-listing}}{Lemma 5.3}: Deterministic XOR-Shift Box Listing}\label{subsec:box-listing-proof}

Our proof of \Cref{lem:box-listing} adapts the hierarchical box-refinement and deterministic XOR-shift isolation framework of Bringmann and Gorbachev~\cite[Section~5 and Appendix~B]{BG26} to an arbitrary order $r \ge 3$ and any rational exponent $\alpha \in (0, 1]$ as a black-box reduction from any deterministic Boolean $r$-wise product oracle.

\begin{proof}[Proof of \Cref{lem:box-listing}]
Write $[a]_0 := \{0,\ldots,a-1\}$ throughout this proof.
Let $s$ be the smallest power of two satisfying $s \ge N^{r/(r+\alpha)}$ (computed deterministically by binary search with integer powering).
Since $N \ge 2$ is a power of two and $0 < r/(r+\alpha) < 1$, we have $2 \le s \le N$ and
\begin{equation}\label{eq:box-s-bound}
  \left(\frac{N}{s}\right)^r \;=\; \frac{N^r}{s^r} \;\le\; \frac{s^{r+\alpha}}{s^r} \;=\; s^\alpha.
\end{equation}

\paragraph{Hierarchical box refinement.}
We iterate over power-of-two levels $L = s, 2s, 4s, \ldots, N$ (at most $\log_2 N + 1$ levels).
At level $L$, partition $[N]_0^r$ into $L^r$ disjoint axis-aligned boxes indexed by $c \in [L]_0^r$, where box $c$ consists of all tuples $(N/L) c + \rho$ with $\rho \in [N/L]_0^r$ (operations coordinatewise).
Call a box $c$ \emph{occupied} if it contains at least one solution $x \in [N]_0^r$ with $\prod_{i=1}^r Y_i(x_{-i}) = 1$.
At level $L = s$, let the candidate set $C$ consist of all $s^r$ boxes.
At every subsequent level $L > s$, let $C$ consist of the $2^r$ children of every occupied box found at level $L/2$; because occupied boxes are pairwise disjoint, there are at most $z$ occupied boxes at every level and hence $|C| \le 2^r z$ for every $L > s$.
If $C = \varnothing$, terminate immediately.
By induction on $L$, if we accurately determine which boxes in $C$ are occupied at each level, then no box outside $C$ is ever occupied, and at level $L = N$ the occupied boxes are precisely the $z$ solutions, each listed once.

\paragraph{Batch occupancy queries via XOR shifts.}
Fix a level $L \in \{s, 2s, \ldots, N\}$ and a power of two $b$ with $s \le b \le L$.
Write each box index $c \in [L]_0^r$ uniquely as $c = b q + v$ with block index $q \in [L/b]_0^r$ and intra-block offset $v \in [b]_0^r$.
Given a shift vector $e(q) \in [b]_0^r$ for every block $q \in [L/b]_0^r$, define the hash map $h : [L]_0^r \to [b]_0^r$ by coordinatewise bitwise XOR:
\[
  h(b q + v) \;:=\; v \oplus e(q) \in [b]_0^r.
\]
Within any fixed block $q$, the map $v \mapsto v \oplus e(q)$ is a bijection on $[b]_0^r$; hence distinct boxes in the same block never collide under $h$, and every image $y \in [b]_0^r$ has a unique preimage box in each block $q$.

We claim that given the shifts $(e(q))$, one Boolean $r$-wise product query decides for every $y \in [b]_0^r$ whether at least one occupied box has image $y$, in time $\Ot(b^r)$.
Indeed, let the inner index set be $W := [L/b]_0^r \times [N/L]_0^r$, of size
\[
  m \;:=\; |W| \;=\; \left(\frac{L}{b}\right)^r \left(\frac{N}{L}\right)^r \;=\; \left(\frac{N}{b}\right)^r \;\le\; \left(\frac{N}{s}\right)^r \;\le\; s^\alpha \;\le\; b^\alpha,
\]
using~\eqref{eq:box-s-bound} and $s \le b \le N$ (so $1 \le m \le b^\alpha$).
For each coordinate $j \in \{1,\ldots,r\}$, each $y_j \in [b]_0$, and each inner index $w = (q, \rho) \in W$, define
\[
  g_j(y_j, w) \;:=\; \bigl(q_j b + (y_j \oplus e_j(q))\bigr) \cdot \frac{N}{L} + \rho_j \;\in\; [N]_0.
\]
Crucially, $g_j(y_j, w)$ depends only on $y_j$ and $w$ (not on $y_i$ for $i \neq j$, since the block $q$ and hence $e(q)$ are stored in the shared inner index $w$).
Thus we can populate $r$ tables $X_1,\ldots,X_r : [b]_0^{r-1} \times W \to \{0,1\}$ by setting
\[
  X_i(y_{-i}, w) \;:=\; Y_i\bigl((g_j(y_j, w))_{j \neq i}\bigr).
\]
For a fixed $y \in [b]_0^r$ and $w = (q, \rho) \in W$, the tuple $x = (g_1(y_1, w),\ldots,g_r(y_r, w))$ is the point $(N/L) c + \rho$ in the unique box $c$ of block $q$ with $h(c) = y$, and conversely every point $x$ in every box with $h(c) = y$ arises from a unique $w = (q, \rho) \in W$.
Hence $\bigvee_{w \in W} \bigwedge_{i=1}^r X_i(y_{-i}, w) = 1$ if and only if some occupied box has image $y$.
Filling all $r$ tables touches $r b^{r-1} m \le r b^{r - 1 + \alpha} \le r b^r$ entries, and invoking the assumed Boolean $r$-wise product oracle takes $\Ot(b^r)$ time on $O(\log b)$-bit words.

\paragraph{Choosing $b$ and deterministic shift isolation.}
At the first level $L = s$, set $b = L = s$ with the zero shift $e(0) = 0$; one batch query decides all $s^r$ boxes in $\Ot(s^r)$ time.
At any later level $L > s$ with candidate set $C \neq \varnothing$, let $b_0$ be the smallest power of two satisfying both $b_0 \ge s$ and $b_0^r \ge 2|C|$, and set $b := \min\{b_0, L\}$.
Then $s \le b \le L$ is a power of two and $b^r \le b_0^r < 2^r \max\{s^r, 2|C|\} = O_r(s^r + z)$.
If $b = L$, there is a single block $q = 0$, and one batch query with the zero shift decides every box in $C$.

Suppose now that $b < L$, so $b = b_0$ and hence $b^r \ge 2|C|$.
Initialize the set of undecided candidates $U := C$.
Call a box $c \in U$ \emph{isolated} under shifts $(e(q))$ if no other box $c' \in C \setminus \{c\}$ satisfies $h(c') = h(c)$.
For every isolated box $c \in U$, all other boxes mapping to $h(c)$ lie outside $C$ and are therefore empty; hence the batch query at $y = h(c)$ returns the exact occupancy of $c$.
In each round while $U \neq \varnothing$, we deterministically compute shifts $(e(q))$ isolating at least $|U|/2$ boxes of $U$ from $C$, execute one batch query, scan $C$ to count image multiplicities in $O(b^r + |C|) = O(b^r)$ time, record the answers for all isolated boxes in $U$, and delete them from $U$ (while keeping all boxes in $C$ so previously decided boxes never mask remaining ones).
At most $\lfloor \log_2 |C| \rfloor + 1 = O_r(\log N)$ rounds empty $U$.

It remains to compute shifts $(e(q))$ isolating at least $|U|/2$ boxes of $U$ from $C$ deterministically in time $\Ot(b^r)$.
Concatenate the $r$ coordinates of each image $h(c) \in [b]_0^r$ and shift $e(q) \in [b]_0^r$ into bitstrings of length $\ell_b := r \log_2 b$.
For each block $q \in [L/b]_0^r$, let $C_q := \{c \in C : c = b q + v \text{ for some } v \in [b]_0^r\}$ and $U_q := U \cap C_q$ denote the subsets of $C$ and $U$ lying in block $q$.
For every block $q$ with $C_q = \varnothing$, set $e(q) := 0$.
Order the nonempty blocks $q$ (those with $C_q \neq \varnothing$) in a fixed sequence $q^{(1)}, \ldots, q^{(M_b)}$ (note $M_b \le |C|$ and also $(L/b)^r \le (N/b)^r \le b^\alpha \le b^r$).
Call an ordered pair $(c, c') \in U \times C$ of boxes in \emph{distinct} blocks \emph{alive after $\pi$ bits} if the $\pi$-bit prefixes of $h(c)$ and $h(c')$ agree.
Initially ($\pi = 0$), at most $|U||C|$ ordered pairs are alive.

For $\pi = 1, 2, \ldots, \ell_b$, we decide the $\pi$-th shift bit $e_\pi(q^{(t)}) \in \{0, 1\}$ sequentially for $t = 1, \ldots, M_b$:
\begin{itemize}
  \item Maintain two zero-initialized frequency arrays $\mathrm{cnt}_U, \mathrm{cnt}_C$ indexed by $\{0,1\}^\pi$, recording the number of boxes of $U$ and of $C$ in already processed blocks $q^{(1)}, \ldots, q^{(t-1)}$ whose $\pi$-bit image prefix equals each $P \in \{0,1\}^\pi$.
  \item When processing block $q = q^{(t)}$, for each trial bit $\beta \in \{0, 1\}$, compute the number of alive pairs crossing between block $q$ and the already processed blocks that remain alive if $e_\pi(q) = \beta$:
  \[
    \mathrm{surv}(\beta) \;:=\; \sum_{c \in U_q} \mathrm{cnt}_C\bigl(\mathrm{pref}_\pi(c, \beta)\bigr)
    \;+\; \sum_{c' \in C_q} \mathrm{cnt}_U\bigl(\mathrm{pref}_\pi(c', \beta)\bigr),
  \]
  where $\mathrm{pref}_\pi(c, \beta)$ is the $\pi$-bit image prefix of $c$ under the already fixed first $\pi - 1$ shift bits of $q$ and trial $\pi$-th bit $\beta$.
  Notice that if both $c, c'$ belong to $U$ (one in $q$, one in an earlier block), then $(c, c')$ is counted in the first sum and $(c', c)$ in the second, matching ordered pairs in $U \times C$ exactly.
  \item Choose $e_\pi(q) \in \{0, 1\}$ minimizing $\mathrm{surv}(\beta)$ (ties broken to $0$), and then add the $\pi$-bit prefixes of all boxes in $U_q$ and $C_q$ to $\mathrm{cnt}_U$ and $\mathrm{cnt}_C$.
\end{itemize}
Every ordered pair $(c, c') \in U \times C$ in distinct blocks that is alive after $\pi - 1$ bits is tested exactly once during pass $\pi$ (at the later of its two blocks).
Since the earlier block's $\pi$-th bit is already fixed, $\beta = 0$ and $\beta = 1$ flip the $\pi$-th image bit of the box in block $q$, so exactly one choice of $\beta$ keeps the pair alive.
Choosing the smaller of $\mathrm{surv}(0)$ and $\mathrm{surv}(1)$ therefore ensures that the number of alive pairs at least halves at every bit $\pi$.
After all $\ell_b = r \log_2 b$ bits, the number of alive ordered pairs $(c, c') \in U \times C$ in distinct blocks is at most
\[
  \frac{|U||C|}{2^{\ell_b}} \;=\; \frac{|U||C|}{b^r} \;\le\; \frac{|U|}{2}.
\]
Because boxes in the same block never share an image, every non-isolated box $c \in U$ participates as the first coordinate of at least one alive pair $(c, c')$; hence at most $|U|/2$ boxes in $U$ are non-isolated, so at least $|U|/2$ boxes of $U$ are isolated.
Clearing $\mathrm{cnt}_U, \mathrm{cnt}_C$ of size $2^\pi \le b^r$ and scanning all boxes of $C$ takes $O(b^r + |C|) = O(b^r)$ time per bit $\pi$, hence $O(b^r \log b + (L/b)^r) = \Ot(b^r)$ time per round.

\paragraph{Total complexity.}
Across all $O(\log N)$ levels and $O_r(\log N)$ rounds per level, we have $b^r = O_r(s^r + z)$ and $s^r = O_r(N^{r^2/(r+\alpha)})$.
The input table size $r N^{r-1}$ is absorbed because $\alpha \le 1$ gives $r^2/(r+\alpha) \ge r^2/(r+1) > r - 1$.
Since $2 \le b \le N$ and pair counts are bounded by $N^{2r}$, all counters, prefixes, and addresses fit in $O_r(\log N)$ bits (hence $O(\log N)$ bits for fixed $r$).
Summing over all levels yields total deterministic time $\Ot(N^{r^2/(r+\alpha)} + z)$.
\end{proof}

\section{Sparse-to-Dense Reduction: Exact Counting, Vectors, and Calibration}\label{sec:sparse}

We now assemble the modulus selection of \Cref{sec:modulus} and the dense modular interface of \Cref{sec:dense} to prove our main sparse exact-counting theorems (\Cref{thm:sparse-count,thm:sparse-kap,thm:vector}), and conclude the section by proving our joint counterexample (\Cref{prop:counterexample}) showing why each accounting safeguard in the reduction is indispensable.

\subsection{Proof of \texorpdfstring{\Cref{thm:sparse-count}}{Theorem 1.2}: Sparse Multichromatic Exact Counting}\label{subsec:sparse-count}

\thmsparsecount*

\begin{proof}[Proof of \Cref{thm:sparse-count}]
Write $\eta := \eta_k \in (0, 1/2]$ and $\delta := \delta_k = \eta / (3 - \eta)$.
Since $\eta \le 1/2$, we have $\delta \in (0, 1/5]$ and the balancing identity
\begin{equation}\label{eq:sparse-balance}
  (1 + \delta)(2 - \eta) \;=\; \frac{3}{3 - \eta} (2 - \eta) \;=\; 2 - \frac{\eta}{3 - \eta} \;=\; 2 - \delta.
\end{equation}
If any input set $A_i$ is empty, immediately return $0$.
Otherwise, sort each set $A_0, \ldots, A_{k-1}$ in $O_k(n \log n)$ time so that membership queries run in $O(\log n)$ time by binary search.

\paragraph{Step 1: Two-point determination and residual characterization.}
Fix any two distinct positions $i \neq j$ and candidate elements $u \in A_i$, $v \in A_j$.
Because $t_j - t_i \neq 0$, there is a unique pair $(a, d) \in \Q^2$ with $a + t_i d = u$ and $a + t_j d = v$, namely $d = (v - u)/(t_j - t_i)$ and $a = u - t_i d$.
For every position $\ell \in \{0,\ldots,k-1\}$, the unique candidate value at position $\ell$ is
\begin{equation}\label{eq:two-point-formula}
  x_\ell(i, j; u, v) \;:=\; \frac{(t_j - t_\ell) u + (t_\ell - t_i) v}{t_j - t_i}.
\end{equation}
Testing whether $(t_j - t_i)$ divides the numerator and whether the quotient belongs to $A_\ell$ for every $\ell \in \{0,\ldots,k-1\}$ decides in $O_k(\log n)$ time whether $(u, v)$ extends to a valid affine tuple in $\prod_\ell A_\ell$ (note that this covers $d = 0$ identically).
In particular, setting $b := t_1 - t_0 \neq 0$ and
\[
  R_i(x, y, z) \;:=\; b z - (t_1 - t_i) x - (t_i - t_0) y \qquad (2 \le i < k),
\]
a tuple $(x_0, \ldots, x_{k-1}) \in \prod_{\ell=0}^{k-1} A_\ell$ admits $a, d \in \Q$ with $x_\ell = a + t_\ell d$ if and only if $R_i(x_0, x_1, x_i) = 0$ over $\Z$ for every $i \in \{2,\ldots,k-1\}$.
This also implies $N \le |A_0||A_1| \le n^2$.

\paragraph{Step 2: Modulus selection and small-$n$ fallback.}
Invoke \Cref{thm:modulus} with parameters $k, C, \delta$ (which satisfies $\delta \in (0, 1/5]$) in time $\Ot_{k,C}(n^{26/15})$.
If \Cref{thm:modulus} reports the exceptional branch ($B < 3$ or fewer than $h = 3k$ eligible primes in $[B, 2B]$), simply enumerate all pairs $(x_0, x_1) \in A_0 \times A_1$ and test extension via~\eqref{eq:two-point-formula}; because this branch occurs only for $n < n_0(k, C, \delta)$, its cost is absorbed into the hidden constant depending on $k, C$, and $\delta$ (hence on $\alpha_3, \alpha_{k-1}$).

Otherwise, we obtain $B \ge 3$, $3k$ distinct primes $p_1,\ldots,p_{3k} \in [B, 2B]$ avoiding all nonzero position differences $t_j - t_i$, their product $M = \prod_{j=1}^{3k} p_j$, and the auxiliary prime list $Q$ satisfying
\begin{equation}\label{eq:sparse-mod-props}
  M = \Theta_k(n^{1+\delta}), \qquad
  M^{2 - \eta} = O_k(n^{2-\delta}), \qquad
  n D(M) + \sum_{i=2}^{k-1} F_i(M) = \Ot_{k,C}(n^{2-\delta}),
\end{equation}
where the second relation follows from~\eqref{eq:sparse-balance}.
Write $\cR := \Z / M\Z$.
Because each prime factor $p_j$ avoids every nonzero $t_\ell - t_m$, every pairwise difference $t_\ell - t_m$ ($\ell \neq m$) is a unit in $\cR$.

\paragraph{Step 3: Collision removal with the minimum-removed-position rule.}
For each color $i \in \{0,\ldots,k-1\}$, bucket the elements of $A_i$ by their residue modulo $M$.
Move every bucket of size $c \ge 2$ in its entirety into the \emph{removed} set $P_i \subseteq A_i$, and keep all singleton buckets in the \emph{retained} set $A_i^\circ := A_i \setminus P_i$.
Tag each element of $A_i$ with a color-specific Boolean flag indicating membership in $P_i$.
Since $c \le c(c-1)$ for every integer $c \ge 2$, summing over all buckets and colors yields
\[
  \sum_{i=0}^{k-1} |P_i| \;\le\; D(M).
\]
For each position $i \in \{0,\ldots,k-1\}$, fix the partner position $j(i) := (i + 1) \bmod k \neq i$.
Initialize $N_{\mathrm{out}} := 0$.
For every $i \in \{0,\ldots,k-1\}$, every $u \in P_i$, and every $v \in A_{j(i)}$ (ranging over the \emph{full} original set $A_{j(i)}$, not only $A_{j(i)}^\circ$), test via~\eqref{eq:two-point-formula} whether $(u, v)$ extends to a valid affine tuple $(x_0,\ldots,x_{k-1}) \in \prod_{\ell=0}^{k-1} A_\ell$; if so, increment $N_{\mathrm{out}}$ if and only if
\[
  i \;=\; \min\bigl\{\ell \in \{0,\ldots,k-1\} : x_\ell \in P_\ell\bigr\}.
\]
Every true affine solution $(x_0,\ldots,x_{k-1}) \in \prod_\ell A_\ell$ touching at least one removed set $P_\ell$ has a unique minimum index $i^*$ with $x_{i^*} \in P_{i^*}$, and is generated once (at $i = i^*$, $u = x_{i^*}$, $v = x_{j(i^*)}$) and accepted once; solutions lying entirely in $\prod_\ell A_\ell^\circ$ are never generated.
Thus $N_{\mathrm{out}}$ is the exact number of solutions in $\bigl(\prod_\ell A_\ell\bigr) \setminus \bigl(\prod_\ell A_\ell^\circ\bigr)$.
Bucketing and this enumeration run in time $\Ot_{k,C}(n + M + n D(M)) = \Ot_{k,C}(n^{2-\delta})$ (note $1 + \delta \le 6/5 < 9/5 \le 2 - \delta$).

\paragraph{Step 4: Counting all retained modular solutions.}
If $A_i^\circ = \varnothing$ for some $i$, no retained solution exists; return $N_{\mathrm{out}}$.
Otherwise, for each $i \in \{0,\ldots,k-1\}$, let $S_i := \{x \bmod M : x \in A_i^\circ\} \subseteq \cR$.
Because every bucket in $A_i^\circ$ is a singleton, the reduction map $A_i^\circ \to S_i$ is a bijection; store its color-specific inverse table $\iota_i : S_i \to A_i^\circ$.
Invoke \Cref{thm:dense-interface}(1) on $S_0,\ldots,S_{k-1}$ and $(t_0 \bmod M, \ldots, t_{k-1} \bmod M)$ to compute in time $\Ot_k(M^{2-\eta}) = \Ot_k(n^{2-\delta})$ the exact count $N_{\mathrm{mod}}$ of modular affine tuples $(r_0,\ldots,r_{k-1}) \in \prod_{i=0}^{k-1} S_i$.

Because $b = t_1 - t_0 \in \cR^\times$, compute $b^{-1} \bmod M$ via the extended Euclidean algorithm.
For any first pair $(x, y) \in A_0^\circ \times A_1^\circ$, define the forced residues
\begin{equation}\label{eq:forced-residues}
  s_j(x, y) \;:=\; b^{-1}\bigl((t_1 - t_j) x + (t_j - t_0) y\bigr) \bmod M \;\in\; \cR \qquad (2 \le j < k).
\end{equation}
Call a pair $(x, y) \in A_0^\circ \times A_1^\circ$ \emph{extendable} if $s_j(x, y) \in S_j$ for every $j \in \{2,\ldots,k-1\}$.
Since $(r_0,\ldots,r_{k-1}) \in \prod_i S_i$ satisfies $r_j \equiv a + t_j d \pmod M$ iff $d \equiv b^{-1}(r_1 - r_0)$, $a \equiv r_0 - t_0 d$, and hence $r_j \equiv s_j(\iota_0(r_0), \iota_1(r_1)) \pmod M$ for all $j \ge 2$, the bijections $\iota_i$ put modular affine solutions in $\prod_i S_i$ in exact bijection with extendable pairs $(x, y) \in A_0^\circ \times A_1^\circ$, via
\[
  (x, y) \;\longmapsto\; \tau(x, y) \;:=\; \bigl(x,\, y,\, \iota_2(s_2(x, y)),\, \ldots,\, \iota_{k-1}(s_{k-1}(x, y))\bigr) \;\in\; \prod_{i=0}^{k-1} A_i^\circ.
\]
Every true integer solution $(x_0,\ldots,x_{k-1}) \in \prod_i A_i^\circ$ satisfies $R_j(x_0, x_1, x_j) = 0$ over $\Z$, hence $x_j \equiv s_j(x_0, x_1) \pmod M$, so $(x_0, x_1)$ is extendable with $\tau(x_0, x_1) = (x_0,\ldots,x_{k-1})$.
Conversely, an extendable pair $(x, y)$ produces a \emph{spurious} modular solution (i.e., $\tau(x, y)$ is not a true rational affine tuple) if and only if there exists at least one $i \in \{2,\ldots,k-1\}$ with $R_i(x, y, \iota_i(s_i(x, y))) \neq 0$.

\paragraph{Step 5: Listing strictly false modular triples via mod-$q$ bucketing.}
Initialize an empty list $\mathcal{K}$ of candidate first-pair keys $(x, y) \in A_0^\circ \times A_1^\circ$.
For every position $i \in \{2,\ldots,k-1\}$ and every prime $q \in Q$:
\begin{enumerate}[label=\arabic*.]
  \item Partition $A_0^\circ, A_1^\circ, A_i^\circ$ into buckets $B_{0, u}, B_{1, v}, B_{i, w}$ ($u, v, w \in \{0,\ldots,q-1\}$) according to their \emph{original integer} residues modulo $q$.
  \item For every triple $(u, v, w) \in \{0,\ldots,q-1\}^3$ such that all three buckets are nonempty and
  \[
    R_i(u, v, w) \;\not\equiv\; 0 \pmod q,
  \]
  let $U', V', W' \subseteq \cR$ be the mod-$M$ residue sets of $B_{0, u}, B_{1, v}, B_{i, w}$ (automatically duplicate-free because they are subsets of $A_0^\circ, A_1^\circ, A_i^\circ$).
  Invoke \Cref{thm:dense-interface}(2) on $(U', V', W')$ with coefficients
  \[
    a_0 := -(t_1 - t_i) \bmod M, \qquad a_1 := -(t_i - t_0) \bmod M, \qquad a_2 := b \bmod M,
  \]
  all three of which are units in $\cR$.
  \item For every listed triple $(r_0, r_1, r_i) \in U' \times V' \times W'$, map back via $\iota_0, \iota_1$ and append the key $(\iota_0(r_0), \iota_1(r_1))$ to $\mathcal{K}$.
\end{enumerate}

Every triple $(r_0, r_1, r_i)$ listed in Step~5 corresponds to a unique original triple $(x, y, z) = (\iota_0(r_0), \iota_1(r_1), \iota_i(r_i)) \in A_0^\circ \times A_1^\circ \times A_i^\circ$ satisfying $M \mid R_i(x, y, z)$ and $R_i(x, y, z) \equiv R_i(u, v, w) \not\equiv 0 \pmod q$, so necessarily $R_i(x, y, z) \neq 0$.
(If $q \mid M$, then $M \mid R_i$ forces $q \mid R_i$, so such a call simply outputs nothing; coprimality between $q$ and $M$ is not required.)
In particular, \emph{no genuine integer triple with $R_i(x,y,z) = 0$ is ever output}.
For each fixed $i$ and $q$, any original triple $(x, y, z) \in A_0^\circ \times A_1^\circ \times A_i^\circ$ falls into a unique bucket triple $(u, v, w)$ and is output at most once.
Since $A_\ell^\circ \subseteq A_\ell$, the total number of triples output across all calls—and hence $|\mathcal{K}|$—is at most
\[
  |\mathcal{K}| \;\le\; |Q| \sum_{i=2}^{k-1} F_i(M) \;=\; \Ot_{k,C}(n^{2-\delta}),
\]
using $|Q| = O_C(\log(2n))$ from \Cref{thm:modulus}(2) and~\eqref{eq:sparse-mod-props}.
The total number of calls to \Cref{thm:dense-interface}(2) is at most $(k - 2) \sum_{q \in Q} q^3 = \poly_{k,C}(\log(2n))$, so even rebuilding bucket tables of length $M$ per call takes total startup time $\Ot_{k,C}(n + M + M^{2-\eta}) = \Ot_{k,C}(n^{2-\delta})$, and the additive output work sums to $\Ot_{k,C}(|\mathcal{K}|) = \Ot_{k,C}(n^{2-\delta})$.

\paragraph{Step 6: First-pair key calibration and exactness.}
Sort and deduplicate $\mathcal{K}$.
For each distinct key $(x, y) \in \mathcal{K}$, test whether $(x, y)$ is extendable (i.e., $s_j(x, y) \in S_j$ for all $2 \le j < k$), and let $N_{\mathrm{bad}}$ be the number of distinct keys in $\mathcal{K}$ that pass this test.
Return
\[
  N \;:=\; N_{\mathrm{out}} + N_{\mathrm{mod}} - N_{\mathrm{bad}}.
\]

We verify that $N_{\mathrm{bad}}$ equals the exact number of spurious modular solutions in $\prod_{i=0}^{k-1} S_i$:
\begin{itemize}
  \item \emph{Soundness:} Suppose $(x, y) \in \mathcal{K}$ is extendable, and suppose $(x, y)$ was appended to $\mathcal{K}$ from some output triple $(r_0, r_1, r_i)$ at index $i$ with original elements $(x, y, z) \in A_0^\circ \times A_1^\circ \times A_i^\circ$.
  Then $M \mid R_i(x, y, z)$ and $R_i(x, y, z) \neq 0$.
  Because $b$ is invertible modulo $M$, $M \mid R_i(x, y, z)$ forces $z \bmod M = s_i(x, y)$; because $\iota_i$ is single-valued on $S_i$ and $z \in A_i^\circ$, we must have $z = \iota_i(s_i(x, y))$.
  Thus the full tuple $\tau(x, y)$ has $i$-th coordinate $z$ and satisfies $R_i(x, y, z) \neq 0$, so $\tau(x, y)$ is indeed a spurious modular solution.
  \item \emph{Completeness:} Conversely, suppose $(x, y) \in A_0^\circ \times A_1^\circ$ is extendable and $\tau(x, y)$ is spurious.
  Then for some $i \in \{2,\ldots,k-1\}$ and $z := \iota_i(s_i(x, y)) \in A_i^\circ$, we have $M \mid R_i(x, y, z)$ and $R_i(x, y, z) \neq 0$.
  By \Cref{thm:modulus}(2), $0 < |R_i(x, y, z)| < \prod_{q \in Q} q$.
  Because the primes in $Q$ are distinct, at least one $q \in Q$ does not divide $R_i(x, y, z)$.
  In Step~5 for this $(i, q)$, the triple $(x, y, z)$ lands in a bucket triple with $R_i(u, v, w) \not\equiv 0 \pmod q$, so \Cref{thm:dense-interface}(2) outputs $(x \bmod M, y \bmod M, z \bmod M)$ and appends $(x, y)$ to $\mathcal{K}$.
  Deduplicating $\mathcal{K}$ counts $(x, y)$ exactly once regardless of how many indices $i$ or primes $q$ reported it.
\end{itemize}
Therefore $N_{\mathrm{mod}} - N_{\mathrm{bad}}$ is the exact number of true rational affine solutions in $\prod_{i=0}^{k-1} A_i^\circ$, and adding $N_{\mathrm{out}}$ yields $N$.

\paragraph{Total time and word length.}
Because $\delta \le 1/5$, \Cref{thm:modulus} runs in time $\Ot_{k,C}(n^{26/15}) \subseteq \Ot_{k,C}(n^{2-\delta})$ (as $26/15 < 9/5 \le 2 - \delta$).
Steps 1--6 all run within $\Ot_{k,C}(n^{2-\delta})$ time (sorting and checking $\mathcal{K}$ takes $\Ot_k(|\mathcal{K}| + 1) = \Ot_{k,C}(n^{2-\delta})$ time).
Every intermediate integer, position difference, numerator/denominator in~\eqref{eq:two-point-formula}, modulus $M$, counter ($N_{\mathrm{mod}} \le n^2$), and address is bounded by $n^{O_{k,C}(1)}$, and $\log M = O_k(\log n)$, so $O_{k,C}(\log n)$-bit words suffice.
\end{proof}

\subsection{Proof of \texorpdfstring{\Cref{thm:sparse-kap}}{Theorem 1.1}: Sparse \texorpdfstring{\kAP}{k-AP} Detection and Counting}\label{subsec:sparse-kap}

\thmsparsekap*

\begin{proof}[Proof of \Cref{thm:sparse-kap}]
If $n < k$, a positive common difference $d > 0$ requires $k$ distinct elements in $A$, so return $0$ (and ``no'' for detection) in $O(1)$ time.
Assume henceforth that $n \ge k \ge 3$.
Construct $k$ identical copies $A_0 = A_1 = \cdots = A_{k-1} := A$ and set the positions $t_i := i$ for $0 \le i < k$.
These positions are pairwise distinct, and since $n \ge k$ and $c \ge 1$, every position and element satisfies $0 \le t_i \le k - 1 < n \le n^c$ and $0 \le x \le \lfloor n^c \rfloor \le n^c$.
Because \Cref{thm:sparse-count} allows identical/overlapping color classes, invoke it with $C := c$ to obtain the exact ordered-tuple count
\[
  N \;=\; \#\bigl\{(x_0,\ldots,x_{k-1}) \in A^k : \exists\, a, d \in \Q,\; \forall i,\; x_i = a + i d\bigr\}.
\]
For $t_i = i$, we have $a = x_0 \in \Z$ and $d = x_1 - x_0 \in \Z$ automatically.
The constant tuples ($d = 0$) contribute exactly $n$ tuples (one $(x,\ldots,x)$ for each $x \in A$).
For nonzero $d$, reversing a progression $(a, d) \mapsto (a + (k-1)d, -d)$ preserves membership in $A$ and establishes a bijection between progressions with $d > 0$ and those with $d < 0$.
Therefore, the exact number of $k$-APs with $d \in \Z_{>0}$ is $(N - n)/2$, and a nontrivial $k$-AP exists if and only if $N > n$.

Instantiating \Cref{thm:sparse-count} with \Cref{thm:bg-rwise} (via \Cref{rem:dense-constants}(i)) gives $\eta_4 = 1/3072$ and hence $\delta_4 = \frac{1/3072}{3 - 1/3072} = 1/9215$, and $\eta_3 = 2/4609$ giving $\delta_3 = 2/13825$, proving part~(i).
Instantiating \Cref{thm:sparse-count} with our self-contained \Cref{thm:self-contained-rwise} (proved independently in \Cref{subsec:self-rwise}, with \Cref{rem:dense-constants}(ii)) gives $\delta_k = \eta_k^{\mathrm{sc}}/(3 - \eta_k^{\mathrm{sc}})$, yielding $\delta_4 = 1/1{,}672{,}703$, $\delta_5 = 1/2{,}090{,}879$, and $\delta_k = \Omega(k^{-1 - \log_2 264})$, proving part~(ii).
Building the input takes $O_k(n)$ time, $N \le n^2$ fits in $O(\log n)$ bits, and for fixed $k, c$ the polylogarithmic factors in $\Ot_{k,c}(n^{2-\delta_k})$ are bounded by $O_{k,c}(n^{\delta_k/2})$, yielding $O_{k,c}(n^{2-\eps_k})$ with $\eps_k = \delta_k/2 > 0$ on an $O(\log n)$-bit word RAM (by multi-word operand simulation, \Cref{subsec:model}).
\end{proof}

\subsection{Proof of \texorpdfstring{\Cref{thm:vector}}{Theorem 1.3}: Fixed-Dimension Vectors and Witness Extraction}\label{subsec:vector}

\thmvector*

\begin{proof}[Proof of \Cref{thm:vector}]
Let $H := \max\bigl(\{1\} \cup \{|t_i| : 0 \le i < k\} \cup \bigcup_{i=0}^{k-1} \{\|x\|_\infty : x \in V_i\}\bigr) \le n^C$, and set the radix
\[
  L \;:=\; 12 H^2 + 1.
\]
Define the $\Z$-linear encoding $f : \Z^D \to \Z$ by
\[
  f(v) \;:=\; \sum_{r=0}^{D-1} v_r L^r \qquad \text{for } v = (v_0,\ldots,v_{D-1}) \in \Z^D.
\]
We claim that $f$ vanishes on a vector $w \in \Z^D$ with $\|w\|_\infty < L$ if and only if $w = 0$.
Indeed, if $f(w) = 0$, then $w_0 \equiv f(w) \equiv 0 \pmod L$; since $|w_0| < L$, this forces $w_0 = 0$.
Dividing $f(w)$ by $L$ and repeating for $r = 1, \ldots, D-1$ gives $w = 0$.

Consequently:
\begin{enumerate}[label=(\alph*)]
  \item \emph{Injectivity on input points:} Any two vectors $u, v \in \bigcup_{i=0}^{k-1} V_i$ satisfy $\|u - v\|_\infty \le 2H < L$, so $f(u) = f(v) \implies f(u - v) = 0 \implies u = v$ (even with negative coordinates).
  \item \emph{Exact equivalence of affine patterns:} Write $b := t_1 - t_0 \neq 0$. A vector tuple $(x_0,\ldots,x_{k-1}) \in \prod_{i=0}^{k-1} V_i$ admits $a, d \in \Q^D$ with $x_i = a + t_i d$ for all $i$ if and only if for every $i \in \{2,\ldots,k-1\}$,
  \[
    w_i \;:=\; b x_i - (t_1 - t_i) x_0 - (t_i - t_0) x_1 \;=\; 0 \in \Z^D
  \]
  (necessity follows by substitution; sufficiency follows by taking $d := (x_1 - x_0)/b$ and $a := x_0 - t_0 d$).
  Since $\|w_i\|_\infty \le 2H \cdot H + 2H \cdot H + 2H \cdot H = 6H^2 < L$, we have $w_i = 0 \iff f(w_i) = 0$.
  By $\Z$-linearity of $f$, $f(w_i) = b f(x_i) - (t_1 - t_i) f(x_0) - (t_i - t_0) f(x_1)$, so $(x_0,\ldots,x_{k-1})$ is a rational affine tuple in $\Z^D$ if and only if $(f(x_0),\ldots,f(x_{k-1}))$ is a rational affine tuple in $\Z$.
  \item \emph{Polynomial magnitude bound:} Every $v \in \bigcup_i V_i$ satisfies
  \[
    |f(v)| \;\le\; D H L^{D-1} \;\le\; D \cdot 13^{D-1} H^{2D-1} \;\le\; D \cdot 13^{D-1} n^{(2D-1)C}.
  \]
  Since $n \ge 2$, choosing the fixed constant $C' := (2D - 1)C + \lceil \log_2(D \cdot 13^{D-1}) \rceil \ge C$ (depending only on $C$ and $D$) ensures $|f(v)| \le n^{C'}$ and $|t_i| \le n^C \le n^{C'}$ for all $n \ge 2$.
\end{enumerate}

Let $A_i := \{f(v) : v \in V_i\}$ for $0 \le i < k$, storing for each color $i$ the inverse lookup map $f(v) \mapsto v$ (valid by~(a)).
Invoking \Cref{thm:sparse-count} on $t_0,\ldots,t_{k-1}$ and $A_0,\ldots,A_{k-1}$ with common size bound $n$ and exponent $C'$ computes the exact count $N_{\mathrm{all}}$ for task~(i) in time $\Ot_{k,D,C}(n^{2-\delta_k})$.

For task~(ii), a rational affine tuple $(x_0,\ldots,x_{k-1})$ has $d = 0$ if and only if $x_0 = x_1 = \cdots = x_{k-1} \in \bigcap_{i=0}^{k-1} V_i$.
Conversely, if $d \neq 0$, then for every $i \neq j$ we have $x_i - x_j = (t_i - t_j) d \neq 0$, so all $k$ points are automatically pairwise distinct.
Computing $N_0 := \bigl|\bigcap_{i=0}^{k-1} V_i\bigr|$ by sorting and binary search in $\Ot_{k,D,C}(n)$ time yields the exact non-constant count $N_{\neq 0} := N_{\mathrm{all}} - N_0$.

To extract a witness whenever $N_{\mathrm{all}} > 0$ (respectively, $N_{\neq 0} > 0$), shrink the color classes $V_0,\ldots,V_{k-1}$ sequentially down to singletons: for $i = 0, \ldots, k-1$, while $|V_i| > 1$, split $V_i = V_i' \sqcup V_i''$ into two halves of sizes $\lfloor |V_i|/2 \rfloor$ and $\lceil |V_i|/2 \rceil$, keep all other colors unchanged, and recompute the count (recomputing the intersection size for task~(ii)) with $V_i'$ in place of $V_i$, using the \emph{same} encoding $f$, upper bound $n$, and exponent $C'$.
Because $V_i = V_i' \sqcup V_i''$ partitions the remaining solution set, retaining $V_i'$ if its count is positive and $V_i''$ otherwise preserves positivity and halves $|V_i|$.
After at most $k \lceil \log_2 n \rceil$ additional calls to \Cref{thm:sparse-count} per witness (and note that when $N_{\neq 0} > 0$, a task~(ii) witness also serves as a task~(i) witness), every color is a singleton $\{x_i\}$; output $(x_0,\ldots,x_{k-1})$ together with the exact rational vectors $d = (x_1 - x_0)/b$ and $a = (b x_0 - t_0(x_1 - x_0))/b$ (stored via numerators and common denominator $b$).
All preprocessing, intersection computations, and subset copies cost $\Ot_{k,D,C}(n)$ per step; since $\delta_k \le 1/5 < 1$, the total running time is $\Ot_{k,D,C}(n^{2-\delta_k}) \subseteq O_{k,D,C}(n^{2-\delta_k/2})$ on an $O_{k,D,C}(\log n)$-bit word RAM.
\end{proof}

\subsection{Proof of \texorpdfstring{\Cref{prop:counterexample}}{Proposition 1.6}: Joint Counterexample to Three Naive Counting Rules}\label{subsec:counterexample}

\propcounterexample*

\begin{proof}[Proof of \Cref{prop:counterexample}]
Set $n := 58^{12}$ and $t := (0, 59, 120, -1)$, so $b = t_1 - t_0 = 59$ and
\[
  R_i(x, y, z) \;=\; 59(z - x) - t_i(y - x) \qquad (i \in \{2, 3\}).
\]
By Bernoulli's inequality, $(59/58)^{9215} \ge 1 + 9215/58 > 159 > 58$, so $58 < 58^{1 + 1/9215} < 59$, which gives $B = \lceil n^{(1 + 1/9215)/12} \rceil = 59$.
Sieving $\{59,\ldots,118\}$ by multiples of $2, 3, 5, 7$ yields exactly $14$ primes in $[59, 118]$:
\[
  59,\; 61,\; 67,\; 71,\; 73,\; 79,\; 83,\; 89,\; 97,\; 101,\; 103,\; 107,\; 109,\; 113.
\]
The six pairwise position differences $|t_j - t_i|$ are $1, 59, 60, 61, 120, 121$, whose prime factors in $[59, 118]$ are precisely $59$ and $61$.
Consequently, exactly $12$ eligible primes remain, so the modulus
\[
  M \;=\; 67 \cdot 71 \cdot 73 \cdot 79 \cdot 83 \cdot 89 \cdot 97 \cdot 101 \cdot 103 \cdot 107 \cdot 109 \cdot 113
\]
is uniquely forced regardless of selection order.

Define $P := \{2 + j M : j \in \{0, 1, 2, 3\}\}$ and the four color classes
\[
  A_0 = A_1 := P \cup \{0, 1, 3\}, \qquad
  A_2 := P \cup \{M, M + 1, 3\}, \qquad
  A_3 := P \cup \{M, 3\}.
\]
Each set has size at most $7 \le n$, and every element is nonnegative and at most $3M + 2 \le 3 \cdot 118^{12} + 2 < 58^{24} = n^2$, so the instance satisfies all hypotheses (with $C = 2$).

\paragraph{Verification of (i).}
Every element of every $A_i$ has standard residue modulo $M$ in $\{0, 1, 2, 3\}$.
For any triple of residues $(r_0, r_1, r_i) \in \{0, 1, 2, 3\}^3$, we have $|59(r_i - r_0) - t_i(r_1 - r_0)| \le 3(59 + 120) = 537 < M$, so the congruence $R_i(r_0, r_1, r_i) \equiv 0 \pmod M$ is equivalent to the integer equality $59(r_i - r_0) = t_i(r_1 - r_0)$.
Because both $t_2 = 120$ and $t_3 = -1$ are coprime to $59$, $59$ must divide $r_1 - r_0 \in \{-3,\ldots,3\}$, forcing $r_1 = r_0$ and hence $r_i = r_0$.
Thus on the deduplicated residue sets $S_0^{\mathrm{all}} = S_1^{\mathrm{all}} = S_2^{\mathrm{all}} = \{0, 1, 2, 3\}$ and $S_3^{\mathrm{all}} = \{0, 2, 3\}$, the congruence $R_i \equiv 0 \pmod M$ has exactly $4$ solutions for $i = 2$ and $3$ solutions for $i = 3$ (whereas preserving multiplicity counts residue $2$ with weight $4^3 = 64$, giving $T_2(M) = 67$ and $T_3(M) = 66$).

On the other hand, consider the true integer equation $R_i(x, y, z) = 0$ over $A_0 \times A_1 \times A_i$.
Any solution must first satisfy $R_i \equiv 0 \pmod M$, so $x \equiv y \equiv z \equiv r \pmod M$ for some $r \in \{0, 1, 2, 3\}$.
\begin{itemize}
  \item If $r = 2$, write $x = 2 + j_0 M$, $y = 2 + j_1 M$, $z = 2 + j_i M$ with $j_0, j_1, j_i \in \{0,1,2,3\}$. Dividing $R_i(x, y, z) = 0$ by $M$ yields $59(j_i - j_0) = t_i(j_1 - j_0)$, which again forces $j_0 = j_1 = j_i$, yielding $4$ true triples.
  \item If $r = 3$, then $(x, y, z) = (3, 3, 3)$ is a true triple.
  \item If $r \in \{0, 1\}$ (noting that residue $1$ appears in $A_i$ only for $i = 2$, not for $i = 3$), then $x = y = r$ while $z = r + M$, giving $R_i(x, y, z) = 59 M \neq 0$.
\end{itemize}
Hence $T_2^* = T_3^* = 5$, which is strictly larger than both deduplicated modular counts $4$ and $3$.

\paragraph{Verification of (ii).}
A tuple $(x_0, x_1, x_2, x_3) \in \prod_{i=0}^3 A_i$ is a rational affine solution if and only if $R_2(x_0, x_1, x_2) = 0$ and $R_3(x_0, x_1, x_3) = 0$; by the analysis above, the true solutions are precisely the $5$ constant tuples $(v, v, v, v)$ for $v \in P \cup \{3\}$.
In every color $i \in \{0, 1, 2, 3\}$, the unique residue bucket of size at least $2$ is the residue-$2$ bucket $P$, so $P_i = P$ for all $i$.
All $4$ constant tuples with $v \in P$ have all $4$ coordinates removed; enumerating solutions independently from each removed position $i \in \{0, 1, 2, 3\}$ counts these $4$ solutions $4 \times 4 = 16$ times.

\paragraph{Verification of (iii).}
After removing $P$, the retained sets are $A_0^\circ = A_1^\circ = \{0, 1, 3\}$, $A_2^\circ = \{M, M + 1, 3\}$, and $A_3^\circ = \{M, 3\}$.
By the analysis above, the false retained triples with $M \mid R_i$ and $R_i \neq 0$ are:
\begin{itemize}
  \item at $i = 2$: $(0, 0, M)$ and $(1, 1, M + 1)$ (both with $R_2 = 59M \neq 0$);
  \item at $i = 3$: $(0, 0, M)$ (with $R_3 = 59M \neq 0$).
\end{itemize}
Thus there are $3$ false triples in total, projecting to $2$ distinct first-pair keys $(0, 0)$ and $(1, 1)$.
However, residue $1$ is absent from $S_3 = \{0, 3\}$, so key $(1, 1)$ does not extend to color $3$.
The retained modular $4$-tuples are precisely $(0, 0, 0, 0)$ (lifting to the spurious tuple $(0, 0, M, M)$) and $(3, 3, 3, 3)$ (lifting to the true tuple $(3, 3, 3, 3)$), so $N_{\mathrm{mod}} = 2$, $N_{\mathrm{bad}} = 1$, and the true total is $N = N_{\mathrm{out}} + N_{\mathrm{mod}} - N_{\mathrm{bad}} = 4 + 2 - 1 = 5$.
Subtracting either $3$ or $2$ from $N_{\mathrm{out}} + N_{\mathrm{mod}} = 6$ gives the wrong answer ($3$ or $4$).
\end{proof}

\section{Self-Contained Rectangular \texorpdfstring{$r$}{r}-Wise Product and Additive Listing}\label{sec:self-contained}

In this section we make all of our main results completely self-contained—eliminating any dependence on fast matrix multiplication or external preprints—and establish our deterministic additive output-sensitive listing and detection theorem (\Cref{thm:listing}).
\Cref{subsec:self-rwise} proves \Cref{thm:self-contained-rwise}, adapting the coordinate-exchange and disjoint-subset-convolution framework of Kintali~\cite[Section~5, Lemma~5.1]{Kin26} (combined with fast ranked subset convolution~\cite{BHKK07}) and streamlining the correction index to a single unconstrained subset $R \subseteq [p]$ to obtain an explicit inverse-polynomial exponent $\gamma_r = (4 \cdot 264^{\lceil \log_2 r \rceil})^{-1}$ for every fixed order $r \ge 2$.
\Cref{subsec:listing} then combines \Cref{thm:self-contained-rwise} with \Cref{thm:modulus}, \Cref{lem:crt}, and \Cref{lem:box-listing} to prove \Cref{thm:listing}.

\subsection{Proof of \texorpdfstring{\Cref{thm:self-contained-rwise}}{Theorem 1.4}: Coordinate Exchange and Ranked Subset Convolution}\label{subsec:self-rwise}

\thmselfrwise*

Because every entry of the target table $T(x) = \sum_{u=0}^{m-1} \prod_{i=1}^r X_i(x_{-i}, u)$ lies in $\{0, 1, \ldots, m\}$, it suffices to compute $T(x)$ over the commutative ring $\cR_m := \Z / (m+1)\Z$ and take the standard representative in $\{0,\ldots,m\}$.
Note that our algorithm uses only ring additions, subtractions, and multiplications in $\cR_m$, with no divisions, so composite moduli $m+1$ pose no obstacle.

We first solve a recursive generalization on a power-of-two number of binary words.

\begin{lemma}[Recursive Exact Summation with Omitted Bit Positions]\label{lem:coord-exchange-rec}
Fix an integer $j \ge 0$ and let $K := 2^j$.
Let $m \ge 1$, $\ell \ge 1$, and $a \ge 1$ be integers, and let $\cR_m := \Z / (m+1)\Z$.
Suppose that for every summation index $u \in \{0,1\}^a$, we are given a subset of omitted positions $S_u \subseteq [\ell]$ such that
\begin{equation}\label{eq:s-invariant}
  s \;:=\; \min_{u \in \{0,1\}^a} |S_u| \;\ge\; 2 \cdot 264^j \, a,
\end{equation}
together with $K$ factor functions $F_1,\ldots,F_K$ taking values in $\cR_m$, where for each $i \in [K]$ and each $u \in \{0,1\}^a$, the factor $F_i(x, u)$ depends only on $u$, the $K - 1$ words $x_{-i} \in (\{0,1\}^\ell)^{K-1}$, and the visible bits of word $x_i$ on $V_u := [\ell] \setminus S_u$, and is supplied as a table indexed by those visible bits (for each $u$, its visible-bit index and table offset are stored explicitly).
Then there is a deterministic algorithm on an $O(K\ell + \log(m+1))$-bit word RAM that computes the entire table
\[
  T(x) \;:=\; \sum_{u \in \{0,1\}^a} \prod_{i=1}^{K} F_i(x, u) \;\in\; \cR_m \qquad \text{for all } x \in (\{0,1\}^\ell)^K
\]
in time $O_K\!\bigl(2^{K\ell} \cdot \poly(K\ell, \log(m+1))\bigr)$.
\end{lemma}

Observe first that for any instance of \Cref{lem:coord-exchange-rec}, letting $Q := 2^{K\ell}$ denote the output size, every factor table $F_i$ has total size at most
\[
  \sum_{u \in \{0,1\}^a} 2^{(K-1)\ell + (\ell - |S_u|)} \;\le\; 2^{a + K\ell - s} \;\le\; 2^{K\ell} \;=\; Q,
\]
since $s \ge 2 \cdot 264^j a \ge 2a > a$.
Moreover, $2^a \le 2^{s/2} \le 2^{\ell/2} \le Q^{1/2} \le Q$, and $\ell \ge s \ge 2 \cdot 264^j a$.

We prove \Cref{lem:coord-exchange-rec} by induction on $j \ge 0$.
First, we isolate the two deterministic building blocks for the inductive step $j \ge 1$: greedy codebooks (\Cref{claim:codebooks}) and the pairing-convolution-cancellation identity (\Cref{claim:cancellation}).

\begin{claim}[Greedy Separating Codebooks and Swap Strings]\label{claim:codebooks}
Suppose $j \ge 1$ (so $K = 2^j \ge 2$) and $s \ge 2 \cdot 264^j a \ge 528a$.
Set $d := 16a$, $p := 2d = 32a$, $f := p - 1 = 32a - 1$, $a' := a + p = 33a$, and $E_u := S_u \cap \{f+1,\ldots,\ell\}$ for each $u \in \{0,1\}^a$.
Then in deterministic time $O(Q \cdot \poly(K\ell))$, one can construct:
\begin{enumerate}[label=(\roman*)]
  \item subsets $W_u \subseteq [p]$ for all $u \in \{0,1\}^a$ such that $|W_u \setminus W_v| > 4a$ for every ordered pair $u \neq v$;
  \item a family $\cC$ of exactly $2^f$ distinct subsets $C \subseteq [p]$ (called \emph{admissible}) such that
  \begin{equation}\label{eq:admissible}
    C \cap (W_u \setminus W_v) \;\neq\; \varnothing \qquad \text{for every } C \in \cC \text{ and every ordered pair } u \neq v,
  \end{equation}
  together with an explicit bijection between $\{0,1\}^f$ and $\cC$ and a membership lookup table for $\cC$ of size $2^p$; and
  \item for every $C \in \cC$, a binary swap string $B_C \in \{0,1\}^{\{f+1,\ldots,\ell\}}$ such that for all distinct $C, C' \in \cC$ and every $u \in \{0,1\}^a$, the Hamming distance of $B_C$ and $B_{C'}$ restricted to $E_u$ satisfies $\dist_{E_u}(B_C, B_{C'}) > |E_u| / 4$.
\end{enumerate}
\end{claim}

\begin{proof}
We first record an elementary Hamming tail bound: for any integer $D \ge 1$, any fixed string $y \in \{0,1\}^D$, and a uniformly random string $X \in \{0,1\}^D$, the Hamming distance $H := \dist(X, y)$ satisfies $\mathbb{E}[2^{-H}] = (\frac{1}{2}\cdot 1 + \frac{1}{2}\cdot \frac{1}{2})^D = (3/4)^D$.
By Markov's inequality,
\begin{equation}\label{eq:hamming-tail}
  \Pr[H \le D/4] \;=\; \Pr[2^{-H} \ge 2^{-D/4}] \;\le\; 2^{D/4} (3/4)^D \;=\; \bigl(2^{1/4} \cdot \tfrac{3}{4}\bigr)^D \;<\; 2^{-D/8},
\end{equation}
where the strict inequality holds because $(4/3)^8 = 65{,}536 / 6{,}561 > 8$, equivalently $2^{1/4} \cdot (3/4) < 2^{-1/8}$.

\emph{Part~(i).}
Scan all $2^d$ strings in $\{0,1\}^d$ in lexicographic order, greedily adding a string whenever its Hamming distance to every previously chosen codeword exceeds $d/4 = 4a$, and stopping once $2^a$ codewords $(w_u)_{u \in \{0,1\}^a}$ have been collected.
While fewer than $2^a$ codewords have been chosen,~\eqref{eq:hamming-tail} with $D = d = 16a$ shows that the fraction of $\{0,1\}^d$ excluded by the chosen codewords is strictly less than $2^a \cdot 2^{-d/8} = 2^a \cdot 2^{-2a} = 2^{-a} < 1$, so the greedy scan always succeeds in time $O(2^{d+a} d)$.
Partition $[p] = [2d]$ into the $d$ disjoint pairs $\{2r-1, 2r\}$ ($1 \le r \le d$), and let $W_u \subseteq [p]$ select $2r - 1$ if bit $r$ of $w_u$ is $0$ and $2r$ if bit $r$ of $w_u$ is $1$.
Whenever $u \neq v$, every coordinate where $w_u$ and $w_v$ disagree places one element into $W_u \setminus W_v$, so $|W_u \setminus W_v| = \dist(w_u, w_v) > 4a$.

\emph{Part~(ii).}
For a uniformly random subset $C \subseteq [p]$ and any fixed ordered pair $u \neq v$, $\Pr[C \cap (W_u \setminus W_v) = \varnothing] = 2^{-|W_u \setminus W_v|} < 2^{-4a}$.
By a union bound over all $2^a(2^a - 1) < 2^{2a}$ ordered pairs, the fraction of inadmissible subsets $C \subseteq [p]$ is strictly less than $2^{2a} \cdot 2^{-4a} = 2^{-2a} \le 1/4 < 1/2$.
Hence strictly more than $2^{p-1} = 2^f$ subsets $C \subseteq [p]$ are admissible.
Enumerating all $2^p$ subsets $C \subseteq [p]$ in lexicographic order, testing~\eqref{eq:admissible} over all $u \neq v$, and taking the first $2^f$ admissible subsets constructs $\cC$, its bijection with $\{0,1\}^f$, and its $2^p$-entry membership table in time $O(2^{p+2a} p)$.

\emph{Part~(iii).}
For every $u \in \{0,1\}^a$, since $s \ge 528a = 16 a'$ and $f = 32a - 1$, we have
\[
  |E_u| \;\ge\; |S_u| - f \;\ge\; s - f \;\ge\; 496a + 1 \;>\; 495a \;=\; 15 a'.
\]
Scan all $2^{\ell-f}$ strings $B \in \{0,1\}^{\{f+1,\ldots,\ell\}}$ in lexicographic order, greedily accepting $B$ whenever $\dist_{E_u}(B, B') > |E_u|/4$ for every previously accepted string $B'$ and every $u \in \{0,1\}^a$, and stopping once $2^f$ strings are found (which we assign bijectively to $C \in \cC$).
While fewer than $2^f$ strings have been accepted, applying~\eqref{eq:hamming-tail} on $E_u$ (with $D = |E_u| > 15 a'$) and taking a union bound over all $< 2^f \cdot 2^a = 2^{a' - 1}$ pairs $(B', u)$ shows that the excluded fraction of $\{0,1\}^{\{f+1,\ldots,\ell\}}$ is strictly less than
\[
  2^{a' - 1} \cdot 2^{-15a'/8} \;=\; 2^{-7a'/8 - 1} \;<\; 1.
\]
Thus the single greedy pass always succeeds and takes time $O(2^{\ell-f} \cdot 2^f \cdot 2^a \cdot \ell) = O(2^{\ell+a} \ell)$.

Finally, since $K \ge 2$ and $\ell \ge s \ge 528a$, we have $p + 2a = 34a < K\ell$ and $\ell + a < 2\ell \le K\ell$, so all three constructions run in total time $O(Q \cdot \poly(K\ell))$.
\end{proof}

\begin{claim}[Pairing, Ranked Subset Convolution, and $R$-Indexed Cancellation]\label{claim:cancellation}
In the setting of \Cref{claim:codebooks}, pair the $K$ words as $(x_1, y_1), \ldots, (x_{K/2}, y_{K/2})$ (with $x_1$ as the first word) and fix the $f$-bit prefixes of all $K - 1$ words other than $x_1$.
Identify the $f$-bit prefix of $x_1$ with $C \in \cC$.
Encode the $K$ suffixes of length $\ell - f$ into $K/2$ new words $z = (z_1,\ldots,z_{K/2})$ of length $\ell' := 2(\ell - f)$ indexed by $(e, \beta) \in \{f+1,\ldots,\ell\} \times \{0, 1\}$, via the selector-controlled decoding bijection
\begin{equation}\label{eq:coord-swap}
  x_i(e) \;:=\; z_i\bigl(e, B_C(e)\bigr),
  \qquad
  y_i(e) \;:=\; z_i\bigl(e, 1 - B_C(e)\bigr)
  \qquad (1 \le i \le K/2,\; f < e \le \ell).
\end{equation}
For fixed $z$, $C \in \cC$, and $u \in \{0,1\}^a$, let $F_i(C, u)$ and $G_i(C, u)$ denote the parent factors for $x_i$ and $y_i$ evaluated at the decoded tuple $(x, y)$, and write $F(C, u) := \prod_{i=1}^{K/2} F_i(C, u)$ and $G(C, u) := \prod_{i=1}^{K/2} G_i(C, u)$.
Define, for all $U, V, C \subseteq [p]$,
\begin{align}
  A(U) &\;:=\; \sum_{\substack{u \in \{0,1\}^a,\, C_1 \in \cC \\ C_1 \cap W_u = U}} F(C_1, u),
  \qquad
  D(V) \;:=\; \sum_{\substack{u \in \{0,1\}^a,\, C_2 \in \cC \\ C_2 \setminus W_u = V}} G(C_2, u), \label{eq:AD-defs} \\
  H(C) &\;:=\; \sum_{U \sqcup V = C} A(U) D(V) \;\in\; \cR_m. \label{eq:H-conv}
\end{align}
For any $C \in \cC$, $u \in \{0,1\}^a$, and arbitrary subset $R \subseteq [p]$, define
\begin{equation}\label{eq:C1C2-R}
  C_1(C, u, R) \;:=\; (C \cap W_u) \cup (R \setminus W_u),
  \qquad
  C_2(C, u, R) \;:=\; (R \cap W_u) \cup (C \setminus W_u).
\end{equation}
Then for every admissible $C \in \cC$:
\begin{enumerate}[label=(\roman*)]
  \item The target sum satisfies the exact identity in $\cR_m$:
  \begin{equation}\label{eq:cancel-identity}
  \begin{aligned}
    &\sum_{u \in \{0,1\}^a} F(C, u) G(C, u) \\
    &\quad =\; H(C) \;-\; \sum_{\substack{u \in \{0,1\}^a,\, R \subseteq [p] \\ R \neq C,\; C_1(C, u, R),\, C_2(C, u, R) \in \cC}} F\bigl(C_1(C, u, R), u\bigr) G\bigl(C_2(C, u, R), u\bigr).
  \end{aligned}
  \end{equation}
  \item For every valid term in the correction sum of~\eqref{eq:cancel-identity} (i.e., $R \neq C$ and $C_1, C_2 \in \cC$), we have $C_1 \neq C_2$, and for every $i \in [K/2]$, the product factor $F_i(C_1, u) G_i(C_2, u)$ does not depend on any coordinate $(e, B_{C_1}(e))$ of $z_i$ for $e \in E_u$ with $B_{C_1}(e) \neq B_{C_2}(e)$; there are strictly more than $|E_u|/4 > s/8$ such positions.
  \item Given the tables $A(U)$ and $D(V)$ ($U, V \subseteq [p]$) at a fixed $z$, all values $H(C)$ ($C \subseteq [p]$) can be computed in $O(p^2 2^p)$ ring operations in $\cR_m$.
\end{enumerate}
\end{claim}

\begin{proof}
\emph{Part~(i).}
Expand $H(C)$ for an admissible $C \in \cC$:
\[
  H(C) \;=\; \sum_{U \sqcup V = C}
    \sum_{\substack{u,\, C_1 \in \cC \\ C_1 \cap W_u = U}}
    \sum_{\substack{v,\, C_2 \in \cC \\ C_2 \setminus W_v = V}}
    F(C_1, u) G(C_2, v).
\]
In any summand, $U = C_1 \cap W_u \subseteq W_u$ and $V = C_2 \setminus W_v \subseteq [p] \setminus W_v$, so
\[
  C \;=\; U \sqcup V \;\subseteq\; W_u \cup ([p] \setminus W_v) \;=\; [p] \setminus (W_v \setminus W_u),
\]
meaning $C \cap (W_v \setminus W_u) = \varnothing$.
By admissibility~\eqref{eq:admissible} applied to the ordered pair $(v, u)$, this forces $u = v$.
For a fixed $u = v$, since $U \subseteq W_u$ and $V \subseteq [p] \setminus W_u$, the condition $U \sqcup V = C$ uniquely forces $U = C \cap W_u$ and $V = C \setminus W_u$.
Hence the surviving terms in $H(C)$ correspond bijectively to triples $(u, C_1, C_2) \in \{0,1\}^a \times \cC \times \cC$ satisfying
\begin{equation}\label{eq:C1C2-cond}
  C_1 \cap W_u = C \cap W_u \qquad\text{and}\qquad C_2 \setminus W_u = C \setminus W_u.
\end{equation}
For fixed $C$ and $u$, the map $(C_1, C_2) \mapsto R := (C_1 \setminus W_u) \cup (C_2 \cap W_u) \subseteq [p]$ is a bijection between all pairs $(C_1, C_2) \in 2^{[p]} \times 2^{[p]}$ satisfying~\eqref{eq:C1C2-cond} and all unconstrained subsets $R \subseteq [p]$, with explicit inverse~\eqref{eq:C1C2-R} (indeed, $C_1(R) \cap W_u = C \cap W_u$, $C_1(R) \setminus W_u = R \setminus W_u$, $C_2(R) \cap W_u = R \cap W_u$, and $C_2(R) \setminus W_u = C \setminus W_u$).
Moreover, $C_1(R) = C_2(R)$ holds iff $C \cap W_u = R \cap W_u$ and $R \setminus W_u = C \setminus W_u$, i.e., iff $R = C$, in which case $C_1(C) = C_2(C) = C \in \cC$ yields precisely the target term $F(C, u) G(C, u)$.
Separating the $R = C$ terms from the $R \neq C$ terms proves~\eqref{eq:cancel-identity}.

\emph{Part~(ii).}
By the preceding equivalence, $R \neq C$ implies $C_1 \neq C_2$.
For any $i \in [K/2]$ and $e \in E_u \subseteq S_u$, the parent factor for $x_i$ omits bit $x_i(e) = z_i(e, B_{C_1}(e))$, and the parent factor for $y_i$ omits bit $y_i(e) = z_i(e, 1 - B_{C_2}(e))$.
Whenever $B_{C_1}(e) \neq B_{C_2}(e)$, we have $B_{C_1}(e) = 1 - B_{C_2}(e)$, so \emph{both} $F_i(C_1, u)$ and $G_i(C_2, u)$ omit the exact same bit $(e, B_{C_1}(e))$ of $z_i$, and therefore their product omits it as well.
By \Cref{claim:codebooks}(iii), because $C_1, C_2 \in \cC$ are distinct, the number of such positions $e \in E_u$ is strictly greater than $|E_u|/4 \ge (s - f)/4$.
Since $s \ge 528a$ and $f = 32a - 1 < s/2$, we have $(s - f)/4 > s/8$.

\emph{Part~(iii).}
We use the fast ranked subset convolution algorithm of~\cite{BHKK07} directly over $\cR_m$.
For each rank $h \in \{0,\ldots,p\}$ and $U, V \subseteq [p]$, set $A_h(U) := \ind{|U| = h} A(U)$ and $D_h(V) := \ind{|V| = h} D(V)$.
Compute the zeta transforms $\widehat{A}_h(S) := \sum_{U \subseteq S} A_h(U)$ and $\widehat{D}_h(S) := \sum_{V \subseteq S} D_h(V)$ for all $h$ and $S \subseteq [p]$ in $O(p^2 2^p)$ additions in $\cR_m$ (iterating over elements $e \in [p]$, adding the $S \setminus \{e\}$ entry into the $S$ entry whenever $e \in S$).
For each $S \subseteq [p]$ and each $h \in \{0,\ldots,p\}$, form the ranked product $\widehat{H}_h(S) := \sum_{q=0}^h \widehat{A}_q(S) \widehat{D}_{h-q}(S)$ in $O(p^2 2^p)$ operations.
Finally, apply the inverse (M\"obius) transform to each $\widehat{H}_h$ (reversing the coordinate loop and subtracting instead of adding) to obtain
\[
  H_h(C) \;=\; \sum_{S \subseteq C} (-1)^{|C \setminus S|} \widehat{H}_h(S)
  \;=\; \sum_{\substack{U, V \subseteq C \\ |U| + |V| = h}} A(U) D(V) \sum_{U \cup V \subseteq S \subseteq C} (-1)^{|C \setminus S|}.
\]
The inner alternating sum equals $\ind{U \cup V = C}$ over every commutative ring; hence setting $h = |C|$ enforces both $U \cup V = C$ and $|U| + |V| = |C|$, i.e., $U \sqcup V = C$, yielding $H_{|C|}(C) = H(C)$ in $O(p^2 2^p)$ ring operations.
\end{proof}

\begin{proof}[Proof of \Cref{lem:coord-exchange-rec}]
We proceed by induction on $j \ge 0$, where $K = 2^j$ and $Q = 2^{K\ell}$.

\paragraph{Base case $j = 0$ ($K = 1$).}
Here $s \ge 2a$ and $Q = 2^\ell$.
Identify each binary word $x \in \{0,1\}^\ell$ with the subset $P \subseteq [\ell]$ of its $1$-positions.
For each $u \in \{0,1\}^a$, the single factor $F_1(\cdot, u)$ is given as a table on subsets of $V_u = [\ell] \setminus S_u$ of size $2^{|V_u|} \le 2^{\ell - s}$.
Apply the M\"obius transform on $V_u$ (iterating over $v \in V_u$ and subtracting entry $D \setminus \{v\}$ from entry $D$ for each $D \ni v$) to obtain coefficients $c_{u, D} \in \cR_m$ ($D \subseteq V_u$) satisfying
\[
  F_1(P \cap V_u, u) \;=\; \sum_{D \subseteq P \cap V_u} c_{u, D} \qquad \text{for all } P \subseteq [\ell].
\]
Allocate a single array $C[D]$ ($D \subseteq [\ell]$) of length $2^\ell$ initialized to $0$, and add each $c_{u, D}$ into $C[D]$ using its original bit positions in $[\ell]$.
Finally, apply the zeta transform over all $[\ell]$ to $C$, yielding at every $P \subseteq [\ell]$ the value
\[
  \sum_{D \subseteq P} C[D] \;=\; \sum_{u \in \{0,1\}^a} \sum_{D \subseteq P \cap V_u} c_{u, D} \;=\; \sum_{u \in \{0,1\}^a} F_1(P \cap V_u, u) \;=\; T(P).
\]
The total number of coefficients inserted across all $u$ is at most $2^a \cdot 2^{\ell - s} \le 2^\ell = Q$ (as $s \ge 2a > a$), and both transforms take $O(\ell 2^\ell)$ ring operations, giving total time $O(Q \cdot \poly(\ell, \log(m+1)))$.

\paragraph{Inductive step $j \ge 1$ ($K = 2^j \ge 2$).}
Run \Cref{claim:codebooks} in time $O(Q \cdot \poly(K\ell))$ to obtain $W_u$, $\cC$, and $B_C$, with parameters $p = 32a$, $f = p - 1$, $a' = a + p = 33a$, and $E_u = S_u \cap \{f+1,\ldots,\ell\}$.
Pair the $K$ words as $(x_1, y_1), \ldots, (x_{K/2}, y_{K/2})$ and loop over all $2^{(K-1)f}$ fixed settings of the $f$-bit prefixes of the $K - 1$ words other than $x_1$.

For each fixed setting of those $K - 1$ prefixes, we introduce $K' := K/2 = 2^{j-1}$ new words $z_1, \ldots, z_{K'}$ of length $\ell' := 2(\ell - f)$, each recursive call having output size $Q' := 2^{K'\ell'} = 2^{K(\ell - f)}$ and index length $a' = a + p = 33a$:
\begin{enumerate}[label=\arabic*.]
  \item \emph{Computing $A(U)$ for every $U \subseteq [p]$ ($2^p$ child calls):}
  For a fixed $U \subseteq [p]$, define an index $v = (u, C_1) \in \{0,1\}^a \times \{0,1\}^p$ (identifying $C_1$ with its $p$-bit indicator vector).
  Call $v$ \emph{valid} if $C_1 \in \cC$ and $C_1 \cap W_u = U$.
  For valid $v$, take factor $i$ ($1 \le i \le K'$) to be $F_i(C_1, u)$ from~\eqref{eq:coord-swap}, with common omitted position set $S'_v := \{(e, B_{C_1}(e)) : e \in E_u\}$ of size $|E_u| \ge s - f > s/8$.
  For invalid $v$, set all $K'$ factors identically to $0$ and take $S'_v$ to be all $\ell'$ positions (size $\ell' = 2(\ell - f) \ge 2(s - f) > s/8$).
  By the induction hypothesis, this child call returns the full table of $A(U)$ over all $z \in (\{0,1\}^{\ell'})^{K'}$.
  \item \emph{Computing $D(V)$ for every $V \subseteq [p]$ ($2^p$ child calls):}
  Symmetrically, for each $V \subseteq [p]$ and index $v = (u, C_2) \in \{0,1\}^{a'}$, call $v$ valid if $C_2 \in \cC$ and $C_2 \setminus W_u = V$, taking factor $i$ to be $G_i(C_2, u)$ with common omitted set $S'_v := \{(e, 1 - B_{C_2}(e)) : e \in E_u\}$ of size $|E_u| > s/8$ (and zero factors with full omission on invalid $v$).
  \item \emph{Ranked subset convolution:}
  For each $z \in (\{0,1\}^{\ell'})^{K'}$, invoke \Cref{claim:cancellation}(iii) to compute $H(C)(z)$ for all $C \subseteq [p]$.
  \item \emph{Computing the correction table for every $C \in \cC$ ($2^f$ child calls):}
  For a fixed $C \in \cC$ and index $v = (u, R) \in \{0,1\}^a \times \{0,1\}^p$, compute $C_1 := C_1(C, u, R)$ and $C_2 := C_2(C, u, R)$ via~\eqref{eq:C1C2-R}.
  Call $v$ \emph{valid} if $R \neq C$ and $C_1, C_2 \in \cC$.
  For valid $v$, take factor $i$ ($1 \le i \le K'$) to be $F_i(C_1, u) G_i(C_2, u)$, with common omitted set $S'_v := \{(e, B_{C_1}(e)) : e \in E_u,\; B_{C_1}(e) \neq B_{C_2}(e)\}$.
  By \Cref{claim:cancellation}(ii), $|S'_v| > s/8$ and every factor $i$ indeed omits all positions in $S'_v$.
  For invalid $v$, set all $K'$ factors identically to $0$ and omit all $\ell'$ positions.
  \item \emph{Subtraction and decoding:}
  Subtract each correction table from $H(C)(z)$ modulo $m + 1$.
  By \Cref{claim:cancellation}(i), this gives the exact target value for every $C \in \cC$ and $z$, which we write into the parent output table at the decoded tuple $(x, y)$ via~\eqref{eq:coord-swap}.
\end{enumerate}

\paragraph{Verification of the recursion invariant and runtime budget.}
Because the parent satisfies $s \ge 2 \cdot 264^j a$ and $264 = 8 \cdot 33$, every child call has minimum omitted-set size
\[
  s' \;>\; \frac{s}{8} \;\ge\; \frac{2 \cdot 264^j a}{8} \;=\; 2 \cdot 264^{j-1} (33a) \;=\; 2 \cdot 264^{j-1} a',
\]
so the invariant~\eqref{eq:s-invariant} is preserved at level $j - 1$.
To populate each child factor table without scanning omitted bits, for each of the $2^{a'} \le 2^{s'/2} \le Q'$ child indices $v$, we determine validity and compute $S'_v$ in $O(\ell)$ time; then for each visible address of factor $i$ at index $v$, we temporarily fill the omitted bits of $z_i$ in $S'_v$ with $0$, decode the corresponding parent tuple(s) $(x, y)$ via~\eqref{eq:coord-swap} (using $C_1$ for $F_i(C_1, u)$ and/or $C_2$ for $G_i(C_2, u)$), drop the omitted parent positions in $S_u$, and perform one (for $A$ or $D$) or two (for the correction call) lookups in the parent factor tables.
Because the parent factors are independent of their omitted positions, temporary zero-padding never alters the retrieved value.
Each child call has at most $K' Q'$ total factor-table entries across all $v$ (including invalid indices, where $2^{a'} \cdot 2^{(K'-1)\ell'} = 2^{K'\ell' - (\ell' - a')} \le Q'$ because $\ell' \ge s' \ge 2a' > a'$), and total word bit-length $K'\ell' = K(\ell - f) < K\ell$ does not increase.

Across all $2^{(K-1)f}$ fixed prefix settings, there are $2^{(K-1)f} (2 \cdot 2^p + 2^f) = 5 \cdot 2^{Kf}$ child calls (as $p = f + 1$), whose output sizes sum to
\[
  5 \cdot 2^{Kf} \cdot Q' \;=\; 5 \cdot 2^{Kf} \cdot 2^{K(\ell - f)} \;=\; 5 Q.
\]
The ranked subset convolutions across all prefix settings and all $z$ perform $2^{(K-1)f} \cdot 2^{K(\ell - f)} \cdot O(p^2 2^p) = O(p^2 Q)$ ring operations in $\cR_m$ (again using $p - f = 1$).
Writing $T_j(Q, B_0)$ for the worst-case time at level $j$ with total bit-length $K\ell \le B_0$, we obtain
\[
  T_j(Q, B_0) \;\le\; O\!\bigl(Q \cdot \poly(B_0, \log(m+1))\bigr) + \sum_{\text{children } c} T_{j-1}(Q_c, B_0)
\]
with $\sum_c Q_c = 5Q$.
Unrolling over the constant depth $j = \log_2 K$ multiplies the work by at most $5^j = O_K(1)$, yielding $O_K\!\bigl(Q \cdot \poly(K\ell, \log(m+1))\bigr)$ total time on $O(K\ell + \log(m+1))$-bit words.
\end{proof}

\begin{proof}[Proof of \Cref{thm:self-contained-rwise}]
Write $N = 2^L$ with $L \ge 1$.
If $m = 1$, evaluate $T(x) = \prod_{i=1}^r X_i(x_{-i}, 0)$ directly for every $x \in \{0,\ldots,N-1\}^r$ in $O_r(N^r)$ time.

Assume now that $2 \le m \le N^{\gamma_r} = 2^{L / (4 \cdot 264^t)}$, where $t = \lceil \log_2 r \rceil$.
Set $a := \lfloor \log_2 m \rfloor \ge 1$, so $2^a \le m < 2^{a+1}$.
Partition the inner index range $\{0,\ldots,m-1\}$ into at most two blocks of size $2^a$ (padding the second block with zeros for indices $u \ge m$).
Because $a \le \log_2 m \le L / (4 \cdot 264^t)$, we have $L \ge 4 \cdot 264^t a$, and since $2 \cdot 264^t a$ is an integer, setting $\ell := \lfloor L / 2 \rfloor$ guarantees
\[
  \ell \;\ge\; 2 \cdot 264^t a \qquad\text{and}\qquad 2\ell \;\le\; L.
\]
Let $K := 2^t$, so $r \le K < 2r$ and hence $0 \le K - r < r$.
Among the $r$ outer coordinates $x_1, \ldots, x_r \in \{0, 1\}^L$:
\begin{itemize}
  \item for each of the first $K - r$ coordinates, split its lowest $2\ell$ bits into two binary words of length $\ell$ each, and assign its original table $X_i$ to the first of these two words and the constant-$1$ function to the second word;
  \item for each of the remaining $2r - K$ coordinates, take its lowest $\ell$ bits as one binary word of length $\ell$, and assign its original table $X_i$ to that word;
  \item fix all remaining $r L - K\ell \ge 0$ high bits of the $r$ coordinates in an outer loop.
\end{itemize}
This yields $K = 2^t$ words of length $\ell$ and $K$ factors.
For each fixed setting of the high bits and each of the $\le 2$ inner blocks of size $2^a$, every original factor $X_i$ is completely independent of coordinate $x_i$ (and every dummy constant-$1$ factor is independent of all words), so at the root of \Cref{lem:coord-exchange-rec} we may set $S_u := [\ell]$ for every $u \in \{0,1\}^a$, giving $s = \ell \ge 2 \cdot 264^t a$.
Directly populating the root visible tables and invoking \Cref{lem:coord-exchange-rec} takes time $O_r(2^{K\ell} \poly(r L, \log(m+1)))$ per high-bit setting.
Summing over all $2^{r L - K\ell}$ high-bit settings gives total output size $2^{r L - K\ell} \cdot 2^{K\ell} = 2^{r L} = N^r$ and total time $\Ot_r(N^r)$.
Adding the results of the at most two inner blocks in $\cR_m = \Z / (m+1)\Z$ and taking the standard representative in $\{0,\ldots,m\}$ recovers the exact integer value $T(x)$ for every $x \in \{0,\ldots,N-1\}^r$.
All addresses, bit indices, and ring elements fit in $O_r(\log N)$ bits.
\end{proof}

\subsection{Proof of \texorpdfstring{\Cref{thm:listing}}{Theorem 1.5}: Self-Contained Additive Output-Sensitive Listing and Detection}\label{subsec:listing}

\thmlisting*

\begin{proof}[Proof of \Cref{thm:listing}]
Write $\eta := \eta_k^{\mathrm{list}} = 2\gamma_k / (k + \gamma_k)$ and $\delta := \delta_k^{\mathrm{list}} = \eta / (3 - \eta) = 2\gamma_k / (3k + \gamma_k)$.
Since $\gamma_k \le 1/(4 \cdot 264^2) < 1$, we have $\eta \in (0, 1/2]$, $\delta \in (0, 1/5]$, and $(1 + \delta)(2 - \eta) = 2 - \delta$.
If any $A_i$ is empty, return ``no'' (for detection) or output nothing (for listing).
Otherwise, sort each set $A_0, \ldots, A_{k-1}$ in $O_k(n \log n)$ time.

\paragraph{Common preprocessing: modulus selection and collision removal.}
Invoke \Cref{thm:modulus} with parameters $k, C, \delta$ in time $\Ot_{k,C}(n^{26/15}) \subseteq \Ot_{k,C}(n^{2-\delta})$ (as $26/15 < 9/5 \le 2 - \delta$).
If \Cref{thm:modulus} reports the finite exceptional branch ($B < 3$ or fewer than $3k$ eligible primes), enumerate all pairs $(x_0, x_1) \in A_0 \times A_1$ and test~\eqref{eq:two-point-formula} (plus $x_1 \neq x_0$ if $d \neq 0$ is requested) in $O_{k,C}(1)$ time.

Otherwise, we obtain $B \ge 3$, $3k$ distinct primes $p_1,\ldots,p_{3k} \in [B, 2B]$ avoiding all nonzero position differences $t_j - t_i$, their product $M = \Theta_k(n^{1+\delta})$ (satisfying $M^{2-\eta} = O_k(n^{2-\delta})$), and the auxiliary prime list $Q$ with
\[
  n D(M) + \sum_{i=2}^{k-1} F_i(M) \;=\; \Ot_{k,C}(n^{2-\delta}).
\]
As in Step~3 of the proof of \Cref{thm:sparse-count}, bucket each $A_i$ modulo $M$, move every bucket of size $c \ge 2$ into $P_i$ (so $\sum_i |P_i| \le D(M)$), keep singleton buckets in $A_i^\circ := A_i \setminus P_i$, and for each $i \in \{0,\ldots,k-1\}$ scan all $(u, v) \in P_i \times A_{(i+1)\bmod k}$.
Whenever $(u, v)$ extends via~\eqref{eq:two-point-formula} to a valid tuple $(x_0,\ldots,x_{k-1}) \in \prod_\ell A_\ell$ satisfying the optional $d \neq 0$ constraint and $i = \min\{\ell : x_\ell \in P_\ell\}$, we accept it (returning ``yes'' immediately in detection mode, or outputting it in listing mode).
This handles all solutions touching any removed set $P_\ell$ without repetition in time $\Ot_{k,C}(n + M + n D(M)) = \Ot_{k,C}(n^{2-\delta})$.

If any retained set $A_i^\circ$ is empty, no retained solution exists; return ``no'' (in detection mode) or stop (in listing mode).
Otherwise, set $\cR := \Z / M\Z$, let $S_i := \{x \bmod M : x \in A_i^\circ\} \subseteq \cR$, and store the per-color bijection inverse tables $\iota_i : S_i \to A_i^\circ$.
Since all pairwise differences $t_j - t_i$ are units in $\cR$, apply \Cref{lem:crt} with $h = 3k$, $\ell = k$, and $s_i = t_i \bmod M$ to construct, in time $\Ot_k(N^{k-1})$, a power of two $N = \Theta_k(M^{2/k})$ (with $N \ge 16$) and $k$ indicator tables $Y_0, \ldots, Y_{k-1} : \{0,\ldots,N-1\}^{k-1} \to \{0,1\}$ whose product $\prod_{i=0}^{k-1} Y_i(y_{-i}) = 1$ stands in explicit bijection with the retained modular affine solutions in $\prod_{i=0}^{k-1} S_i$.
Let $Z$ denote the total number of retained modular solutions.

\paragraph{Part (ii): Full additive output-sensitive listing.}
Testing positivity of each entry computed by \Cref{thm:self-contained-rwise} at order $r = k$ provides a deterministic Boolean $k$-wise product oracle for every power of two $b \ge 2$ and every $1 \le m \le b^{\gamma_k}$ in time $\Ot_k(b^k)$ on $O_k(\log b)$-bit words.
Invoke \Cref{lem:box-listing} with $r = k$ and $\alpha = \gamma_k$ on $Y_0,\ldots,Y_{k-1}$ to list all $Z$ retained modular solutions without repetition in deterministic time
\[
  \Ot_k\!\bigl(N^{k^2/(k+\gamma_k)} + Z\bigr)
  \;=\; \Ot_k\!\bigl(M^{2k/(k+\gamma_k)} + Z\bigr)
  \;=\; \Ot_k\!\bigl(M^{2 - \eta} + Z\bigr)
  \;=\; \Ot_k\!\bigl(n^{2 - \delta} + Z\bigr),
\]
which absorbs the $\Ot_k(N^{k-1})$ table construction of \Cref{lem:crt} because $k^2/(k+\gamma_k) > k - 1$.
For each listed label tuple $y$, invert \Cref{lem:crt} and apply $(\iota_0,\ldots,\iota_{k-1})$ to recover the unique original tuple $x = (x_0,\ldots,x_{k-1}) \in \prod_{i=0}^{k-1} A_i^\circ$ in $\poly_{k,C}(\log n)$ time; test whether $R_i(x_0, x_1, x_i) = 0$ over $\Z$ for all $2 \le i < k$ (and $x_1 \neq x_0$ if $d \neq 0$ is requested), and output $x$ if so.

To bound $Z$ in terms of the true output size $z$, classify each of the $Z$ retained modular solutions (via its unique lifted tuple $x \in \prod_i A_i^\circ$):
\begin{itemize}
  \item \emph{Accepted retained solutions:} at most $z$ of these.
  \item \emph{Excluded constant solutions} (when $d \neq 0$ is requested): each satisfies $x_0 = x_1 = \cdots = x_{k-1} \in \bigcap_{i=0}^{k-1} A_i^\circ$, so there are at most $|\bigcap_i A_i^\circ| \le n$ of these.
  \item \emph{Spurious retained modular solutions:} those with $R_i(x_0, x_1, x_i) \neq 0$ for at least one $i \in \{2,\ldots,k-1\}$.
  Map each spurious solution $x$ to the pair $\bigl(i^*,\, (x_0, x_1, x_{i^*})\bigr)$ where $i^* := \min\{i \ge 2 : R_i(x_0, x_1, x_i) \neq 0\}$.
  Because $b = t_1 - t_0 \in \cR^\times$ and every $\iota_j$ is bijective, the first pair $(x_0, x_1)$ uniquely determines the entire modular solution $x$; hence distinct spurious modular solutions have distinct first pairs $(x_0, x_1)$ and map to distinct triples $(x_0, x_1, x_{i^*}) \in A_0 \times A_1 \times A_{i^*}$ satisfying $M \mid R_{i^*}$ and $R_{i^*} \neq 0$.
  By injectivity of this charging map, the number of spurious retained modular solutions is at most $\sum_{i=2}^{k-1} F_i(M)$.
\end{itemize}
Consequently,
\[
  Z \;\le\; z + n + \sum_{i=2}^{k-1} F_i(M) \;=\; z + \Ot_{k,C}(n^{2-\delta}),
\]
yielding total deterministic listing time $\Ot_{k,C}(n^{2-\delta} + z)$.

\paragraph{Part (i): Self-contained detection independent of $z$.}
If the collision-removal pass already found a qualifying solution, return ``yes.''
Otherwise, we cannot immediately run the full listing pass of part~(ii), because $Z$ could be $\Theta(n^2)$ when there are quadratically many true solutions.
Instead, we first compute an upper bound $H$ on the number of spurious retained modular solutions and the exact value of $Z$, and decide before listing:

\begin{enumerate}[label=\arabic*.]
  \item \emph{Bounding spurious modular solutions by $H$:}
  For each $i \in \{2,\ldots,k-1\}$ and each prime $q \in Q$, bucket $A_0^\circ, A_1^\circ, A_i^\circ$ by their original integer values modulo $q$.
  For each triple of nonempty buckets $(u, v, w) \in \{0,\ldots,q-1\}^3$ with $R_i(u, v, w) \not\equiv 0 \pmod q$, transform the mod-$M$ residue sets of the three buckets via the unit scalings
  \[
    (x, y, w') \;\longmapsto\; (x_0, x_1, x_2) \;:=\; \bigl(-(t_1 - t_i) x,\; 2^{-1}(t_i - t_0) y,\; b w'\bigr) \pmod M
  \]
  (well-defined since $B \ge 3$ makes $2$ invertible in $\cR$).
  Then $R_i(x, y, w') \equiv 0 \pmod M$ is equivalent to $x_0 - 2x_1 + x_2 \equiv 0 \pmod M$.
  Applying \Cref{lem:crt} with $h = 3k$, $\ell = 3$, and positions $(0, 1, 2)$, together with \Cref{lem:box-listing} ($r = 3$, $\alpha = \gamma_3$) powered by \Cref{thm:self-contained-rwise} ($r = 3$), lists all modular solutions of $R_i \equiv 0 \pmod M$ inside that bucket triple in time $\Ot_k(M^{2 - 2\gamma_3/(3+\gamma_3)} + z_{i,q,u,v,w})$.
  Let $H := \sum_{i, q, u, v, w} z_{i,q,u,v,w}$ be the total count of all triples listed across these calls.

  Every counted triple has $M \mid R_i$ and $R_i \neq 0$, and for fixed $(i, q)$ each triple falls into a unique bucket triple, so $H \le |Q| \sum_{i=2}^{k-1} F_i(M) = \Ot_{k,C}(n^{2-\delta})$.
  Conversely, every spurious retained modular solution has a unique first-pair key $(x_0, x_1)$ and at least one index $i \ge 2$ with $0 < |R_i(x_0, x_1, x_i)| < \prod_{q \in Q} q$, so at least one $q \in Q$ fails to divide $R_i$ and lists $(x_0, x_1, x_i)$; by injectivity from spurious solutions to $(i, x_0, x_1, x_i)$ (already shown above), the number of spurious retained modular solutions is at most $H$.
  Since $\gamma_3 \ge \gamma_k$ and $3 \le k$, we have $2\gamma_3 / (3 + \gamma_3) \ge 2\gamma_k / (k + \gamma_k) = \eta$.
  Because there are at most $(k - 2) \sum_{q \in Q} q^3 = \poly_{k,C}(\log(2n))$ calls, computing $H$ takes total deterministic time $\Ot_{k,C}(M^{2-\eta} + H) = \Ot_{k,C}(n^{2-\delta})$.

  \item \emph{Computing the exact retained modular count $Z$:}
  Using the $k$ tables $Y_0,\ldots,Y_{k-1}$ of side $N = \Theta_k(M^{2/k})$ from \Cref{lem:crt}, write $x = (y_0,\ldots,y_{k-2}) \in \{0,\ldots,N-1\}^{k-1}$ and $\lambda = y_{k-1} \in \{0,\ldots,N-1\}$, so that
  \[
    Z \;=\; \sum_{x \in \{0,\ldots,N-1\}^{k-1}} Y_{k-1}(x) \sum_{\lambda=0}^{N-1} \prod_{i=0}^{k-2} Y_i(x_{-i}, \lambda).
  \]
  Split $\lambda \in \{0,\ldots,N-1\}$ into $O(N^{1-\gamma_{k-1}})$ contiguous blocks of length at most $\lfloor N^{\gamma_{k-1}} \rfloor \ge 1$, evaluate each block via \Cref{thm:self-contained-rwise} at order $r = k - 1 \ge 2$ in time $\Ot_k(N^{k-1})$, and sum the exact nonnegative integer block counts (accumulators bounded by $N^k = \Theta_k(M^2)$).
  Because $\gamma_{k-1} \ge \gamma_k$ implies $2\gamma_{k-1} / k > 2\gamma_k / (k + \gamma_k) = \eta$, computing $Z$ takes total time
  \[
    \Ot_k\!\bigl(N^{k - \gamma_{k-1}}\bigr) \;=\; \Ot_k\!\bigl(M^{2 - 2\gamma_{k-1}/k}\bigr) \;\subseteq\; \Ot_k\!\bigl(M^{2 - \eta}\bigr) \;=\; \Ot_k\!\bigl(n^{2 - \delta}\bigr).
  \]

  \item \emph{Threshold decision:}
  If $Z > H + n$, then after excluding at most $H$ spurious modular solutions and at most $n$ constant tuples ($d = 0$), at least one valid qualifying solution must exist in $\prod_{i=0}^{k-1} A_i^\circ$; return ``yes'' immediately.
  If $Z \le H + n$, then $Z = \Ot_{k,C}(n^{2-\delta})$, so running the full listing pass of part~(ii) checks every retained modular solution and decides existence exactly in total time $\Ot_{k,C}(n^{2-\delta} + Z) = \Ot_{k,C}(n^{2-\delta})$.
\end{enumerate}

Finally, for $k = 4$, $\gamma_4 = (4 \cdot 264^2)^{-1} = 1/278{,}784$, giving $\delta_4^{\mathrm{list}} = 2 / (12 \cdot 278{,}784 + 1) = 2 / 3{,}345{,}409$.
For monochromatic $k$-AP listing on $A \subseteq \{0,\ldots,\lfloor n^c \rfloor\}$ of size $n$ (assuming $n \ge k$, else output nothing), setting $A_i = A$, $t_i = i$, requiring $d \neq 0$, and filtering the output of part~(ii) to retain only tuples with $x_1 > x_0$ outputs each positive-difference $k$-AP once while rejecting exactly its reversal (so the unfiltered listing size is $2z$), running in total deterministic time $\Ot_{k,c}(n^{2 - \delta_k^{\mathrm{list}}} + z)$.
All intermediate numbers and addresses fit in $O_{k,C}(\log n)$ bits.
\end{proof}

\section{Concluding Remarks and Open Problems}\label{sec:concluding}

We have shown that for every fixed $k \ge 4$ and every polynomial universe bound $U \le n^c$, fixed-length arithmetic progressions—and far more generally, multichromatic variable-position affine patterns—can be detected, counted exactly, and witnessed in both $\Z$ and $\Z^D$, and listed with additive output sensitivity in $\Z$, all in deterministic truly subquadratic time on an $O(\log n)$-bit word RAM.
Our framework separates cleanly into a sparse-to-dense modular reduction (\Cref{sec:modulus,sec:dense,sec:sparse}) and a rectangular $r$-wise $0$-$1$ product engine, supporting both the sharper external $3$-wise bound of Bringmann and Gorbachev~\cite{BG26} (giving $\Ot_c(n^{2 - 1/9215})$ time for exact $4$-AP counting) and a completely self-contained, matrix-multiplication-free engine via coordinate exchange and fast subset convolution (\Cref{sec:self-contained}, achieving inverse-polynomial exponent dependence $\Omega(k^{-1 - \log_2 264})$ in $k$ and additive full listing in $\Ot_{k,C}(n^{2-\delta_k^{\mathrm{list}}} + z)$ time).

\paragraph{Scope boundaries.}
Several boundaries of the present results should be kept in mind.
First, our algorithms are inherently algebraic rather than combinatorial (relying on either rectangular $r$-wise matrix multiplication or signed cancellation via M\"obius inversion and ranked subset convolution).
Second, while the polynomial savings exponent $\delta_k$ is completely independent of the universe exponent $c$ (or $C$), the hidden multiplicative constants and polylogarithmic factors depend on $k$ and $C$ (and dimension $D$ in \Cref{thm:vector}).
Third, although \Cref{thm:vector} resolves the variable-step-width $k$-AP primitive highlighted in~\cite[Section~2.2]{DPS26}, combining it with geometric incidence/curve decompositions to obtain truly subquadratic algorithms for $k$-collinearity (\kColl) for $k \ge 4$ requires separate geometric machinery and is not claimed here.

We conclude with four natural open problems.

\begin{openproblem}[Sharper sparse $4$-AP exponents]\label{prob:sharp-exponent}
Can the sparse $4$-AP detection or counting exponent $2 - 1/9215$ be substantially improved?
In particular, Bringmann and Gorbachev~\cite[Theorem~1.1]{BG26} also obtain $3$-wise matrix multiplication of shape $(N, N, N, N^{1/15})$ in time $N^{3+o(1)}$ (with subpolynomial rather than polylogarithmic overhead); propagating an $N^{o(1)}$ factor cleanly through our modulus-selection and listing pipeline would raise the $4$-AP counting savings substantially, and it remains open whether the $M = \Theta(n^{1+\delta})$ modulus blow-up can be bypassed altogether to approach the dense $4$-AP exponent $1.9202$ of~\cite{BG26}.
\end{openproblem}

\begin{openproblem}[Combinatorial algorithms for sparse or dense $4$-AP]\label{prob:combinatorial}
Does there exist a truly subquadratic \emph{combinatorial} algorithm (avoiding fast matrix multiplication and algebraic cancellation) for detecting $4$-APs in a set $A \subseteq \{0,\ldots,U\}$ of size $n$, even in the dense regime $n = \Theta(U)$?
\end{openproblem}

\begin{openproblem}[Deterministic universe reduction for sparse $k$-AP]\label{prob:universe-reduction}
Our running times assume $A \subseteq \{0,\ldots,\lfloor n^c \rfloor\}$ for a fixed constant $c \ge 1$ (so $\log_B W = O_{k,c}(1)$ during modulus selection).
In analogy with the deterministic universe reduction for \threeSUM\ of Fischer, Kaliciak, and Polak~\cite[Theorem~1.2]{FKP24}, can sparse \kAP\ ($k \ge 4$) over an arbitrary integer universe $\{0,\ldots,U\}$ be solved deterministically in time $O_k(n^{2 - \eps_k} \poly(\log U))$ for a constant $\eps_k > 0$ independent of $U$?
\end{openproblem}

\begin{openproblem}[Optimal dependence of $\delta_k$ on $k$]\label{prob:k-dependence}
Our self-contained engine achieves $\delta_k^{\mathrm{sc}} = \Omega(k^{-1 - \log_2 264})$, improving from the doubly exponential decay of~\cite[Theorem~A.1]{BG26} to inverse-polynomial decay in $k$.
Can one achieve rectangular $r$-wise $0$-$1$ multiplication with $\alpha_r = \Omega(1)$ (yielding sparse \kAP\ counting and listing in time $\Ot_{k,c}(n^{2 - \Omega(1/k)})$), or even $\alpha_r = \Omega(1/r)$ (yielding time $\Ot_{k,c}(n^{2 - \Omega(1/k^2)})$)?
\end{openproblem}

\section*{Acknowledgments and Verification Disclosure}

AI-assisted mathematical reasoning and independent automated review tools assisted with proof development, line-by-line verification, primary-source literature checking, finite numerical sanity checking, manuscript drafting, and separate section-by-section and full-manuscript technical reviews under human mathematical supervision and responsibility.
The cited recent preprints relied upon for theorem statements, algorithmic comparisons, or technical attribution (\cite{BG26,DPS26,Fis26,Fis26b,ALPPW26,CIMY26,AVW26,Kin26}) together with key technical references (\cite{BHKK07,DFGJKMR26,FKP24}) were checked directly against their primary texts without independently re-proving external preprints; notably, \Cref{thm:self-contained-rwise,thm:listing} and \Cref{thm:sparse-kap}(ii) are completely self-contained and do not depend on any external preprint.
This manuscript has not undergone external journal peer review or formal proof-assistant verification.

{\sloppy
\bibliographystyle{alpha}
\bibliography{refs}
}

\end{document}